\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=25mm]{geometry}
\usepackage{indentfirst}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,booktabs,longtable,array}
\usepackage[expansion=false]{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\eps}{\epsilon}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\OO}{\mathcal O}

\hypersetup{pdfauthor={Baiying Liu},pdftitle={Selected character moments, zero-free half-planes for Hecke L-functions over number fields, and Quasi-Riemann Hypothesis}}
\title{Selected character moments, zero-free half-planes for Hecke\texorpdfstring{ $L$}{ L}-functions over number fields, and Quasi-Riemann Hypothesis}
\makeatletter
\newcommand{\address}[1]{\gdef\@address{#1}}
\newcommand{\email}[1]{\gdef\@email{#1}}
\let\paper@author\author
\renewcommand{\author}[2][]{\paper@author{#2}}
\newcommand{\printauthorcontact}{\par\bigskip
  \begin{flushleft}\small
  \@address\\
  \href{mailto:\@email}{\texttt{\@email}}
  \end{flushleft}}
\makeatother
\author[Baiying Liu]{Baiying Liu}
\address{Department of Mathematics,
Purdue University, 
West Lafayette, IN, 47907, USA}
\email{liu2053@purdue.edu}
\date{}
\begin{document}
\maketitle
\begingroup
\makeatletter
\def\Hy@footnote@currentHref{date.note}
\makeatother
\renewcommand{\thefootnote}{}
\footnotetext{The research of the author is partially supported by the Simons Foundation Grant MPS-TSM-00006679.}
\endgroup
\begin{abstract}
In this paper, we obtain a zero-free half-plane $\Rea s>B_2$
for every finite-order Hecke $L$-function over every number field,
where
\[
 B_2=\frac{777-\sqrt{1081}}{852}
     =0.873381966613207519929\ldots.
\]
We adapt selected character-sum estimates and finite moment inductions
to ideal-character sums over arbitrary number fields and restore
ordinary sixth powers. Two finite moment inductions give
an ordinary product estimate with length condition
$n_1+n_2+2z\le M$ for sufficiently fine original prime factors.
Applying this estimate to zero detection and the averaged numerator
in the cubic-theta comparison gives the stated boundary.
We determine the exact infimum of the resulting comparison system
and verify its scalar inequalities by rational Bernstein bounds.
The proof uses the earlier theta, moment and continuation theorems
over number fields. 
\end{abstract}
\tableofcontents

\section{Introduction}
\label{vtwo:introduction}
In this paper, we continue to consider the zero-free half-planes for Hecke\texorpdfstring{ $L$}{ L}-functions over number fields, and improve the bound on the Quasi-Riemann Hypothesis. We write $\mu_n$ for the group of $n$-th roots of unity 
and $\zeta_n=e^{2\pi i/n}$.

\subsection{The main theorem}

Let
\begin{equation}\label{vtwo:B2}
 B_2=\frac{777-\sqrt{1081}}{852}
       =0.8733819666132075199290267786423718694\ldots.
\end{equation}
It is the smaller root of $1278B^2-2331B+1061=0$. Then our main theorem is as follow. 

\begin{theorem}\label{vtwo:main}
Let $K$ be a number field and let $\eta$ be a finite-order Hecke
character of $K$. Then
\[
                       L_K(s,\eta)\ne0\qquad(\Rea s>B_2),
\]
with the pole of a principal character at $s=1$ permitted.
The numerical boundary is independent of $K$ and $\eta$;
constants and thresholds may depend on the fixed arithmetic data.
No assertion is made on the line $\Rea s=B_2$.
\end{theorem}

The proof is given in Section~\ref{vtwo:continuation}. It uses the
ordinary moment of Theorem~\ref{vtwo:mom:two} and the strict
comparison estimates of Section~\ref{vtwo:sc:section} at each
fixed $B>B_2$ sufficiently close to $B_2$.
Theorem~\ref{vtwo:sc:optimality} determines the infimum for the
specified comparison system.

\subsection{Earlier bounds and the ordinary moment}
In this subsection, we compare the earlier bounds with the ordinary moment of Theorem~\ref{vtwo:mom:two}.
The earlier general-field theorem gives
$B_\flat=0.874886647039964\ldots$
\cite[Theorem~17.1]{NF3}. In \cite[Theorems~1.1--1.2]{V14},
the enlarged moments give the respective boundaries
\[
 B_{\rm tw}=0.87405850379185900499\ldots,\qquad
 B_{\rm ex}=0.87407284766682790777\ldots.
\]
Those arguments improve the moment parameters together with the
zero-free boundary. Here we retain the earlier pointwise parameter
$\kappa_1=0.749774$ and improve the ordinary moment separately.

For the ordinary coefficient families of Section~\ref{vtwo:inputs},
Theorem~\ref{vtwo:mom:two} gives the following estimate. For each
$\eps>0$ and fixed aggregate length bounds, there is $\eta>0$,
chosen before the arithmetic data and finite factor list, such that
\[
 z=\sum_i z_i,\qquad 0<z_i\le\eta
\]
implies
\begin{equation}\label{vtwo:intro-moment}
 \sum_{u}^{\operatorname{ind}(\psi_u)\notin\Theta}
 \mathcal W(u)|S_{n_1,1}(u)S_{n_2,2}(u)Q(u)|^2
 \ll Z^{M+\eps}\mathfrak S_J(\mathcal W,\mathbf W)
                    (1+H_{\rm in})^{J'},
 \qquad n_1+n_2+2z\le M.
\end{equation}
Here $S_{n_1,1},S_{n_2,2}$ are the original smooth ordinary sums,
$Q$ is a product of complete original prime factors, and $M$ includes
the displayed moving radical. The sum retains ordinary parameter
powers and the natural zeros of the characters. Its coefficient
families and uniformity are specified in
Definition~\ref{vtwo:mom:face-definition}.

\subsection{The method and its precedents}
In this subsection, we describe the operator and moment arguments of Sections~\ref{vtwo:op:section} and~\ref{vtwo:mom:section}.

The selected operator of Theorem~\ref{vtwo:op:selected} bounds
ideal-character sums on parameters where an original prime product
is large. Theorem~\ref{vtwo:op:restoration} restores ordinary sixth
powers. On the complementary amplitude classes, removing a complete
prime block permits application of an earlier ordinary moment.
These two alternatives give the successive length conditions
\[
 d+6\kappa_1z\le M\quad\longrightarrow\quad
 d+3z\le M\quad\longrightarrow\quad d+2z\le M,
 \qquad d=n_1+n_2.
\]
The first induction proves Corollary~\ref{vtwo:mom:three}.
It supplies the comparison term for the finite iteration proving
Theorem~\ref{vtwo:mom:two}. The required number of steps and the
original prime mesh are fixed for each requested exponent loss.
The pointwise prime bound retains the parameter $\kappa_1$.

The larger ordinary prime length improves both the zero-detector
count and the averaged numerator. Displacing the numerator contour
adds a second saving. Their combination yields a strict comparison
at $B_{\rm rat}=0.8733821$ and then at every fixed $B>B_2$
sufficiently close to $B_2$. The limiting parameters have a unique
double contact, computed in Section~\ref{vtwo:sc:attainability-section}.

The selected character-sum operator estimate appears in \cite{PR93}.
Its combination with the reflected character-sum estimate and the
finite moment induction are developed in \cite{PR97}.
The refinement in \cite{PR99} permits arbitrarily small fixed positive
parameter gaps within the stated ranges. We adapt these estimates
and inductions to ideal-character sums over arbitrary number fields. For Dirichlet $L$-functions, \cite{PR103}
proves nonvanishing for every positive modulus and every character in
$\Rea s>T_{103}$, with the principal pole permitted, where its explicit
rational cutoff satisfies
\[
 T_{103}=0.873381966613207519929026778642\ldots,\qquad
 0<T_{103}-B_2<3\cdot10^{-254}.
\]
This refines the earlier rational cutoff of \cite{PR101}. Thus the
same limiting boundary $B_2$ already occurs in the Dirichlet comparison.
Here we extend the selected operator, sixth-power restoration and
ordinary moment estimates to finite-order Hecke characters over arbitrary
number fields, obtaining nonvanishing in $\Rea s>B_2$.
Theorem~\ref{vtwo:sc:optimality} proves that $B_2$ is the infimum
for the specified positive comparison system.

The optimality theorem of \cite[Theorem~16.1]{V14} retains the
relation $p\ge12B_{\rm known}-6$ between the ordinary prime
coefficient and the known zero-free boundary. Here $B_{\rm known}$
denotes a bound $\beta_*(F)\le B_{\rm known}$ already proved before
the current iteration step. Theorem~\ref{vtwo:mom:two} replaces that
moment input. The optimality result below concerns
the resulting direct, detector and first-moment comparison system.

Here is the structure of the paper. 
Section~\ref{vtwo:inputs} fixes the arithmetic notation and recalls
the earlier theorems. Sections~\ref{vtwo:op:section} and
\ref{vtwo:mom:section} prove the selected operator and the ordinary
moment estimates. Section~\ref{vtwo:profiles} gives the required
approximate-functional-equation contours.
Section~\ref{vtwo:sc:section} proves the scalar comparison and its
optimality, and Section~\ref{vtwo:continuation} completes the Mellin
argument and descent. Appendix~\ref{vtwo:scalar-verification}
contains the exact scalar bounds; Appendix~\ref{vtwo:provenance}
verifies the rational choice of the starting moment parameter.

\subsection*{Acknowledgments}
OpenAI Codex (GPT 6.1 Sol Medium-Ultra) and Anthropic Claude
(Opus 5.5 Medium) assisted with drafting, checking
references, the search for improved bounds, and auditing. The Lean formalization is in progress, based on the Lean files in \cite{LeanExtension} and in \cite{CTLean}.

\section{Arithmetic notation and the earlier theorems}
\label{vtwo:inputs}
In this section, we fix the coefficient families and recall the
results of \cite{NF3} used in Sections~\ref{vtwo:op:section}--\ref{vtwo:continuation}. The results from its
Part~II are applied over $F\supset\mu_{12}$ by
[loc. cit., Theorem~18.2]. 

Fix a number field $F\supset\mu_{12}$. It is totally complex.
Choose the fixed finite set $S$ of places as in [loc. cit.], including
the archimedean places, those above 6 and the different, the
fixed coefficient conductors, and all prime ideals of norm at most
four. Enlarge $S$ so that $\OO_{F,S}$ has the principal and
self-dual conventions of that source. Constants may depend on the
fixed field and on $S$.

Write $q_{\mathfrak a}=N\mathfrak a$ for an exterior ideal norm,
$U_S=\OO_{F,S}^{\times}$, and $\Gamma=U_S^6$. Allowed
generators and their unit classes have precisely the finite ray
and compact-quotient interpretation of [loc. cit.]. All prime
ideals below lie outside $S$. Residue characters are extended by
zero at nonunits. All quotient presentations retain these zero extensions.
All ideal-divisor multiplicities of a fixed degree are bounded
by $q_{\mathfrak a}^{\eps}$, with a constant depending on the
fixed field and degree.

Fix a finite group $\Theta$ of coefficient characters, closed
under conjugation and containing the finite unit characters and
all initial finite coefficients. Its exceptional inducing group
is classified for each actual returned presentation. A typical
orientation is $\psi_u=\nu\overline{\chi_u}$; changing the
orientation conjugates the entire polynomial and its test function.
Sums over the arithmetic parameter $u$ retain its multiplicities.

\subsection{Lengths, coefficient families and common test functions}
In this subsection, we fix the coefficient families used in Sections~\ref{vtwo:op:section} and~\ref{vtwo:mom:section}.

The global asymptotic scale is $Z\ge2$. A polynomial length
$Z^n$ refers to the norm of its actual coefficient index. An
ordinary central factor has the form
\begin{equation}\label{vtwo:ordinary-definition}
 S_{n,j}(u)=Z^{-n/2}\sum_{\mathfrak a}
      \psi_u(\mathfrak a)
      W_j(N\mathfrak a/Z^n),
\end{equation}
with the source fixed finite character coefficients, common norm
modes and common coprimality restrictions understood. The actual
normalizer can equivalently be a comparable comparison scale; its
ratio belongs to the same common smooth test function. Each
$W_j\in C_c^\infty((0,\infty))$ belongs to a fixed finite
derivative family. Coupled compact test functions are separated by a
common Mellin or Sobolev measure, retaining its total seminorm.
The coefficients are fixed before any parameter amplitude selection.

An original prime position has actual scale $P_i\asymp Z^{z_i}$
and polynomial
\begin{equation}\label{vtwo:prime-definition}
 Q_i(u)=P_i^{-1/2}\sum_{\mathfrak p\in\mathcal P_i}
       b_i(\mathfrak p)\psi_u(\mathfrak p)
       W_i(N\mathfrak p/P_i).
\end{equation}
Here $\mathcal P_i$ and $b_i$ are the source ray selector and
fixed finite coefficient family. We write $Q=\prod_iQ_i$ and
$z=\sum_i z_i$. A complete-factor selection includes or excludes
an entire position. Repeated powers used in an operator
amplification are explicitly distinguished from the original
positions of the ordinary moment.

In a moving presentation let $m$ be the free ordinary parameter exponent
and $q$ the full displayed moving radical exponent; put $M=m+q$.
The actual ordinary lengths have total $d=n_1+n_2$. A separate
common extra radical is fixed within the current sum and is
removed by its exact divisor expansion before an ordinary
reflection or recursive call. The displayed exponent $q$ is unchanged
by this expansion. A cancelled moving factor keeps its natural
zero in the displayed radical. The weights $\mathcal W$ are
nonnegative common parameter weights with the original Fourier measure.

$\mathfrak S_J$ denotes a finite homogeneous seminorm controlling
the parameter and coefficient tests, and $H_{\rm in}$ their incoming
norm-twist heights. A statement uniform in these test functions means
a common finite order $J$ and polynomial height order $J'$.

\subsection{Earlier transformation and moment estimates}
\label{vtwo:earlier-moments}
In this subsection, we recall the transformation and moment theorems used in Section~\ref{vtwo:mom:section}.

We use the following results in their stated coefficient families.

\paragraph{Arithmetic and transformations.}
Allowed-generator reciprocity, the theta coefficient construction
and the radial functional equation are
\cite[Lemma~3.4 and Propositions~4.1 and~5.2]{NF3}.
Their general-field formulation is
[loc. cit., Lemma~18.1 and Theorem~18.2].
Primitive induction retains the exact Euler deletions, conductor
and root number. The angular character of the theta coefficients
is fixed throughout.

The compact-quotient Poisson formula and the canonical returned
families are [loc. cit., Propositions~8.1 and~10.2 and Lemma~10.6].
The full Gauss and correlation identities are
[loc. cit., Lemmas~12.9--12.10]. We use them with all prime powers,
common divisors, nonunit cases, zero frequencies and the original
coefficient-square measures. The equal-product difference is
formed before transformation; its principal and finite-character
means are combined with the diagonal before absolute integration,
as in [loc. cit., proof of Theorem~12.16].

\paragraph{The earlier moments.}
The inverse moments and the ordinary product moment are
\cite[Theorems~10.7, 11.2 and~12.16]{NF3}.
For the two ordinary factors and arbitrary bounded ordinary lengths,
the zero-prime case of the last theorem gives
\begin{equation}\label{vtwo:no-prime}
 \sum_u^{\operatorname{ind}(\psi_u)\ne1}
 \mathcal W(u)|S_{n_1,1}(u)S_{n_2,2}(u)|^2
 \ll Z^{M+\eps}\mathfrak S_J(1+H_{\rm in})^{J'}.
\end{equation}
For $z>0$, the same theorem applies outside $\Theta$ under
\[
 d+6\kappa z\le M,\qquad 13/18\le\kappa\le1,
\]
with $\beta_*(F)\le(1+\kappa)/2$ when $\kappa<1$.
Here
\[
 \beta_*(F)=\sup\bigl(\{1/2\}\cup
 \{\Rea\rho:L_F(\rho,\nu)=0,\ \nu\text{ primitive of finite order},
                 \ \rho\text{ nontrivial}\}\bigr),
\]
with principal poles excluded. By [loc. cit., Theorem~17.1],
$\beta_*(F)\le B_\flat$. Choose
\begin{equation}\label{vtwo:old-kappa}
 \kappa_1=0.749774<3/4,\qquad p_1=6\kappa_1,
 \qquad B_\flat<0.87488664704<\frac{1+\kappa_1}{2}=0.874887.
\end{equation}
Appendix~\ref{vtwo:provenance} verifies the strict numerical
inequality. The pointwise prime estimate
[loc. cit., Lemma~12.7] therefore gives
\[
 |Q|^2\ll Z^{\kappa_1 z+\eps}
 \qquad\bigl(\operatorname{ind}(\psi_u)\notin\Theta\bigr).
\]
The complete common coprimality expansion is
[loc. cit., Lemma~12.5]. These estimates retain their finite
seminorms and polynomial norm-twist height dependence.

\subsection{The detector and comparison theorems}
\label{vtwo:earlier-comparison}
In this subsection, we recall the estimates applied in Sections~\ref{vtwo:profiles} and~\ref{vtwo:sc:section}.
The simultaneous detector and its Sobolev estimate are
\cite[Lemmas~13.7 and~13.9]{NF3}. They supply ordinary and
inverse detected factors with a common length cutoff. The estimates hold
for a common finite derivative family before the detecting test
function is evaluated at each parameter.

The approximate functional equation and correction strip are
\cite[Lemmas~14.2 and~13.10]{NF3}. Reflections retain the whole
character, conductor, root number and smooth weight. In
Section~\ref{vtwo:profiles}, we extend the contour interval using
the compact-strip argument of \cite[Lemmas~5.1--5.2]{V14}.

The direct estimate and comparison are
\cite[Proposition~13.4 and Lemma~13.11]{NF3}.
The averaged numerator, its longer-length bound and the refined
comparison are [loc. cit., Propositions~14.3 and~14.6 and
Lemmas~14.7--14.8].
Section~\ref{vtwo:sc:section} records their exponent functions
and proves the improved inequalities. Section~\ref{vtwo:principal}
verifies the principal Euler product on the contours used here.

The Mellin identity is \cite[(13.13)]{NF3}; the continuation
argument and general-field descent are [loc. cit., Theorem~13.15 and Proposition~19.1].
Section~\ref{vtwo:continuation} applies this identity with the
new saving and gives the descent explicitly. We use full abelian
class-field factorizations and the standard analytic properties
of finite-order Hecke $L$-functions, including the positive simple
residue of each Dedekind zeta function \cite{MilneCFT}.

\subsection{The order of parameter choices}
\label{vtwo:choices}
In this subsection, we specify the order of choices in the moment argument of Section~\ref{vtwo:mom:section} and the comparison in Section~\ref{vtwo:sc:section}.

Fix numerical aggregate length bounds and a requested exponent
loss. The subsidiary finite recursion depths, positive slope
gaps and mesh of the original prime lengths are chosen in that order, before
the actual finite factor list. The fixed arithmetic data and
finite coefficient and test-function families then determine constants
and test orders. At a comparison, fix the actual common
test functions and finite presentation before selecting amplitude bins
or subsets. The external height exponent is chosen only after
those finite orders. Thus the numerical mesh precedes the arithmetic
data, while the constants and test orders may depend on them.

The field, finite coefficient characters and angular types are fixed.
The ordinary coefficient families are those of
\eqref{vtwo:ordinary-definition}. The operator theorem also allows
arbitrary common coefficients, subject to its stated square-mass bound.

\paragraph{Local and global notation.}
As in \cite{V14}, local factor lengths and global comparison
parameters are distinguished by their sections:
\[
\begin{array}{c|c|c}
 &\text{ordinary moment calculations}&\text{global comparison}\\\hline
 w&\text{marked prime length}&\text{numerator contour variable}\\
 T,S&\text{local principal lengths}&T=2l_y-h,\ S=S(R)\\
 R&\text{common-character conductor length}&\text{class-count exponent}\\
 q&\text{displayed radical length}&N\mathfrak p\text{ in local Euler factors}.
\end{array}
\]
The exponents $n_i,z,m,q$ in the moment estimates are measured
relative to $Z$. In the scalar comparison, ordinary and inverse
lengths are measured relative to $U=Z^\rho$; thus $U^m=Z^{\rho m}$.
The averaging lengths are $X=Z^{l_x}$ and $Y=Z^{l_y}$.

\section{A selected ideal-character operator}
\label{vtwo:op:section}

In this section, we prove the selected operator and restore ordinary
sixth powers. We use the field and ring of $S$-integers fixed in
Section~\ref{vtwo:inputs}. Ideals in this
section are integral exterior ideals, hence are coprime to the
fixed set $S$. Their norms are denoted by $\mathrm N\mathfrak a$.
We use the allowed generators and the zero-extended characters
$\chi_{\mathfrak a}(\mathfrak n)$ of \cite[Lemma~3.4]{NF3}. In particular,
\begin{equation}\label{vtwo:op:multiplicativity}
 \chi_{\mathfrak a\mathfrak b}(\mathfrak n)
 =\chi_{\mathfrak a}(\mathfrak n)\chi_{\mathfrak b}(\mathfrak n),
 \qquad
 \chi_{\mathfrak a}(\mathfrak b)=\chi_{\mathfrak b}(\mathfrak a).
\end{equation}
The identities include natural zeros, with the allowed-generator
reciprocity of \cite[Lemma~3.4]{NF3}.
An index is called sixth-power-free if its valuations belong to
$\{0,1,\ldots,5\}$. A natural character with a sixth-power factor
still vanishes at the primes of that factor.

All norm lengths and all displayed fixed moduli are bounded by
fixed powers of a parameter $Z$. We suppress arbitrarily small
powers of $Z$, but retain every fixed positive exponent in the
argument. Constants may depend on the fixed arithmetic data,
finite coefficient families, smooth test functions and requested finite
orders. The order in which these objects are fixed is specified
below. An operator norm is always a squared $\ell^2$ operator norm.

\subsection{Fine selection and its inheritance}
\label{vtwo:op:selection-section}
In this subsection, we define the selected parameter sets used in Theorem~\ref{vtwo:op:selected}.

\begin{definition}\label{vtwo:op:descriptor}
A fine descriptor is a finite list of common prime polynomials
\[
 Q_j(\mathfrak k)=
 \sum_{\mathfrak p}
  b_j(\mathfrak p)(\mathrm N\mathfrak p)^{-1/2}
  \chi_{\mathfrak k}(\mathfrak p)
  W_j(\mathrm N\mathfrak p/Z^{z_j}),
 \qquad 0<z_j\le\eta.
\]
The coefficients are bounded, the test functions have fixed compact
support in $(0,\infty)$, and the list is fixed independently of
the moving parameter. Fixed characters, common natural deletions and
norm twists may be included in $b_j$. Put $z=\sum_jz_j$.
A family $\mathcal E$ is selected at slope $K$ by this descriptor
if
\begin{equation}\label{vtwo:op:selection}
 \prod_j|Q_j(\mathfrak k)|^2\ge Z^{Kz}
 \qquad(\mathfrak k\in\mathcal E).
\end{equation}
We require a fixed positive lower bound for $z$. Further restrictions
on $\mathcal E$ are permitted.
\end{definition}

Bounded coefficients here may be replaced by any fixed
divisor-bounded coefficient class with the same convolution-energy
property. The prime formulation suffices for the applications.
The constants are uniform in the values of the bounded coefficients.
The number of factors and their positive widths are fixed finite
data; neither is allowed to vary with $Z$ after the theorem has
been applied.

For a selected parameter set define
\begin{equation}\label{vtwo:op:norm-definition}
 \mathcal N_{\mathcal E}(X)=
 \sup_{a\ne0}
 \frac{\displaystyle\sum_{\mathfrak k\in\mathcal E}
   \left|\sum_{\mathrm N\mathfrak n\le X}
           a_{\mathfrak n}\chi_{\mathfrak k}(\mathfrak n)\right|^2}
      {\displaystyle\sum_{\mathrm N\mathfrak n\le X}
           |a_{\mathfrak n}|^2}.
\end{equation}
The source includes the unit ideal and every ordinary ideal. No
power-free restriction is placed on $\mathfrak n$.

\begin{lemma}[Literal quotient selection]\label{vtwo:op:inheritance}
Fix an ideal $\mathfrak D$ and a subfamily of original parameters of
the form $\mathfrak k=\mathfrak D\mathfrak v$. Its quotient parameters
are selected by the same descriptor with $b_j(\mathfrak p)$ replaced
by $b_j(\mathfrak p)\chi_{\mathfrak D}(\mathfrak p)$.
The widths and the lower bound in \eqref{vtwo:op:selection} are
unchanged, and coefficient-square masses do not increase.
\end{lemma}
\begin{proof}
By \eqref{vtwo:op:multiplicativity},
\[
 Q_j(\mathfrak D\mathfrak v)=Q_j^{\mathfrak D}(\mathfrak v),\qquad
 b_j^{\mathfrak D}(\mathfrak p)=b_j(\mathfrak p)\chi_{\mathfrak D}(\mathfrak p),
 \qquad |b_j^{\mathfrak D}(\mathfrak p)|^2\le|b_j(\mathfrak p)|^2.
\]
This identity retains all natural zeros and inherited restrictions,
including those arising from the coprimality expansion.
\end{proof}

\begin{lemma}[Finite word amplification]\label{vtwo:op:amplification}
Let the fine mesh be at most $\eta$. Uniformly for target widths
$0\le w\le w_{\max}$, with $w_{\max}$ fixed, one has, with an arbitrarily small
subsidiary loss,
\begin{equation}\label{vtwo:op:amplification-equation}
 \mathcal N_{\mathcal E}(X)
 \ll Z^{\eps-Kw+O(\eta)}
       \sup_{w\le w'\le w+O(\eta)}
       \mathcal N_{\mathcal E}(XZ^{w'}).
\end{equation}
This holds for every literal quotient family in
Lemma~\ref{vtwo:op:inheritance}.
\end{lemma}
\begin{proof}
By \eqref{vtwo:op:selection}, partition $\mathcal E$ into finitely many sets
$\mathcal E_j$ with
\[
 |Q_j(\mathfrak k)|^2\ge Z^{Kz_j}\quad(\mathfrak k\in\mathcal E_j).
\]
Fix $j$ and put $l=\lceil w/z_j\rceil$. Then
\[
 w\le lz_j<w+z_j,\qquad
 |Q_j(\mathfrak k)^l|^2\ge Z^{Klz_j},\qquad
 \operatorname{supp}(a*\operatorname{coeff}(Q_j^l))
 \subset\{\mathrm N\mathfrak n\ll XZ^{lz_j}\}.
\]

Let $d_{\mathfrak p}$ be the coefficients of $Q_j$ and let
$c=a*d^{*l}$. Cauchy's inequality over factorizations gives
\[
 \begin{aligned}
 \sum_{\mathfrak n}|c_{\mathfrak n}|^2
 &\le\sup_{N\mathfrak n\ll XZ^{lz_j}}\tau_{l+1,F}(\mathfrak n)
   \sum_{\mathfrak n_0,\mathfrak p_1,\ldots,\mathfrak p_l}
       |a_{\mathfrak n_0}|^2\prod_{i=1}^l|d_{\mathfrak p_i}|^2\\
 &\ll Z^\eps\|a\|_2^2
       \left(\sum_{\mathfrak p}|d_{\mathfrak p}|^2\right)^l
 \ll Z^\eps\|a\|_2^2.
 \end{aligned}
\]
Here $\tau_{l+1,F}$ counts ordered ideal factorizations. The degree $l$
is fixed after the positive widths; the divisor bound and the centrally
normalized prime square mass give the last line. Apply the longer-source
norm and divide by $Z^{Klz_j}$. Since $0\le lz_j-w<\eta$, this proves
\eqref{vtwo:op:amplification-equation}. Quotient coefficients obey the
same square-mass bound by Lemma~\ref{vtwo:op:inheritance}.
\end{proof}

In the dual Gram matrix, we transform the complete ordinary sum
before imposing the selected parameter restriction.

\subsection{Primitive summation and the initial norm}
\label{vtwo:op:primitive-section}
In this subsection, we derive the initial estimate used in the reflection argument of Section~\ref{vtwo:op:squarefree-section}.

Fix one finite packet of the data at $S$ and of the allowed
generators. The primitive ratio of two distinct sixth-power-free
good indices is nonprincipal: at some good prime their inertia
digits differ. Any bounded multiplicity arising from presentation
data is grouped before forming the parameter family. Common finite
characters and norm modes disappear from this ratio.

\begin{lemma}[Primitive complete-column transformation]
\label{vtwo:op:primitive}
Let $\omega$ be a nonprincipal primitive finite-order character
whose good conductor has norm $Q$. Let $V$ be a fixed smooth norm
test function, or a nonnegative smooth majorant equal to one near zero
and supported in $[0,2]$. The primitive ideal functional equation
in \cite[Lemma~18.1(2)]{NF3} gives
\begin{equation}\label{vtwo:op:primitive-equation}
 \sum_{\mathfrak n}\omega(\mathfrak n)V(\mathrm N\mathfrak n/X)
 =\frac{X}{\sqrt Q}\epsilon(\omega)
   \sum_{\mathfrak n}\overline\omega(\mathfrak n)
                  \widetilde V(\mathrm N\mathfrak n X/Q).
\end{equation}
Fixed bad-place factors are included in a finite common test function
list. The dual test function is rapidly decreasing at infinity and is
$O_\eps(y^{-\eps})$ near zero, with the corresponding finite
derivative bounds. If a common natural deletion is expanded at an
ideal of norm $R$, the prefactor and natural dual scale are
\begin{equation}\label{vtwo:op:deletion-scale}
                  \frac{X}{R\sqrt Q},\qquad \frac{QR}{X}.
\end{equation}
All its character values and zeros are retained.
\end{lemma}
\begin{proof}
Finite order at the complex places has trivial archimedean type.
Write $G_\omega(s)$ for the fixed completion factor, with the factors
at $S$ included in the common test functions. The functional equation gives
\[
 L(s,\omega)=\epsilon(\omega)Q^{1/2-s}
 \frac{G_{\overline\omega}(1-s)}{G_\omega(s)}L(1-s,\overline\omega).
\]
Mellin inversion and $s\mapsto1-s$ yield
\[
 \begin{aligned}
 \sum_{\mathfrak n}\omega(\mathfrak n)V(N\mathfrak n/X)
 &=\frac1{2\pi i}\int_{(c)}L(s,\omega)\widehat V(s)X^s\,ds\\
 &=\frac{X\epsilon(\omega)}{\sqrt Q}
   \sum_{\mathfrak n}\overline\omega(\mathfrak n)
        \widetilde V(N\mathfrak n X/Q),\\
 \widetilde V(y)&=\frac1{2\pi i}\int_{(c)}
 \widehat V(1-s)\frac{G_{\overline\omega}(s)}{G_\omega(1-s)}y^{-s}\,ds,
 \qquad c>1.
 \end{aligned}
\]
When $V=1$ near zero, $\widehat V$ has a simple pole at zero.
Since $r_F\ge1$ and the nonprincipal completed function is entire,
\[
 \operatorname{ord}_{s=0}L(s,\omega)\ge r_F,\qquad
 \operatorname*{Res}_{s=0}\{L(s,\omega)\widehat V(s)X^s\}=0.
\]
The reciprocal gamma factor likewise cancels the apparent pole of
$\widehat V(1-s)$ at $s=1$. Contour shifts and Stirling give, for fixed $j,A$,
\[
 |(y\partial_y)^j\widetilde V(y)|
 \ll_{j,A,\eps}\begin{cases}y^{-\eps},&0<y\le1,\\y^{-A},&y\ge1.\end{cases}
\]
For a fixed squarefree $\mathfrak d$,
\[
 \sum_{(\mathfrak n,\mathfrak d)=1}\omega(\mathfrak n)V(N\mathfrak n/X)
 =\sum_{\mathfrak r\mid\mathfrak d}\mu_F(\mathfrak r)\omega(\mathfrak r)
   \sum_{\mathfrak m}\omega(\mathfrak m)V(N\mathfrak m/(X/N\mathfrak r)).
\]
Thus $R=N\mathfrak r$ replaces $X$ by $X/R$, giving
\eqref{vtwo:op:deletion-scale}, with every zero multiplier retained.
\end{proof}

We record explicitly how test functions will be separated. On a dual
annulus $\mathrm N\mathfrak n\asymp Y$, the conductor is a fixed
dyadic scale times compact norm ratios from the two parameter variables.
A smooth Mellin expansion in those ratios writes the transformed
kernel as a common integral of a bounded source coefficient and
two bounded parameter multipliers. Its measure has finite weighted mass
for any fixed finite collection of seminorms. If $Y_0=QR/X$,
that mass is bounded by
\begin{equation}\label{vtwo:op:profile-mass}
 C_{A,\eps}Z^\eps(1+Y/Y_0)^{-A}.
\end{equation}
The same expansion is made before either of two operator norms
is applied. Norm modes then have modulus one, and their annular
derivatives produce only fixed powers of logarithms.

Only nonzero ideal annuli $Y\ge1$ occur. For $b>0$ and $A>b$,
\[
 \sum_{Y\ge1\ {\rm dyadic}}Y^b(1+Y/Y_0)^{-A}
 \ll_{A,b}\begin{cases}Y_0^A\le Y_0^b,&Y_0<1,\\Y_0^b,&Y_0\ge1.\end{cases}
\]
Thus \eqref{vtwo:op:profile-mass} gives the same envelope on both ranges.

\begin{lemma}[Initial bound]\label{vtwo:op:initial}
For every subset of natural sixth-power-free parameters of norm at most
$H$, and every $X\ge1$ in the fixed polynomial range,
\begin{equation}\label{vtwo:op:initial-equation}
                  \mathcal N_{\mathcal E}(X)
                  \ll Z^\eps(X+H^2).
\end{equation}
No selection hypothesis is required.
\end{lemma}
\begin{proof}
Use the nonnegative majorant of Lemma~\ref{vtwo:op:primitive} and
its complete-source Gram matrix $G$. Then
\[
 G_{\mathfrak k,\mathfrak k}\ll Z^\eps X,\qquad
 Q\ll H^2,\qquad\#\mathcal E\ll Z^\eps H.
\]
For each off-diagonal deletion term, put $Y_0=QR/X$. By
\eqref{vtwo:op:profile-mass} and ideal counting, including $Y_0<1$,
\[
 |G_{\mathfrak k,\mathfrak k'}|
 \ll Z^\eps\sum_{\rm deletions}\frac{X}{R\sqrt Q}Y_0
 \ll Z^\eps\sqrt Q\ll Z^\eps H.
\]
The deletion divisors have subpower multiplicity. Schur's bound gives
\[
 \mathcal N_{\mathcal E}(X)\le\|G\|
 \le\sup_{\mathfrak k}\sum_{\mathfrak k'}|G_{\mathfrak k,\mathfrak k'}|
 \ll Z^\eps(X+H^2).
\]
\end{proof}

\subsection{Squarefree reflection}
\label{vtwo:op:squarefree-section}
In this subsection, we prove the squarefree estimate used in Section~\ref{vtwo:op:colours-section}.

We first work with squarefree parameters in one dyad of norm $H$.
All estimates in the following lemma are required on the literal
inherited selected families of Lemma~\ref{vtwo:op:inheritance}.
They are also required after further parameter restrictions and bounded
parameter multipliers. These do not increase an operator norm.

\begin{lemma}[Hereditary reflection]\label{vtwo:op:reflection}
Suppose, for some $q\ge1-K$ and $1/2<K<1$, that every such
squarefree quotient family with parameter bound $H'$ satisfies
\[
 \mathcal N(Y)\ll Z^\eps\{Y+(H')^qY^K\}
\]
throughout the fixed polynomial source range. Then, for $X\ge H$,
\begin{equation}\label{vtwo:op:reflected-envelope}
 \mathcal N_{\mathcal E}(X)
 \ll Z^\eps\{X+H^{q+2K-1}X^{1-K}\}.
\end{equation}
The loss can be prescribed separately at each use.
\end{lemma}
\begin{proof}
Keep the diagonal of the complete-source Gram matrix separately;
it is $O(Z^\eps X)$. For an off-diagonal pair, write
\[
 \mathfrak k=\mathfrak D\mathfrak a,\quad
 \mathfrak k'=\mathfrak D\mathfrak b,\quad
 (\mathfrak a,\mathfrak b)=1,\quad D=N\mathfrak D,\quad
 Q\asymp H^2/D^2.
\]
The common radical remains a natural deletion. For its divisor of norm $R$,
Lemma~\ref{vtwo:op:primitive} gives
\begin{equation}\label{vtwo:op:squarefree-scales}
           \frac{XD}{RH},\qquad
           Y_0=\frac{H^2R}{XD^2}.
\end{equation}
Coprime CRT and reciprocity give the root-number cross factor
\[
 \chi_{\mathfrak a}(\mathfrak b)
 \overline{\chi_{\mathfrak b}(\mathfrak a)}=1.
\]
All remaining root numbers, different factors and finite-packet factors
are bounded separate parameter multipliers; cf.~\cite[Lemma~12.9]{NF3}.

Separate the common test function first. Extend this expression to all
pairs using the declared norm product and the separate multipliers,
then insert
\begin{equation}\label{vtwo:op:artificial-coprimality}
 1_{(\mathfrak a,\mathfrak b)=1}
   =\sum_{\mathfrak t\mid\mathfrak a,\mathfrak b}
          \mu_F(\mathfrak t).
\end{equation}
The expansion restores the coprime expression before any inequality;
no primitive conductor formula is used on the added pairs. Subtract the
omitted pair $(\mathfrak a,\mathfrak b)=(1,1)$ separately; the same
estimate below bounds this single term. For each remaining term,
\[
 \mathfrak a=\mathfrak t\mathfrak a',\quad
 \mathfrak b=\mathfrak t\mathfrak b',\quad
 H'\le\frac{H}{D N\mathfrak t}\le\frac HD.
\]
Lemma~\ref{vtwo:op:inheritance} gives the descriptor at
$\mathfrak D\mathfrak t\mathfrak a'$. The common $\mathfrak t$-characters
retain their dual-source zeros; no new coprimality restriction is imposed
on $\mathfrak a'$.

For the restricted original coefficient vectors $\alpha_i,\beta_i$,
Cauchy and the two inductive operator estimates give
\[
 |\mathcal B_i|\ll Z^\eps\frac{XD}{RH}
 \{Y_0+(H/D)^qY_0^K\}\|\alpha_i\|_2\|\beta_i\|_2.
\]
The linear term is $H/D\le X$; the nonlinear term is
\begin{equation}\label{vtwo:op:squarefree-budget}
 H^{q+2K-1}X^{1-K}D^{1-q-2K}R^{K-1}.
\end{equation}
Since $q\ge1-K$ and $K<1$,
\[
 1-q-2K\le-K<0,\qquad K-1<0.
\]
The same estimate holds for $Y_0<1$ by the kernel tails.
For each original parameter, the choices
$\mathfrak D\mathfrak t\mid\mathfrak k$ and $\mathfrak r\mid\mathfrak D$
are divisor-many. Hence
\[
 \sum_i\|\alpha_i\|_2^2\ll Z^\eps\|\alpha\|_2^2,\qquad
 \sum_i\|\beta_i\|_2^2\ll Z^\eps\|\beta\|_2^2,
 \quad
 \sum_i\|\alpha_i\|_2\|\beta_i\|_2
 \ll Z^\eps\|\alpha\|_2\|\beta\|_2.
\]
Summing the dyadic decompositions and the common Mellin measure proves
\eqref{vtwo:op:reflected-envelope}.
\end{proof}

\begin{proposition}[Selected squarefree norm]
\label{vtwo:op:squarefree}
Fix a compact interval $[K_0,K_1]\subset(1/2,1)$.
For a sufficiently fine original mesh, selected squarefree parameters
of norm at most $H$ satisfy
\begin{equation}\label{vtwo:op:squarefree-final}
 \mathcal N_{\mathcal E}(X)
       \ll Z^\eps\{X+H^{1-K}X^K\},
 \qquad K\in[K_0,K_1].
\end{equation}
The assertion is hereditary in the sense of
Lemma~\ref{vtwo:op:inheritance}.
\end{proposition}
\begin{proof}
Initially Lemma~\ref{vtwo:op:initial} gives the all-source
envelope $X+H^2X^K$ for $X\ge1$. Suppose an all-source
envelope with parameter exponent $q\ge1-K$ is known, and put
$a=q+2K-1$. Lemma~\ref{vtwo:op:reflection} gives
$X+H^aX^{1-K}$ for $X\ge H$.
Set $L=H^{a/K}$, which is at least $H$.
For $X\ge L$ the reflected bound is $O(Z^\eps X)$.
For $X<L$, amplify to source length $L$, within one mesh
excess length, by Lemma~\ref{vtwo:op:amplification}. The result is
\[
 \mathcal N_{\mathcal E}(X)
 \ll Z^{\eps+O(\eta)}X^K L^{1-K}
 = Z^{\eps+O(\eta)}X^K
       H^{(1-K)(q+2K-1)/K}.
\]
Consequently the parameter exponent is replaced by
\begin{equation}\label{vtwo:op:recurrence}
 q_{l+1}=\frac{1-K}{K}(q_l+2K-1),\qquad
 q_l-(1-K)=\left(\frac{1-K}{K}\right)^l(q_0-(1-K)),
 \quad q_0=2.
\end{equation}
Let $H\le Z^{C_H}$ and
$\vartheta=\max_{K\in[K_0,K_1]}(1-K)/K<1$. Choose a fixed $n$ with
\[
 C_H\vartheta^n\max_{K\in[K_0,K_1]}\{2-(1-K)\}<\eps/3.
\]
Then $H^{q_n-(1-K)}\le Z^{\eps/3}$. All intermediate source lengths
are polynomially bounded. Divide the remaining loss among the $n$
reflections and amplifications, and choose the mesh within that allocation.

For the small quotient bounds, choose $\xi>0$ within the final loss.
Trivial matrix estimation gives
\[
 H'\le Z^\xi\quad\Longrightarrow\quad
 \mathcal N(Y)\ll Z^{\xi+\eps}Y.
\]
For $H'>Z^\xi$, the contraction depth is uniform. The mesh is measured
in the original $Z$-units. Fixed positive prime widths give finite word
degrees, so the divisor estimates have arbitrarily small exponents with
constants depending on those degrees. This proves the stated order of choices.
\end{proof}

\subsection{The twenty-five shared cells}
\label{vtwo:op:colours-section}
In this subsection, we extend the squarefree estimate of Proposition~\ref{vtwo:op:squarefree} to sixth-power-free parameters.

We now pass from squarefree parameters to natural sixth-power-free
parameters. Write uniquely
\begin{equation}\label{vtwo:op:colours}
 \mathfrak k=\prod_{i=1}^5\mathfrak k_i^i,
 \qquad \mathfrak k_i\text{ squarefree},\qquad
 (\mathfrak k_i,\mathfrak k_j)=1\quad(i\ne j).
\end{equation}
Partition into common norm boxes for the five colours. Cauchy's
inequality over those logarithmically many boxes reduces the
norm to a single box on both sides. Write its first-colour cap
as $U$ and the product of its other four caps as $V$.
The natural-index bound gives
\begin{equation}\label{vtwo:op:height}
                         UV^2\ll H.
\end{equation}

For a pair of parameters fix all ideals
$\mathfrak g_{ij}=(\mathfrak k_i,\mathfrak k'_j)$.
They are pairwise coprime. The exact residual digit in their
primitive ratio is the following table, read modulo six:
\begin{equation}\label{vtwo:op:twentyfive-table}
\begin{array}{c|ccccc}
 i\backslash j&1&2&3&4&5\\ \hline
 1&0&5&4&3&2\\
 2&1&0&5&4&3\\
 3&2&1&0&5&4\\
 4&3&2&1&0&5\\
 5&4&3&2&1&0
\end{array}
\end{equation}
A diagonal cell cancels in the primitive inducing character but
remains a common source deletion. Every off-diagonal cell has
conductor exponent one, including digits two, three and four.
This follows from tame Kummer ramification at the good primes.
There is no deletion of its natural zero when the inducing
character is formed.

Put
\begin{equation}\label{vtwo:op:shared-products}
 G=\prod_{i,j}\mathrm N\mathfrak g_{ij},\qquad
 F=\prod_{i\ne j}\mathrm N\mathfrak g_{ij},\qquad
 G_L=\prod_j\mathrm N\mathfrak g_{1j},\qquad
 G_R=\prod_i\mathrm N\mathfrak g_{i1}.
\end{equation}
Then $F\le G$, $G_L,G_R\le G$. The two residual radical
scales are comparable to $UV/G$. Hence the primitive good
conductor has norm
\begin{equation}\label{vtwo:op:full-conductor}
                         Q\asymp F(UV/G)^2.
\end{equation}
The numbers of possible residual higher-colour tuples on the
left and right are, respectively, at most
\begin{equation}\label{vtwo:op:higher-counts}
              Z^\eps V G_L/G,\qquad Z^\eps V G_R/G.
\end{equation}
Indeed the product of the left higher residual ideals has norm
at most a fixed multiple of $VG_L/G$. Each product ideal has
divisor-many allocations to four pairwise coprime colours. The
right side is identical. This counts actual higher tuples, not
independently chosen parameter families for their individual factors.

\begin{lemma}[Root phases on a fixed shared table]
\label{vtwo:op:phases}
After fixing the finite packets and the shared table, the root
number of the primitive ratio has no mixed factor between the
two residual first-colour variables. If the higher tuples are
also fixed, all other factors involving a first-colour variable
are bounded multipliers on that variable alone. The remaining
higher--higher factor has modulus at most one.
\end{lemma}
\begin{proof}
For coprime residual components of colours $i,j$, CRT and reciprocity give
\[
 C_{ij}(\mathfrak a,\mathfrak b)
 =\chi_{\mathfrak a}(\mathfrak b)^i
  \chi_{\mathfrak b}(\mathfrak a)^{-j}
 =\chi_{\mathfrak a}(\mathfrak b)^{i-j},\qquad C_{11}=1.
\]
The opposite functional-equation convention conjugates this identity.
Fix the higher tuples $\mathcal A=(\mathfrak a_2,\ldots,\mathfrak a_5)$,
$\mathcal B=(\mathfrak b_2,\ldots,\mathfrak b_5)$ and the shared factors.
For the primitive root number, the CRT factorization therefore has the form
\[
 \epsilon_*(\mathfrak k,\mathfrak k')
 =C_{\mathcal A,\mathcal B}\,
   u_{\mathcal A,\mathcal B}(\mathfrak a_1)
   v_{\mathcal A,\mathcal B}(\mathfrak b_1),\qquad
 |C_{\mathcal A,\mathcal B}|\le1,\quad |u|,|v|\ll1.
\]
Here $C_{\mathcal A,\mathcal B}$ contains the higher--higher crossings;
$u,v$ contain the first--higher crossings, shared factors and separate
root numbers. The different, class and bad-place factors belong to the
fixed finite packets. No factor depends jointly on
$\mathfrak a_1,\mathfrak b_1$.
\end{proof}

\begin{lemma}[Natural near range]\label{vtwo:op:natural-near}
For selected natural sixth-power-free parameters of norm at most $H$,
\begin{equation}\label{vtwo:op:natural-near-equation}
                \mathcal N_{\mathcal E}(X)\ll Z^\eps X
                \qquad(X\ge H),
\end{equation}
uniformly for $K$ in a fixed compact subinterval of $(1/2,1)$.
\end{lemma}
\begin{proof}
Keep the original Gram diagonal separately. For each shared table and
deletion divisor of norm $R$, \eqref{vtwo:op:full-conductor} gives
\begin{equation}\label{vtwo:op:natural-scales}
 \frac{XG}{RUV\sqrt F},\qquad
 T_0=\frac{FU^2V^2R}{G^2X}
\end{equation}
Separate the common kernel in both full residual radical ratios.
Fix the higher tuples $\mathcal A,\mathcal B$. By
Lemma~\ref{vtwo:op:phases}, the remaining root factors are bounded
separate first-colour multipliers. The parameter bounds and higher-tuple counts are
\[
 \begin{gathered}
 H_L=U/G_L,\qquad H_R=U/G_R,\\
 N_L\ll Z^\eps VG_L/G,\qquad N_R\ll Z^\eps VG_R/G,\qquad
 \sqrt{N_LN_R}\ll Z^\eps V\sqrt{G_LG_R}/G.
 \end{gathered}
\]
Write the original parameters as
$\mathfrak k=\mathfrak D_L\mathfrak a_1$ and
$\mathfrak k'=\mathfrak D_R\mathfrak b_1$, with their own higher and
shared factors in $\mathfrak D_L,\mathfrak D_R$. Then
\[
 Q_j^L(\mathfrak a_1)=Q_j(\mathfrak D_L\mathfrak a_1),\qquad
 Q_j^R(\mathfrak b_1)=Q_j(\mathfrak D_R\mathfrak b_1).
\]
Coprimality with the opposite higher tuple remains a parameter restriction.
Expand coprimality between the two first-colour variables by
\eqref{vtwo:op:artificial-coprimality}, as in Lemma~\ref{vtwo:op:reflection}.
The quotient bounds only decrease, and all dual-source zeros remain.
For each actual dual annulus $Y\ge1$,
Proposition~\ref{vtwo:op:squarefree} gives
\[
 \sqrt{\mathcal N_L(Y)\mathcal N_R(Y)}
 \ll Z^\eps\{Y+U^{1-K}Y^K\}.
\]
The common kernel measure satisfies \eqref{vtwo:op:profile-mass}; for $A>1$,
\[
 \sum_{Y\ge1\ {\rm dyadic}}(1+Y/T_0)^{-A}
       \{Y+U^{1-K}Y^K\}
 \ll_A T_0+U^{1-K}T_0^K.
\]
Cauchy in the common dual source and then in $\mathcal A,\mathcal B$
therefore bounds each contribution by
\begin{equation}\label{vtwo:op:natural-packet}
 Z^\eps\frac{X\sqrt{G_LG_R}}{RU\sqrt F}
       \{T_0+U^{1-K}T_0^K\}
       \|\alpha\|_2\|\beta\|_2.
\end{equation}
The linear part is
\begin{equation}\label{vtwo:op:natural-linear}
           UV^2\frac{\sqrt{FG_LG_R}}{G^2}\le UV^2\ll H\le X.
\end{equation}
and the nonlinear part is
\begin{equation}\label{vtwo:op:natural-nonlinear}
 X^{1-K}(UV^2)^K R^{K-1}
       \frac{F^{K-1/2}\sqrt{G_LG_R}}{G^{2K}}.
\end{equation}
Indeed,
\[
 \frac{F^{K-1/2}\sqrt{G_LG_R}}{G^{2K}}
 \le G^{1/2-K}\le1,\qquad R^{K-1}\le1,\qquad
 X^{1-K}(UV^2)^K\ll X^{1-K}H^K\le X.
\]
The tails in \eqref{vtwo:op:profile-mass} include $T_0<1$.
For every original parameter, the number of shared-table and divisor
assignments is at most
\[
 6^{\omega_F(\operatorname{rad}\mathfrak k)}\tau_F(\mathfrak k)^C
 \ll Z^\eps,
\]
where $\omega_F$ counts distinct prime divisors and $\tau_F$ counts ideal
divisors. Consequently the restricted original energies satisfy
\[
 \sum_\iota\|\alpha_\iota\|_2^2\ll Z^\eps\|\alpha\|_2^2,\qquad
 \sum_\iota\|\beta_\iota\|_2^2\ll Z^\eps\|\beta\|_2^2.
\]
Cauchy in $\iota$, followed by the finite-packet and dyadic summations,
proves \eqref{vtwo:op:natural-near-equation}.
\end{proof}

The preceding argument holds for $1/2<K<1$. We state the
range needed for the ordinary moments below; their fixed
pointwise parameter satisfies $\kappa_1<3/4$.

\begin{theorem}[Selected operator on natural parameters]
\label{vtwo:op:selected}
Fix polynomial bounds for the parameter, source and displayed fixed
moduli, $\eps>0$, and a compact interval
$[K_0,K_1]\subset(1/2,3/4]$. There is an original fine mesh
$\eta>0$ such that the following holds. For a fixed finite
descriptor of positive total width, selected natural
sixth-power-free parameters of norm at most $H$ satisfy
\begin{equation}\label{vtwo:op:selected-equation}
 \sum_{\mathfrak k\in\mathcal E}
 \left|\sum_{\mathrm N\mathfrak n\le X}
           a_{\mathfrak n}\chi_{\mathfrak k}(\mathfrak n)\right|^2
 \ll Z^\eps\{X+H^{1-K}X^K\}
                  \sum_{\mathfrak n}|a_{\mathfrak n}|^2.
\end{equation}
Here $K\in[K_0,K_1]$, the source coefficients are arbitrary and
common, and every further parameter restriction is allowed. The result
holds on every literal inherited quotient family with its actual
descriptor. Common fixed characters, natural source coprimality conditions and norm
modes may be included in the coefficients. There is no principal
parameter exclusion in this operator theorem.
\end{theorem}
\begin{proof}
For $X\ge H$, Lemma~\ref{vtwo:op:natural-near} applies. For $1\le X<H$, use
Lemma~\ref{vtwo:op:amplification} with $w=\log_Z(H/X)$:
\[
 H\le XZ^{w'}\le HZ^{O(\eta)},\qquad
 \mathcal N_{\mathcal E}(X)
 \ll Z^{\eps+O(\eta)}(X/H)^KH
 =Z^{\eps+O(\eta)}H^{1-K}X^K.
\]
Choose the mesh after allocating the loss, as in
Proposition~\ref{vtwo:op:squarefree}.

The bounded-source and empty-family cases follow directly.
All quotient and coefficient assertions have been preserved at
each preceding step.
\end{proof}

\begin{remark}[Uniformity and finite orders]\label{vtwo:op:orders}
First fix the desired global loss, the compact slope interval and
the numerical polynomial bounds. Choose a tiny global parameter-bound
threshold and the finite contraction depth, then the original mesh.
After that the arithmetic data, finite descriptor dictionary and
its positive widths are fixed. Word degrees and the required
derivative, Mellin-tail and height orders are then finite.
The constants and the sufficiently large lower threshold for $Z$
may depend on these fixed data. If a later application requires a
finite height range, it is fixed after these orders, in the order
of Section~\ref{vtwo:choices}.
The constants may depend on the distance of $K$ from $1/2$,
the number of factors and their positive widths. Each application
uses a finite iteration with these quantities fixed.
\end{remark}

\subsection{Actual ordinary products and sixth-power restoration}
\label{vtwo:op:restoration-section}
In this subsection, we deduce the ordinary-parameter estimates used in Section~\ref{vtwo:mom:section} from Theorem~\ref{vtwo:op:selected}.

We now distinguish the natural operator from the ordinary-parameter
terminal used in the moment recursion. Write the moving
presentation as
\[
 \psi_{\mathfrak k}=\nu\chi_{\mathfrak A}\chi_{\mathfrak k},
\]
with all literal natural zeros and, if present, a common extra
deletion retained. The displayed radical of the moving fixed
data has logarithmic size $q$. The moving parameter bound is $Z^m$;
its displayed allowance is $m+q$. More general finite products
of fixed powers are included in $\chi_{\mathfrak A}$ with their
original displayed radical, not redefined parameter by parameter.

Let $S_1,S_2$ be the ordinary sums in
\eqref{vtwo:ordinary-definition}, of lengths $Z^{n_1},Z^{n_2}$,
and put $d=n_1+n_2$. They are in the same moving-character
orientation after a whole-factor conjugation, when one is needed.
That conjugation includes its test function and norm mode. Let $Q$ be
the retained original prime product of total width $z$, and put
$A=d+z$. Each literal product is a common central ideal
polynomial: its coefficients are obtained by multiplicative
convolution, have squared mass $Z^\eps$, and have source length
at most a fixed multiple of $Z^d$ or $Z^A$, respectively.
This follows directly from the divisor bound, without modifying
either ordinary coefficient family.

The no-prime input used below is precisely
\cite[Theorem~12.16, the $z=0$
clause]{NF3}: on nonprincipal inducing parameters, the same two ordinary
sums, at arbitrary bounded plain lengths, have mean
$\ll Z^{u+q+\eps}$ for moving parameter bound $Z^u$.

\begin{lemma}[An extra sixth-power deletion]
\label{vtwo:op:sixth-deletion}
Fix an ordinary sixth-power part $\mathfrak c^6$ and write
$\mathfrak k=\mathfrak c^6\mathfrak v$, with
$\mathfrak v$ sixth-power-free. The descriptor and every actual
source factor acquire only the common natural deletion at
$\mathfrak c$. The no-prime mean for the two ordinary factors
remains $\ll Z^{u+q+\eps}$; the norm of $\mathfrak c$ is not
added to the displayed radical $q$. The primitive inducing
character and its nonprincipal exclusion are unchanged.
\end{lemma}
\begin{proof}
The identity
$\chi_{\mathfrak c^6}(\mathfrak n)=1_{(\mathfrak c,\mathfrak n)=1}$
is literal, even if $(\mathfrak c,\mathfrak v)\ne1$.
For each ordinary factor insert complete inclusion--exclusion:
\[
 S_{\mathfrak c}(X)=
 \sum_{\mathfrak e\mid\operatorname{rad}(\mathfrak c)}
 \frac{\mu_F(\mathfrak e)\psi^0_{\mathfrak v}(\mathfrak e)}
      {\sqrt{\mathrm N\mathfrak e}}
 S^0(X/\mathrm N\mathfrak e).
\]
The plain quotient remains unrestricted at the extracted divisor;
its original character zeros remain. The parameter multiplier is
bounded. The total root mass
$\sum_{\mathfrak e\mid\operatorname{rad}(\mathfrak c)}
(\mathrm N\mathfrak e)^{-1/2}$ is $Z^\eps$.
For $c_{\mathfrak e}=\mu_F(\mathfrak e)/\sqrt{N\mathfrak e}$, Minkowski
and the arbitrary-length no-prime estimate give
\[
 \|S_{1,\mathfrak c}S_{2,\mathfrak c}\|_{\ell^2(\mathfrak v)}
 \ll Z^{(u+q+\eps)/2}
 \left(\sum_{\mathfrak e\mid\operatorname{rad}(\mathfrak c)}
 |c_{\mathfrak e}|\right)^2
 \ll Z^{(u+q+\eps)/2}.
\]
The bounded parameter multipliers may be removed before the estimate.
This is the expansion of \cite[Lemma~12.5]{NF3}.

Deletion at a prime factor in a descriptor or a retained prime
sum is simply a bounded common coefficient. No deleted Euler
factor changes the primitive inducing character.
\end{proof}

\begin{theorem}[High-amplitude estimates on ordinary parameters]
\label{vtwo:op:restoration}
Assume the actual inducing characters are nonprincipal. Retain
the fixed test functions, finite norm modes and displayed support above.
Let $K$ lie in a fixed compact subinterval of $(1/2,3/4]$.

\begin{enumerate}
\item Suppose the retained product $Q$ itself selects the parameters
and is on a common amplitude bin
$Z^{Kz}\le|Q|^2\le Z^{Kz+\omega}$, where $\omega$ is
part of the allocated loss. Then the sum over ordinary parameters
$\mathrm N\mathfrak k\le Z^m$ satisfies
\begin{equation}\label{vtwo:op:whole-terminal}
 \sum_{\mathfrak k\in\mathcal E}|S_1S_2Q|^2
 \ll Z^{\eps+\omega+\max\{(1-K)m+KA,
                                 (m+q)/6+5A/6\}}.
\end{equation}

\item Suppose instead that an arbitrary nonempty original block
selects the parameters at slope $K$. It may be a deleted block and
need not be the whole retained $Q$. If the latter satisfies the
pointwise upper bound $|Q|^2\ll Z^{p z+\eps}$ on the selected
parameters, then
\begin{equation}\label{vtwo:op:block-terminal}
 \sum_{\mathfrak k\in\mathcal E}|S_1S_2Q|^2
 \ll Z^{\eps+\max\{(1-K)m+KA,
                             (m+q)/6+5A/6+pz/6\}}.
\end{equation}
For the original Hecke-compatible prime factors, if in addition
$\operatorname{ind}(\psi_{\mathfrak k})\notin\Theta$, one may take
$p=\kappa_1$ by \cite[Lemma~12.7]{NF3}. For the other nonprincipal inducing characters,
or for arbitrary bounded common prime coefficients, the choice
$p=1$ is available by absolute counting.
\end{enumerate}
Both assertions permit further parameter restrictions. Their no-prime
comparison is used only on the same two actual ordinary factors.
\end{theorem}
\begin{proof}
Write $\mathfrak k=\mathfrak c^6\mathfrak v$ uniquely and put
$s=\log_Z\mathrm N\mathfrak c$, $u=m-6s$.
There are at most $Z^{s+\eps}$ choices of $\mathfrak c$ in
its dyad. For each fixed choice, the selected natural operator
applies to $\mathfrak v$ with the common deletion described in
Lemma~\ref{vtwo:op:sixth-deletion}. All its descriptor widths
and selection lower bounds remain those of the actual block.

For the first assertion, apply the operator to $S_1S_2$ and
multiply by the upper bound for $Q$. Apply the no-prime comparison
on that same positive parameter subset, and then drop the subset in
this comparison alone. The resulting exponent, before optimizing
the sixth root, is
\begin{equation}\label{vtwo:op:whole-supremum}
 s+Kz+\min\{\max(d,(1-K)u+Kd),u+q\}.
\end{equation}
For $u\ge d$, use $s=(m-u)/6$ and
\[
 \frac{d}{du}\{(1-K)u+Kd-u/6\}=5/6-K>0.
\]
For $0\le u\le d$,
\[
 \min(d,u+q)-u/6\le5d/6+q/6,
\]
by splitting at $u=(d-q)_+$. Consequently the two ranges give
\[
 (1-K)m+K(d+z),\qquad
 (m+q)/6+5d/6+Kz\le(m+q)/6+5(d+z)/6,
\]
respectively, since $K\le3/4<5/6$.

For the second assertion, use the literal whole polynomial
$S_1S_2Q$ as the arbitrary common source in
Theorem~\ref{vtwo:op:selected}. It has length $Z^A$;
its selection descriptor remains the specified original block.
On the same positive subset the no-prime comparison, multiplied
by the stated upper bound for the retained $Q$, gives
$Z^{u+q+pz+\eps}$. The exponent to optimize is now
\begin{equation}\label{vtwo:op:block-supremum}
 s+\min\{\max(A,(1-K)u+KA),u+q+pz\}.
\end{equation}
The same calculation with $(d,q)$ replaced by $(A,q+pz)$ gives
\[
 \begin{aligned}
 &\sup_{0\le u\le m}\left\{\frac{m-u}{6}
 +\min\bigl(\max(A,(1-K)u+KA),u+q+pz\bigr)\right\}\\
 &\hspace{15mm}\le\max\{(1-K)m+KA,(m+q+pz)/6+5A/6\}.
 \end{aligned}
\]
This proves \eqref{vtwo:op:block-terminal}. Absolute prime counting
allows $p=1$; the fixed factor list and test functions affect only
the subsidiary loss.
\end{proof}

The extra term $\kappa_1z/6$ in the block-selected terminal is
essential when only a proper block is known to be heavy. It is
not removed by treating that block as if it were the whole
retained prime product. Conversely the whole-product amplitude
bin in \eqref{vtwo:op:whole-terminal} supplies its sharper plane
without that extra term. Neither terminal is a statement for
arbitrary ordinary coefficients in the baseline comparison,
nor does either assert an estimate for a selected Gauss-column
family. Those distinctions will be maintained in the moment
recursion.

\section{Ordinary product moments}
\label{vtwo:mom:section}

In this section, we prove the ordinary moment with prime coefficient
three and then coefficient two. We use the earlier moments of
Section~\ref{vtwo:earlier-moments} and
Theorems~\ref{vtwo:op:selected} and~\ref{vtwo:op:restoration}.
Retain the prime exponent in \eqref{vtwo:old-kappa}; in particular,
\begin{equation}\label{vtwo:mom:old-cap}
                         \frac12<\kappa_1<\frac34.
\end{equation}
The bound \(|Q|^2\ll Z^{\kappa_1z+\eps}\), with its polynomial
height factor, is \cite[Lemma~12.7]{NF3} outside $\Theta$.
We keep this pointwise parameter fixed throughout the two inductions.

Write \(m\) for the free ordinary parameter exponent, \(q\) for the full
displayed radical exponent, and
\[
                  M=m+q,\qquad d=n_1+n_2,\qquad A=d+z.
\]
In particular \(A\) includes the prime positions.  The letters used
for first or second common divisors below never denote an additional
free family of characters.  Their norms and their divisor counts are
those of \cite[Sections~12.5--12.7]{NF3}.

\begin{definition}\label{vtwo:mom:face-definition}
For \(0<B\le1\) and \(L>1\), let \(\mathcal G(B,L)\) denote the
following assertion on the complete ordinary family of
\eqref{vtwo:ordinary-definition}--\eqref{vtwo:prime-definition}:
\begin{equation}\label{vtwo:mom:face}
 d+Lz\le BM\quad\Longrightarrow\quad
 \sum_u^{\operatorname{ind}(\psi_u)\notin\Theta}
  \mathcal W(u)|S_{n_1,1}(u)S_{n_2,2}(u)Q(u)|^2
 \ll Z^{M+\eps}\mathfrak S_J(\mathcal W,\mathbf W)
                       (1+H_{\rm in})^{J'}.
\end{equation}
Here all ordinary parameters, including their sixth powers, are
counted.  The assertion is uniform over bounded ranges of the declared
lengths, displayed radicals and common extra coprimality conditions.  For each requested
\(\eps>0\) there is an original prime-slot mesh, chosen before the
arithmetic data and the finite factor list, for which the assertion
holds.  After those data are fixed there are finite derivative orders
\(J,J'\), an implied constant, and an asymptotic threshold.  The
constant may depend on the fixed field, finite coefficients, factor
list and test-function seminorms, but not on the actual ordinary parameter or its
amplitude cell.  At \(z=0\) we also use the arbitrary-length no-prime
assertion \eqref{vtwo:no-prime}, whether or not its lengths satisfy
the displayed length inequality.
\end{definition}

The only length restriction is $d+Lz\le BM$. The two ordinary
factors have the smooth coefficients of
\eqref{vtwo:ordinary-definition}; the selected operator controls
the high-amplitude terms. All character factors, including canceled
displayed factors, retain their natural zero extensions.
Passing from the source orientation \(\chi_{\mathfrak n}(u)\) to
\(\nu\overline{\chi_u}\) conjugates the entire factor and its
test function, with the finite reciprocity packet retained.

\subsection{Ordinary reflection and the exact returned family}
\label{vtwo:mom:returned}
In this subsection, we record the returned character families used in Section~\ref{vtwo:mom:local}.

The following subsection gives the local
exponent inequalities.

A common extra radical \(R_*\), fixed within the current parameter sum,
is expanded before every ordinary reflection or recursive call.
For a centrally normalized factor the expansion has the form
\begin{equation}\label{vtwo:mom:extra-mask}
 S_{u,R_*}(X)=\sum_{\mathfrak e\mid R_*}
 \frac{\mu(\mathfrak e)\psi_u^0(\mathfrak e)}
      {\sqrt{N\mathfrak e}}
 S_u^0(X/N\mathfrak e),
\end{equation}
and a prime position has the corresponding expansion
\[
 Q_{i,R_*}=Q_i^0-P_i^{-1/2}
 \sum_{\mathfrak p\mid R_*}
    b_i(\mathfrak p)\psi_u^0(\mathfrak p)
                      W_i(N\mathfrak p/P_i).
\]
The total absolute divisor mass is \(Z^{\eps}\).  The scalar
\(\psi_u^0(\mathfrak e)\) is bounded and may be zero.  The plain
quotient in \eqref{vtwo:mom:extra-mask} is unrestricted: a further
coprimality condition with \(\mathfrak e\) would change the identity.
This expansion does not permit a cancelled moving character factor
to be reclassified as an extra coprimality condition.

For a nonprincipal inducing character, let \(C_u\) be its primitive
conductor and \(R_{0,u}\) its natural redundant radical.
By \cite[Lemma~12.6]{NF3},
\begin{equation}\label{vtwo:mom:reflection}
 S_u^0(X;W)=\epsilon_u
 \sum_{\substack{\mathfrak e\mid R_{0,u}\\
                 \operatorname{rad}(\mathfrak f)\mid R_{0,u}}}
 \frac{\mu(\mathfrak e)\psi_u^*(\mathfrak e)
                    \overline{\psi_u^*(\mathfrak f)}}
      {\sqrt{N\mathfrak e N\mathfrak f}}
 S_{\overline{\psi_u^0}}^0
   \left(\frac{C_uN\mathfrak e}{XN\mathfrak f};W^\sharp\right).
\end{equation}
The conductor and natural deletion satisfy
\(C_uNR_{0,u}\ll Z^M\).  Thus a factor of exponent \(n\)
reflects to lengths at most \(M-n+\xi\), with total coefficient
mass \(Z^{\eps}\).  Lower dyadic annuli have summable inverse-root
mass, and upper tails have arbitrarily rapid decay.  We conjugate
the whole reflected factor inside its absolute value; this restores
the same moving character on the two ordinary factors.  Incoming
norm modes are absorbed into their test functions before reflection.
Conductor-dependent test functions are separated with one common Sobolev
measure on the whole product, retaining its total seminorm.

The complete equal-product difference has two scales
\((X_1,X_2)\), \((Y_1,Y_2)\) with
\begin{equation}\label{vtwo:mom:equal-product}
                         X_1X_2=Y_1Y_2.
\end{equation}
The same fixed character, natural deletions, norm mode and remaining
prime product occur in both rectangles on each arithmetic side.
The fixed-character Mellin mean is
\(c_{\vartheta,R_*}T^{1+it}I_W(t)\) plus the source remainder.
Its leading products cancel by \eqref{vtwo:mom:equal-product}.
If all four scales are at least \(Z^\ell\), the raw centered product
is smaller by a factor \(Z^{-\ell}\); otherwise its absolute raw-volume bound remains
valid \cite[Section~12.5]{NF3}. Reflection is applied to the
whole signed difference.

\paragraph{The first transformed side.}
Let \(c_1,d_1\) be the exponents of the two full first common
divisors, \(p_1\) their radical exponent, and \(R,E\) the
primitive-difference and complementary radical exponents.  Put
\begin{equation}\label{vtwo:mom:first-widths}
 \widetilde q=q+R+E,\qquad
 K_0=2A-c_1-d_1+R+E-m,\qquad K\le K_0+\xi_1.
\end{equation}
Here \(K\) is the actual frequency annulus and \(\xi_1\)
is an arbitrarily small endpoint buffer.  On the \(C\)-side the
additional allowance is
\begin{equation}\label{vtwo:mom:Bc}
             B_C=(3c_1-5d_1-R)_+/6,
\end{equation}
and \(B_D\) is obtained by interchanging the sides.  The first
family count is \(Z^{p_1+s_0+\eps}\), once, before the common
Fourier measure.  The full paired exponent is
\begin{equation}\label{vtwo:mom:first-brace}
 M+\frac12\{B_C+B_D-(c_1+d_1-2p_1-R)\}\le M.
\end{equation}
For completeness, at a prime with valuations \(i\ge j\ge1\)
write \(r=1_{6\nmid i-j}\).  The available exponent is
\(i+j-2-r\), whereas the nonzero positive part is at most
\((3i-5j-r)_+/6\).  If this is positive, six times the difference
is \(3i+11j-12-5r\ge0\); for \(r=1\) one has \(i\ge j+1\).
If it is zero, the available exponent is nonnegative directly.
Subadditivity of the positive part proves
\eqref{vtwo:mom:first-brace} after summing the local valuations.

The finite character on one positive side need not equal that on
the other.  Within a side, however, the source complete-product
coefficient remains a single common coefficient.  A genuine prime
power is assigned either to an ordinary factor or to one original
prime position; its actual power divides both comparison scales in
that factor.  The finite unit packet remains in \(\Theta\).
The inducing group is classified only after the returned character
has been formed.

\paragraph{The auxiliary main term and its three errors.}
Choose a small positive \(\sigma\), and an auxiliary prime pool
at exponent \(\sigma/3\), outside all original prime annuli.
The original mesh is smaller than \(\sigma/6\).  Excluding the
fixed support and the current frequency removes only logarithmically
many primes.  The pool has cardinality \(Z^{\sigma/3+o(1)}\).
Write \(P=\log_ZN\mathfrak p=\sigma/3+o(1)\).  The exact Gauss
difference has only the error valuations \(1,6,7\); its squared
local factors are respectively
\(N\mathfrak p^{-1},(1-N\mathfrak p^{-1})^2,N\mathfrak p^{-1}\).
The normalized pool average is retained on every error.  There is
no extra pool cardinality after Jensen's inequality.

Let \(w_a\) be the ordinary width removed at the auxiliary prime,
\(w_{a,o}\) its odd-radical width, and \(\ell_a\) the main density
saving.  Set
\[
 a_0=A-c_1-w_a,\qquad
 D_0=d_1+(K_0-K),\qquad J_0=D_0-c_1-2w_a+w_{a,o}.
\]
The exact choices are
\begin{equation}\label{vtwo:mom:pool-table}
\begin{array}{c|cccc}
 &w_a&w_{a,o}&\ell_a&g-J_{0,+}\\ \hline
 \text{main}&0&0&\sigma/3&2\sigma\\
 i=1&P&P&0&\sigma\\
 i=6&6P&0&0&\sigma\\
 i=7&7P&P&0&\sigma
\end{array}
\end{equation}
The auxiliary prime is assigned only to ordinary positions.
In particular it does not create a new original prime factor.
The complete one-sided allowance after its local squared factor is
\begin{equation}\label{vtwo:mom:gauss-allowance}
       \Lambda_C=a_0+\widetilde q+w_{a,o}+w_a+B_C-s_0.
\end{equation}

\paragraph{The second transformed family.}
Let \(c_2,d_2\) be the full second common exponents,
\(\bar c_2=(c_2+d_2)/2\), \(p_2\) their radical exponent and \(g_2\)
their gcd exponent.  Among primes with equal valuations \(i=j\)
and \(6\nmid i\), denote the radical exponents of the unit and
nonunit divided-frequency sets by \(t_2,V\), respectively.
All other common primes contribute zero to these two exponents.
At a common prime put \(P=N\mathfrak p\)
and write \(h_0\) for the frequency after division by the gcd.
For \(i\ge j\ge1\), \cite[Lemma~12.10]{NF3} gives the following absolute values and
the upper bounds used in the exponent calculation:
\begin{equation}\label{vtwo:mom:second-correlation}
\begin{array}{c|c|c}
 \text{case}&\text{absolute value}&\text{upper bound}\\ \hline
 i=j,\ 6\nmid i,\ \mathfrak p\nmid h_0&P^{i-1}&P^{i-1}\\
 i=j,\ 6\nmid i,\ \mathfrak p\mid h_0&P^{i-1}(P-1)&P^i\\
 i=j,\ 6\mid i,\ \mathfrak p\nmid h_0&P^{i-1}(P-2)&P^i\\
 i=j,\ 6\mid i,\ \mathfrak p\mid h_0&P^{i-1}(P-1)&P^i\\
 i>j,\ 6\mid j,\ \mathfrak p\nmid h_0&P^{j-1}(P-1)&P^j
\end{array}
\end{equation}
The remaining unequal cases vanish; the case \(j>i\) follows by
interchanging the columns. In particular, an unequal surviving pair
has unit divided frequency. The last column, rather than the exact
middle column, supplies the following exponent estimates.
The free and displayed widths
of the resulting ordinary family are
\begin{align}
 m'&=2a_0-K-g-g_2-V,\label{vtwo:mom:second-m}\\
 q'&=\widetilde q+w_{a,o}+t_2+V,\notag\\
 M'&=m'+q'=M+J_0-g-g_2+t_2.\label{vtwo:mom:second-M}
\end{align}
For a nonempty annulus,
\[
 g_2\ge t_2,\qquad m'_{\rm act}=\max(0,m'+\xi_2),\qquad
 \#\mathcal F\ll Z^{p_2-s_0+\eps},
\]
where $\xi_2$ is the endpoint buffer and the family is counted once.
Including the exterior factor gives
\[
 \lambda_0=K+g-\ell_a-a_0+p_2-s_0+g_2-t_2-\bar c_2.
\]

The identity used for the later ordinary estimate is
\begin{equation}\label{vtwo:mom:full-allowance}
 \Lambda_C-\lambda_0=M'+\Delta',\qquad
 \Delta'=\bar c_2-p_2+w_a+B_C+\ell_a\ge w_a+\ell_a.
\end{equation}

The final artificial coprimality expansion is made on this full
product before positivity.  At a prime it is the literal identity
\[
 1_{\mathfrak p\mid\prod_j\mathfrak n_j}
 =\sum_{\varnothing\ne I}(-1)^{|I|+1}
                      \prod_{j\in I}1_{\mathfrak p\mid\mathfrak n_j}.
\]
A selected ordinary quotient is unrestricted; a selected prime
position is fixed.  Conflicting assignments give zero.  There is
no Gauss coefficient after this transformation.  Thus each positive
side is exactly two ordinary factors and a subproduct of the
remaining original prime factors, with one common character.

It is useful to state explicitly the normalization at this last
expansion.  Put \(\alpha_1=a_0-c_2\),
\(\alpha_2=a_0-d_2\).  For a divisor annulus of exponent \(t_-\),
let \(\widetilde r_j\) be its actual ordinary removals together
with the nominal lengths of fixed prime positions, and let
\(e_j,\omega_j\) record their endpoint ratios.  The exact identities
are
\[
 T'_j\prod_{\rm remaining}P_i
       =Z^{\alpha_j+e_j-\widetilde r_j},\qquad
 \widetilde r_j+\omega_j\ge t_-,\qquad
 |e_j|,|\omega_j|,|e_j+\omega_j|\le\theta_N.
\]
The divisor count is \(\OO(Z^{t_-})\).  Replacing a nonempty
subunit ordinary scale by exponent zero changes the paired
normalization by at most \(2\theta_N\).  More precisely, if
\(\pi_0,\pi\) are the source negative-length corrections, then
\(0\le\pi_0\le\pi\le\theta_N\),
\(r_j^+=\widetilde r_j-(\pi-\pi_0)\ge0\), the actual length is
\(\alpha_j+e_j+\pi_0-r_j^+\), and its exterior factor is
\(Z^{(-r_j^++e_j+\pi_0)/2}\).  Pairing the two sides with their
single divisor count gives the stated \(2\theta_N\) bound.
Earlier fixed factors are not counted again at this stage.

\subsection{Local inequalities for the returned ordinary bounds}
\label{vtwo:mom:local}
In this subsection, we establish the local inequalities used in Sections~\ref{vtwo:mom:three-proof} and~\ref{vtwo:mom:face-step-section}.

We use affine exponents
\begin{equation}\label{vtwo:mom:plane}
                         F=s m+t q+\lambda A+\omega z.
\end{equation}
In every application, \(0\le t\le s\le1\), \(\lambda\ge0\),
and the prime slope \(\omega\) is nonnegative.
An extraction of a remaining original prime therefore improves
this last term.  For the other terms the literal first-common
increment, before the nonpositive \(-B_C\), is bounded locally by
\begin{equation}\label{vtwo:mom:first-increment}
 -\lambda i+(1-s)(i-j)_+ +(t-s)(r+e).
\end{equation}
Here \(r,e\) indicate the actual primitive and complementary
radicals.  If one already marked original position is present,
the expression has the additional \(\lambda b\), where
\(b\in\{0,1\}\) and \(b\le\min(i,j)\).  The other side has
the interchanged expression.  The coefficient of the global
positive part is nonnegative in every application.  We may thus
bound it by the sum of the local positive parts; we do not replace
a negative global \(-B_C\) by a sum of negative local terms.

For \(s+\lambda=1\), \(0\le t\le s\),
\eqref{vtwo:mom:first-increment} is at most
\begin{equation}\label{vtwo:mom:first-sign}
       -\lambda(\min(i,j)-b)-(s-t)(r+e)\le0.
\end{equation}
This applies to the baseline \(M\), to
\((1-K)m+KA\), and to \(M/6+5A/6\).
It is an individual-side inequality, so that the two sides of
Cauchy's inequality may use different terminal bounds.

For the second common divisor, let \(i\ge j\) be the two
valuations and let \(i_\star\in\{i,j\}\) be the valuation removed
on the side being estimated. Let \(t_u,v\) be the local indicators
contributing to \(t_2,V\), respectively; both vanish unless
\(i=j\) and \(6\nmid i\). The increment is
\begin{equation}\label{vtwo:mom:second-increment}
 1+j-t_u-\frac{i+j}{2}-\lambda i_\star
                   -s(j+v)+t(t_u+v).
\end{equation}
The term \(-(i+j)/2\) comes from \(-\bar c_2\) in the exterior
factor; \(-\lambda i_\star\) comes from the actual column
length on that side. If \(s+\lambda=1\), the complete table is
\begin{equation}\label{vtwo:mom:second-sign-table}
\begin{array}{c|c}
 i=j,\ 6\nmid i,\ \text{unit}&-i+t\\
 i=j,\ 6\nmid i,\ \text{nonunit}&1-i-s+t\\
 i=j,\ 6\mid i&1-i\\
 i>j,\ 6\mid j,\ i_\star=i&1-j-(1/2+\lambda)(i-j)\\
 i>j,\ 6\mid j,\ i_\star=j&1-j-(i-j)/2
\end{array}
\end{equation}
All entries are nonpositive: in the last two cases \(j\ge6\).
Thus the estimate holds separately on each side, for every valuation.

The auxiliary contribution to \eqref{vtwo:mom:plane}, with
\(\gamma=g-J_{0,+}\), is
\begin{equation}\label{vtwo:mom:aux-plane}
 (1-s)\gamma+(1-\lambda-2s)w_a+(t-1)w_{a,o}-\ell_a.
\end{equation}
The main value is \((5/6-s)\Gamma\), where \(\Gamma=2\sigma\).
For \(s+\lambda=1\), each error minus this main value is
\[
 \frac{\sigma}{3}\{-2+3s-si+(t-1)e\}+o(\sigma),
 \qquad(i,e)=(1,1),(6,0),(7,1).
\]
It is nonpositive for \(0\le t\le s\le1\): for the first pair
it is \((-3+2s+t)\sigma/3\), and the other two are smaller.
The main rates for the two selected bounds are therefore
\(K-1/6\) and \(2/3\), respectively.

\subsection{Amplitude separation and ordinary prime coefficient three}
\label{vtwo:mom:three-proof}
In this subsection, we prove the coefficient-three estimate needed in Section~\ref{vtwo:mom:face-step-section}.

\begin{lemma}[Complete low subproducts]\label{vtwo:mom:low-prefix}
Fix the test functions, common norm modes and finite coefficients in a
positive ordinary family.  On a finite amplitude cell on which
\(|Q|^2\le Z^{kz+o(1)}\), one may order the complete prime factors
so that every initial complete block of width \(v\) has squared
amplitude at most \(Z^{kv+o(1)}\).  A requested width is exceeded
by at most one original slot.
\end{lemma}
\begin{proof}
For nonzero factors write $|Q_i|^2=Z^{a_i z_i+o(1)}$ and order
$a_1\le\cdots\le a_J$. For every $j\le J$,
\[
 \frac{\sum_{i\le j}a_i z_i}{\sum_{i\le j}z_i}
 \le\frac{\sum_{i\le J}a_i z_i}{\sum_{i\le J}z_i}\le k+o(1).
\]
For $0<v_0\le z$, choose $j$ minimally with $v=\sum_{i\le j}z_i\ge v_0$. Then
\[
 v_0\le v<v_0+\eta,\qquad
 \left|\prod_{i\le j}Q_i\right|^2\le Z^{kv+o(1)}.
\]
Zero factors contribute nothing. Truncate very negative logarithms
using the polynomial bounds for the other factors. The finite bins,
orderings and subsets affect only constants. After removal, discard
the amplitude restriction before applying the ordinary moment.
\end{proof}

For the later finite iteration it suffices to keep
$0<k-1/2\le1/2000$. This fixed neighborhood determines the
upper bound in the next proposition and in
Proposition~\ref{vtwo:mom:face-step}.

\begin{proposition}\label{vtwo:mom:fixed-k}
For every fixed
\(1/2<k\le\min(1001/2000,\kappa_1)\), the assertion
\(\mathcal G(1,6k)\) holds.
\end{proposition}
\begin{proof}
Put \(p=6k\), \(q_k=p-1>2\).  First consider a positive
ordinary family with \(A+q_kz\le M\).  A long ordinary factor
is reflected by \eqref{vtwo:mom:reflection}, after the extra-coprimality condition
expansion.  This decreases its declared length whenever it is
longer than half the conductor allowance, and preserves the
length condition, with an arbitrarily small buffer.

If \(A>5M/6\), choose a reference ordinary length \(M/4\).
When an original factor is shorter, reflect its partner directly.
Otherwise form the equal-product comparison with ordinary lengths
\(M/4,d-M/4\), then reflect the longer factor of that positive
comparison only.  The resulting total column length satisfies
\[
 A_{\rm comp}\le\frac32M-A+2z+\xi.
\]
Since \(z\le(M-A)/q_k\), we have
\begin{align}
 A_{\rm comp}&\le
       \left(\frac23+\frac1{3q_k}\right)M+\xi<5M/6,
       \label{vtwo:mom:centering-first}\\
 A_{\rm comp}+q_kz&\le
       \left(\frac56+\frac1{3q_k}\right)M+\xi<M.
       \label{vtwo:mom:centering-admission}
\end{align}
Both strict inequalities have the gap
\begin{equation}\label{vtwo:mom:centering-gap}
 \gamma_k=\frac16-\frac1{3(6k-1)}
          =\frac{2k-1}{2(6k-1)}>0.
\end{equation}
Thus the reference is an uncentered family at the same parameter scale.
It is also balanced. Indeed, in this case
\[
 z<\frac{M}{6q_k}<\frac M{12},\qquad
 d=A-z>\frac{3M}{4},\qquad
 M-(d-M/4)=\frac{5M}{4}-d<\frac M2.
\]
The other reference length is $M/4$. The strict gaps absorb the
reflection buffer, chosen below $\gamma_k M/4$.
This comparison uses the finite induction below, not the proposition
before it is proved.  When \(A\le5M/6\), no centering is required.

Apply the first transformation to the uncentered product or the
centered difference.  There is a preliminary direct terminal if
its completed free width or its formal free width is at most a
fixed small \(\tau>0\).  Lemma~\ref{vtwo:mom:gauss-mean} and
Proposition~\ref{vtwo:mom:gauss-terminal} below are consequences
of the exact full finite correlation alone; they use no ordinary
moment.  Here their unmarked specialization has
\(\mathcal R_{\rm loc}=0\), \(A_*=A\), \(M_*=M\), so its
relative contribution is at most \(A-M+\tau+O(\xi)\le\tau+O(\xi)\).
This is a single terminal loss, even when the free width is small
because the displayed radical is large.  On the complementary
range both free widths have fixed positive lower bounds, and the
source auxiliary amplification and second transformation apply.
Only after its actual ordinary sides and all divisor allocations
have been formed do we separate amplitudes.
Let \(A',z',M'\) be one such side.  Before harmless endpoint errors,
\[
 A'\le A-c_1-w_a-c_2,\qquad z'\le z,
 \qquad M'=M+J_0-g-g_2+t_2.
\]
Since \(g_2\le c_2\), its excess in the length inequality is bounded by
\begin{align}
 A'+q_kz'-M'
 &\le w_a-D_0-w_{a,o}+g+(g_2-c_2-t_2)\notag\\
 &\le w_a-D_0-w_{a,o}+g.\label{vtwo:mom:defect-raw}
\end{align}
The source first-frequency inequality is
\(-D_0-w_{a,o}+J_{0,+}\le\xi_1\).
On the main branch \(g-J_{0,+}=2\sigma=6\ell_a\).
On an error branch it is \(\sigma\), and
\(w_a\ge\sigma/4\) for large \(Z\); hence
\(w_a+\sigma\le5w_a\le6w_a\).
The actual-scale normalization already recorded above therefore gives
\begin{equation}\label{vtwo:mom:defect-six}
 A'+q_kz'-M'\le6(w_a+\ell_a)+\xi_1+2\theta_N.
\end{equation}

On a low-amplitude set, Lemma~\ref{vtwo:mom:low-prefix} gives a
subproduct of width $v$, where, until exhaustion,
\[
 D'=(A'+q_kz'-M')_+,\qquad
 \frac{D'}{6k}\le v<\frac{D'}{6k}+\eta,\qquad
 |Q_{\rm removed}|^2\le Z^{kv+o(1)}.
\]
By \eqref{vtwo:mom:full-allowance} and \eqref{vtwo:mom:defect-six},
\[
 kv\le D'/6+k\eta
 \le\Delta'+\xi_1/6+\theta_N/3+k\eta+o(1).
\]

If the subproduct exhausts the list, use the actual arbitrary-length
no-prime theorem.  Otherwise discard the amplitude restriction
positively and continue on the complete ordinary family.  In
particular a selected parameter restriction is never passed through
Poisson summation.

On a high-amplitude cell, except when the remaining total prime
width is below a fixed small floor, its actual slope belongs to
\([k,\kappa_1+\upsilon]\Subset(1/2,3/4)\).  Here the small
\(\upsilon\) includes the bin and truncated-height buffers.
The whole-product version of Theorem~\ref{vtwo:op:restoration}
gives the two terminal exponents
\begin{equation}\label{vtwo:mom:whole-high}
              (1-K)m+KA,\qquad M/6+5A/6.
\end{equation}
Both are at most \(M\) on a family satisfying the length inequality.  Equations
\eqref{vtwo:mom:first-sign} and
\eqref{vtwo:mom:second-sign-table} bound all common-support changes
on each side separately.  The main and error amplification contributions
are bounded by a fixed multiple of \(\sigma\), by
\eqref{vtwo:mom:aux-plane}.  This branch terminates, so that this
loss is incurred once.  A remaining prime product below the fixed
floor is also terminal: strip it at the old price \(\kappa_1\)
and apply the no-prime theorem.  The sixth powers in the ordinary
parameters have already been counted in Theorem~\ref{vtwo:op:restoration}.

We next verify the origins and the exceptional inducing group.
The first origin is \(\OO(Z^{m+\eps})\).  The second zero frequency
is the exact \(u=v\) correlation with its \(\varphi(u)\) factor;
its excess is at most
\begin{equation}\label{vtwo:mom:second-origin}
                  A-M+5\sigma/3+\xi_1+\theta_N+o(1).
\end{equation}
This is terminal and is \(\OO(\sigma)\) under \(A\le M\).
For the fixed-character contribution, the formulas of
\cite[Sections~12.5--12.7]{NF3}, with the exact exterior, give the excess
\begin{equation}\label{vtwo:mom:exceptional-excess}
 A-5M/6-F_1-F_2+2\theta_N+\xi_2/6+o(1),
\end{equation}
where
\begin{align*}
 F_1={}&c_1/6+5D_0/6+w_a/3+\widetilde q/6+w_{a,o}
                         +B_C-5g/6+\ell_a,\\
 F_2={}&2\bar c_2-5g_2/6-p_2+t_2+V/6+f/6.
\end{align*}
Let $\mathfrak f$ be the product of the new equal-valuation-one primes
with nonunit divided frequency. On an exceptional inducing parameter,
\[
 f=2\log_ZN\mathfrak f,\qquad
 \mathfrak f^4\mid\text{the sixth-power-free frequency},\qquad
 (N\mathfrak f)^4=Z^{2f}.
\]
The ordinary sixth-power part thus has norm at most
$Z^{(m'_{\rm act}-2f)/6}$. The exceptional count is
$\ll Z^{(m'_{\rm act}-2f)/6+\eps}$, which gives the displayed $f/6$ term.

With \(g=J_{0,+}\), the case \(J_0\ge0\) gives
\(F_1=c_1+2w_a+\widetilde q/6+w_{a,o}/6+B_C+\ell_a\).
For \(J_0<0\), use
\[
 B_C+\widetilde q/6
 \ge(3c_1-5D_0)_+/6-5\xi_1/6
\]
to obtain
\(c_1/6+5D_0/6+B_C+\widetilde q/6
\ge2c_1/3-5\xi_1/6\).
Restoring \(g-J_{0,+}\le2\sigma\) and
\(w_a\le7\sigma/3+o(1)\) proves
\begin{equation}\label{vtwo:mom:F1-bound}
                  F_1\ge2(c_1+w_a)/3-3\sigma-5\xi_1/6+o(1).
\end{equation}
The local values of \(F_2\) are
\[
\begin{array}{c|c|c}
 \text{case}&F_2&\bar c_2\\ \hline
 i=j,\ 6\nmid i,\ \text{unit}&7i/6&i\\
 i=j,\ 6\nmid i,\ \text{nonunit}&(7i-5)/6+1_{i=1}/3&i\\
 i=j,\ 6\mid i&7i/6-1&i\\
 i>j,\ 6\mid j&i+j/6-1&(i+j)/2
\end{array}
\]
Each is at least \(2\bar c_2/3\).  For the second case equality is
allowed at \(i=1\); for \(i\ge2\) the difference is
\((3i-5)/6>0\).  The third and fourth cases use \(i\ge6\)
and \(j\ge6\), respectively.  This proves the assertion for
arbitrarily large valuations.

In the uncentered case \(A\le5M/6\), these estimates finish
\eqref{vtwo:mom:exceptional-excess} with a terminal loss
\(3\sigma+o(1)\).  In the centered case set
\(v=c_1+w_a+\min(c_2,d_2)\), and let
\(r=(M/4-v)_+\).  The complete final divisor allocation still
retains the centered saving: its exponent contains
\[
 t_- -\widetilde r_1-\widetilde r_2
                  -(r-\widetilde r_1)_+
 =(t_--\widetilde r_2)-\max(r,\widetilde r_1)
 \le\omega_2-r.
\]
Thus its raw volume is at most
\(Z^{a_0-\bar c_2-r+2\theta_N+\eps}\).  Since
\(F_1+F_2\ge2v/3-3\sigma-o(1)\), the exceptional excess is
at most
\[
 A-5M/6-2v/3-(M/4-v)_++3\sigma+o(1)
 \le(A-M)_++3\sigma+o(1).
\]
This uses \(\sup_{v\ge0}\{-2v/3-(M/4-v)_+\}=-M/6\).
Principal and finite inducing parameters have therefore been bounded before
any nonprincipal prime-amplitude estimate is used.

We give the finite-induction details to specify the order of the
small parameters.  Fix bounded ranges of all length exponents.
Choose a terminal parameter floor \(\rho_0>0\), a prime-width floor,
a free-width threshold \(\tau>0\), and \(\sigma>0\), so that
every terminal loss above is less than a
prescribed fraction of \(\eps\).  At \(M\le\rho_0\), length condition
implies \(z\le\rho_0/(6k)\), so the old prime bound and the
no-prime theorem give the required terminal estimate.  For larger
\(M\), choose the reflection buffer smaller than
\(\gamma_k\rho_0\).  A nonreflection return in
\eqref{vtwo:mom:second-M} decreases combined width by at least
\(\sigma/2\), after all endpoint buffers.  At fixed width,
ordinary reflection changes an arbitrary-input call to a balanced
call. Give an arbitrary input the flags \((c,p)=(1,1)\), and a
balanced input the flags \((c,p)=(1_{A>5M/6},0)\). Use the rank
\[
 \mathcal R(M,c,p)=4\lceil4M/\sigma\rceil+2c+p.
\]
The possible continuing steps satisfy
\[
 \begin{array}{c|c}
 \text{step}&\text{change}\\\hline
 \text{ordinary reflection}&p:1\longmapsto0\\
 \text{reflected comparison}&(c,p):(1,0)\longmapsto(0,0)\\
 \text{nonreflection return}&M'\le M-\sigma/2.
 \end{array}
\]
The last step decreases $4\lceil4M/\sigma\rceil$ by at least eight,
whereas $0\le2c+p\le3$. Hence every continuing step decreases
$\mathcal R$, and the depth is bounded in terms of the fixed numerical parameters.

Choose the original mesh smaller than the selected-operator mesh,
\(\sigma/6\), and the requested loss divided by this depth bound.
After the arithmetic and finite factor lists are fixed, choose
endpoint, test-function separation and amplitude-bin errors so that their
sum along a path is smaller than the remaining loss.  Weighted
Cauchy and the common Fourier measures give a finite tree of
complete ordinary calls.  Each continuing low edge contributes only its
allocated error; each path has one terminal contribution.  This proves
\eqref{vtwo:mom:face} by the decreasing rank.

Choose the derivative orders backwards through the finite induction.
For an internal height order $C_H$, take $\tau_H>0$ with
\[
 C_H\tau_H<\text{the allocated loss},\qquad
 \kappa_1+O(C_H\tau_H)<3/4.
\]
Thus the bounded-height argument applies when $H_{\rm in}\le Z^{\tau_H}$.
For larger heights, write the polynomial bound as
$Z^{A_H}(1+H_{\rm in})^{C_0}$ and choose $J'\ge C_0+A_H/\tau_H$. Then
\[
 H_{\rm in}>Z^{\tau_H}\quad\Longrightarrow\quad
 Z^{A_H}(1+H_{\rm in})^{C_0}\le(1+H_{\rm in})^{J'}.
\]
This final order is chosen after $\tau_H$; constants may depend on $k$.
\end{proof}

\begin{corollary}\label{vtwo:mom:three}
The ordinary moment assertion \(\mathcal G(1,3)\) holds.
\end{corollary}
\begin{proof}
Fix the loss and the bounded range of $z$. Choose $\delta>0$ small,
put $k=1/2+\delta$, $p_\delta=3+6\delta$, and apply
Proposition~\ref{vtwo:mom:fixed-k}. Remove a parameter-independent
complete subproduct with requested width $v_0=6\delta z/p_\delta$.
Unless the product is exhausted,
\[
 v_0\le v<v_0+\eta,\qquad
 d+p_\delta(z-v)\le d+3z\le M,
\]
and the pointwise estimate contributes at most
\[
 \kappa_1v\le\frac{6\kappa_1\delta z}{3+6\delta}+\kappa_1\eta
 \le2\kappa_1\delta z+\kappa_1\eta.
\]
Choose $\delta$, then $\eta$, within the allotted loss before the
arithmetic data. At exhaustion apply the arbitrary-length no-prime
theorem. All choices are finite, with $k>1/2$.
\end{proof}

\subsection{A direct estimate for the complete Gauss polynomial}
\label{vtwo:mom:gauss-section}
In this subsection, we prove the estimate for short parameter sums used in Sections~\ref{vtwo:mom:three-proof} and~\ref{vtwo:mom:face-step-section}.

The next bound treats the small completed free-parameter and formal-parameter
ranges without an ordinary moment call.  This is particularly
important when a large inherited displayed radical makes the free
parameter length small while the combined width stays large.  All ideals,
allowed generators, finite packets and norm sheets have the meaning
of Section~\ref{vtwo:inputs}. The parameter sum is the complete
nonzero orbit sum of \cite[Proposition~8.1 and Section~12.7]{NF3},
with its finite unit representatives and packets.

Write
\[
 \mathcal G(u,h)=q_u^{-1/2}
           \sum_{x\bmod u}\chi_u(x)e(hx/u)
\]
for the full normalized Gauss sum.  In particular the columns
$u$ in this subsection are ordinary ideals, not just squarefree
or sixth-power-free ideals. The finite correlation of
\cite[Lemma~12.10]{NF3} has
the normalization
\begin{equation}\label{vtwo:mom:gauss-finite}
 \mathcal F(u,v;j)=(q_uq_v)^{-1/2}
 \sum_{h\bmod uv}\mathcal G(u,h)
             \overline{\mathcal G(v,h)}e(-jh/(uv)).
\end{equation}
The fixed different and the finite bad-place supplements are
included in the corresponding finite packets.  They affect only
fixed constants and the common smooth kernel in the statements
below.

\begin{lemma}[A complete Gauss mean]
\label{vtwo:mom:gauss-mean}
Let $D,H\ge1$ lie in a fixed polynomial range in $Z$.  Let
$B(u)$ be common coefficients supported on $q_u\asymp D$, and
let $W$ be a nonnegative smooth norm test function in the source norm
sheets.  We write $[h]\ne0$ for its nonzero allowed-generator
orbits, and its radial argument is $q_h/H$.
With the usual finite test function seminorm factors,
\begin{equation}\label{vtwo:mom:gauss-l1l2}
 \sum_{[h]\ne0} W(q_h/H)
 \left|D^{-1/2}\sum_u B(u)\mathcal G(u,h)\right|^2
 \ll Z^{\eps}
 \left\{\frac H D\sum_u|B(u)|^2
                    +\left(\sum_u|B(u)|\right)^2\right\}.
\end{equation}
Consequently, if $s\mid u$ throughout the support and $B(u)$
is divisor-bounded, then
\begin{equation}\label{vtwo:mom:gauss-divisor}
 \sum_{[h]\ne0} W(q_h/H)
 \left|D^{-1/2}\sum_{s\mid u}B(u)\mathcal G(u,h)\right|^2
 \ll Z^{\eps}\left\{\frac{H}{q_s}
                         +\frac{D^2}{q_s^2}\right\}.
\end{equation}
The coefficients may include common finite characters, norm modes,
literal natural deletions, and the complete equal-product difference
of \cite[Section~12.5]{NF3}.
\end{lemma}

\begin{proof}
Use nonnegative annular lifts, each vanishing at the additive origin,
as required by the imprimitive orbit Poisson formula. For $H\ge1$,
choose $J_H=\lceil\log_2H\rceil$ and such lifts with
\[
 1_{1\le q_h\le H}\le\sum_{j=0}^{J_H}W_j(q_h/2^j),\qquad
 \sum_{j=0}^{J_H}2^j\ll H,\qquad J_H+1\ll\log(2H).
\]
Include the norm-one part at $j=0$. Summing the annular estimates therefore
preserves the linear term and multiplies the quadratic term by at most
$O(\log(2H))$. Rapidly decreasing parameter tests are treated by summable
annular majorants. Only actual nonzero ideal norms $q_h\ge1$ occur.

We next verify the finite arithmetic bound.  Open the two full
Gauss sums in \eqref{vtwo:mom:gauss-finite} and perform the sum
over $h$.  Writing $c=(u,v)$, the congruence is
\begin{equation}\label{vtwo:mom:gauss-congruence}
                         vx-uy=j\pmod{uv}.
\end{equation}
Its solution count satisfies
\[
 \#\{(x\bmod u,y\bmod v):vx-uy\equiv j\pmod{uv}\}
 \le q_c\,1_{c\mid j}.
\]
Each character multiplier has modulus at most one.

The same statement holds in each allowed finite packet, with
its fixed supplements retained.  Therefore
\begin{equation}\label{vtwo:mom:gauss-local-bound}
 |\mathcal F(u,v;j)|\le q_{(u,v)}1_{(u,v)\mid j}.
\end{equation}
This can also be read from the all-valuation correlation table
of \cite[Lemma~12.10]{NF3}, with the natural zeros in $x,y$ retained.  At $j=0$, they force $u=v$: the two unit fractions
$x/u$ and $y/v$ have the same exact denominator only in that
case.  Hence the exact zero-frequency identity is
\begin{equation}\label{vtwo:mom:gauss-zero}
                    \mathcal F(u,v;0)=1_{u=v}\varphi(u).
\end{equation}

Open the square in \eqref{vtwo:mom:gauss-l1l2} and apply the
complete second bridge before estimating its terms.  Its exterior
factor for a column pair is
\[
                         \frac{H}{D\sqrt{q_uq_v}}.
\]
By \eqref{vtwo:mom:gauss-zero}, the zero frequency contributes
at most $Z^{\eps}(H/D)\sum_u|B(u)|^2$.

For the nonzero frequencies the common kernel has natural norm
scale $q_uq_v/H$.  Separate its compact column ratios with the
same weighted Fourier measure before either coefficient sum is
estimated. The Poisson formula \cite[Proposition~8.1]{NF3} gives
a kernel with arbitrary decay at infinity
and at most small-power growth at zero, uniformly for the finite
seminorms under consideration.  Counting genuine nonzero
frequencies divisible by $c$ in the source norm sheets gives
\begin{equation}\label{vtwo:mom:gauss-frequency-count}
 \sum_{\substack{j\ne0\\c\mid j}}
 \left|\mathcal K\left(\frac{Hj}{uv}\right)\right|
 \ll Z^{\eps}\frac{q_uq_v}{Hq_c}.
\end{equation}
Here and below the notation for $\mathcal K$ includes its fixed
archimedean coordinates and finite-packet indices.  Put $Y=q_uq_v/(Hq_c)$ and extract $j=cj_0$. Annular ideal counting
and the kernel bounds of \cite[Proposition~8.1]{NF3} give, for $A>1$,
\[
 \sum_{j_0\ne0}|\mathcal K(j_0/Y)|
 \ll Z^\eps\begin{cases}Y,&Y\ge1,\\Y^A\le Y,&0<Y<1.\end{cases}
\]
The finite-packet indices and the unit representatives remain in the
common measure. Thus no additional constant term occurs in
\eqref{vtwo:mom:gauss-frequency-count}.

Multiplying \eqref{vtwo:mom:gauss-frequency-count} by the
bound $q_c$ in \eqref{vtwo:mom:gauss-local-bound} and by the
exterior factor gives $O(Z^{\eps})$ for each pair, since
$q_u,q_v\asymp D$.  The nonzero contribution is therefore
bounded by $Z^{\eps}(\sum_u|B(u)|)^2$.  This proves
\eqref{vtwo:mom:gauss-l1l2}.

If $s\mid u$, actual ideal counting and the divisor bound give
\[
 \sum_{s\mid u}|B(u)|^2\ll Z^{\eps}D/q_s,
 \qquad
 \sum_{s\mid u}|B(u)|\ll Z^{\eps}D/q_s.
\]
This proves \eqref{vtwo:mom:gauss-divisor}.  The bounded common
coefficient factors in the statement only reduce these absolute
estimates.  For a coupled common test function, apply the same argument
under its single finite-mass Fourier measure.  A centered
coefficient is a difference of two divisor-bounded convolution
coefficients, so the argument also covers it without reflecting
or discarding one of its summands.
\end{proof}

We apply this estimate in the exact completed normalization of
the initial marked transform.  To distinguish the two uses of
the letter $s$, let $s_0=\log_Zq_s$ denote its fixed divisibility
width.  Write $A_*,M_*,q_*^{\rm disp}$ for the completed column,
combined, and displayed widths, and
$m_*=M_*-q_*^{\rm disp}$ for its free width.  On a first side
let $c_1,d_1$ be the full common exponents and $u_1=R+E$ the
primitive and complementary radical exponent.  The actual polynomial has
\begin{equation}\label{vtwo:mom:gauss-target-data}
 \begin{gathered}
 \alpha=A_*-c_1,\qquad
 K_0=2A_*-c_1-d_1+u_1-m_*,\qquad K\le K_0+\xi,\\
 \Lambda_*=(A_*-c_1)+q_*^{\rm disp}+u_1+B_C-s_0,
 \qquad B_C=(3c_1-5d_1-R)_+/6.
 \end{gathered}
\end{equation}
The source's initial relative exterior is denoted by
$\mathcal R_{\rm loc}$.  All fixed-support coefficient-square
weights have already been included in that exterior; they are
not counted again in Lemma~\ref{vtwo:mom:gauss-mean}.

\begin{proposition}[Tiny completed and formal free widths]
\label{vtwo:mom:gauss-terminal}
In the actual initial marked family, choose a fixed $\tau>0$.
If $m_*\le\tau$, then the complete Gauss mean, relative to
the original allowance, has exponent at most
\begin{equation}\label{vtwo:mom:gauss-terminal-exponent}
        \mathcal R_{\rm loc}+A_*-M_*+\tau+O(\xi).
\end{equation}
The same holds on the remaining branch if the source formal
width
\[
 m_f=m_*-c_1+\widehat d_1-u_1,\qquad
 \widehat d_1=\min(d_1,A_*),
\]
is at most $\tau$.  Both statements allow an arbitrary inherited
displayed radical.
\end{proposition}

\begin{proof}
Nonempty coefficient and parameter annuli with nominal scale below one
have scales bounded below by a fixed test function endpoint.  Clip such
an endpoint to one with its single aggregate $O(\xi)$ allowance;
otherwise the range is empty, with genuine high-frequency tails
treated by the source decay.  In particular nonempty coefficient
annuli have $\alpha\ge-o(1)$.
Apply \eqref{vtwo:mom:gauss-divisor} with
$D=Z^\alpha$ and the actual parameter bound $H=Z^K$.  Its first
term, after subtracting $\Lambda_*$ and adding
$\mathcal R_{\rm loc}$, is at most
\begin{equation}\label{vtwo:mom:gauss-linear-payment}
 \mathcal R_{\rm loc}+A_*-M_*-d_1-B_C+O(\xi)
 \le\mathcal R_{\rm loc}+A_*-M_*+O(\xi).
\end{equation}
The second term has relative exponent
\begin{equation}\label{vtwo:mom:gauss-quadratic-payment}
 \mathcal R_{\rm loc}+A_*-M_*+m_*-c_1-u_1-B_C-s_0.
\end{equation}
If $m_*\le\tau$, this proves
\eqref{vtwo:mom:gauss-terminal-exponent}, including a negative
formal free width.  No ordinary theorem has been invoked at
that negative width.

For the formal branch, the permitted outer-length replacement preserves
$B_C$, $\min(c_1,d_1)$ and all actual summands, and gives
\[
 \widehat d_1=\min(d_1,A_*),\qquad
 \widehat K_0=K_0+d_1-\widehat d_1=2\alpha-m_f.
\]
Use nonzero annular majorants up to $Z^{\widehat K_0+O(\xi)}$.
An empty range contributes zero; a nonempty subunit endpoint contributes
only $O(\xi)$ to the exponent. Since $s_0\ge0$ and $m_f\le\tau$,
\[
 \begin{aligned}
 \max\{\widehat K_0-s_0,2\alpha-2s_0\}
 &=\widehat K_0-s_0+\max\{0,m_f-s_0\}\\
 &\le\widehat K_0-s_0+\tau.
 \end{aligned}
\]

The same subtraction as in
\eqref{vtwo:mom:gauss-linear-payment}, with $d_1$ replaced by
$\widehat d_1$, proves the assertion.
\end{proof}

The payment of \eqref{vtwo:mom:gauss-terminal-exponent} is an
existing origin inequality, not a new restriction on the inherited
radical.  The exact marked identities give
\begin{equation}\label{vtwo:mom:gauss-origin-payment}
 \begin{aligned}
 \mathcal R_{\rm loc}+A_*-M_*
 ={}&A_t-1+4t_{\rm loc}-L_1-S_1-L_{\rm pow}
                           -4v-4c_{\rm cor}-S\\
 \le{}& A_t-1+4w,
 \end{aligned}
\end{equation}
where $A_t=d+z$ is the original total column width and
$t_{\rm loc}\le w$ is the locally removed marked width, including
its free nonunit and correction parts.  On a fixed
face $d+Lz\le B<1$, $w\le az+\eta$, this is at most
$-(1-B)-(L-1-4a)z+4\eta$.  Choose $\tau$, the mesh, and
the endpoint buffer below a fixed fraction of this positive
origin margin.  The remaining branch has both completed free
width and formal width greater than $\tau$ and therefore
admits the complementary source transformations with fixed
positive margins.

The distinction from the old raw estimate is essential.
Although $\mathcal R_{\rm loc}+3A_*-M_*$ is invariant when
an inherited radical is transported, the condition that $m_*$
is small is not invariant.  Its raw expansion can acquire a
$3q_0$ term.  Lemma~\ref{vtwo:mom:gauss-mean} replaces that
raw bound in both tiny ranges; its payment
\eqref{vtwo:mom:gauss-origin-payment} has no such term.

\subsection{The initial marked product and its exact support bound}
\label{vtwo:mom:marked}
In this subsection, we derive the marked-product identities used in Section~\ref{vtwo:mom:face-step-section}.

We next prepare the passage from one already proved ordinary face to
another.  The marked product in this passage is a fixed subproduct
of the original prime positions.  It is chosen before the first
common-support decomposition, not from a subsequently selected parameter.
Write \(Q=Q_0E\), with original total width \(z\) and marked
width \(w\).  The marked positions are consumed in the initial
transformation; they do not reappear as additional free prime
positions at its ordinary terminal.

Normalize the combined root allowance to one.  Suppose
\begin{equation}\label{vtwo:mom:root-face}
 d+Lz\le B\le B_0\le1,
\end{equation}
and suppose that \(\mathcal G(B_0,L_0)\) is already known on
the complete ordinary presentations.  We will use no additional
prime-width cap in this parent theorem.

The classification of the marked positions in
\cite[Section~12.7]{NF3} has
nonnegative exponents
\begin{equation}\label{vtwo:mom:marked-parts}
 \begin{gathered}
 w=w_f+f_0+f_1+u_f,\qquad t_{\rm loc}=f_0+u_f,\\
 u_f=g_{\rm good}+v+c_{\rm cor},\qquad
 L_1=f_1+4T_1+e_1,\qquad L_{\rm pow}=v+4T+e.
 \end{gathered}
\end{equation}
Here \(w_f\) is the marked width on the first common support.
For a remaining marked prime, first distinguish whether it divides
the actual inner divisor \(s\).  Those which do are fixed before
the frequency varies.  Their ordinary valuation-zero part has
width \(f_0\); their positive-valuation part has width \(f_1\).
The remaining free positions split into the unit part
\(g_{\rm good}\), the actual nonunit part \(v\), and the
fifth-power correction part \(c_{\rm cor}\).

For precision, let \(r\) be the ordinary valuation at such a
positive-valuation prime \(\mathfrak p\), let
\(P=N\mathfrak p\), and let \(\mathfrak h\ne0\) be the
current frequency. The full Gauss formulas
\cite[Lemma~12.9]{NF3} give
\begin{equation}\label{vtwo:mom:marked-local-table}
\begin{array}{c|c|c|c|c}
 \text{case}&\text{frequency condition}&\text{frequency divisor}
       &\text{relative squared factor}&(v,L_{\rm pow},T,S)\\ \hline
 6\nmid r+1&r\ge1,\ v_{\mathfrak p}(\mathfrak h)=r
       &\mathfrak p^r&1&(1,r,0,0)\\
 6\mid r+1&v_{\mathfrak p}(\mathfrak h)=r
       &\mathfrak p^r&P^{-1}&(1,r,0,1)\\
 6\mid r+1&v_{\mathfrak p}(\mathfrak h)\ge r+1
       &\mathfrak p^{r+1}&P(1-P^{-1})^2\le P&(1,r,1,0).
\end{array}
\end{equation}
The last column is in units of \(\log_ZP\).  For fixed
positive-valuation primes the same column reads
\((f_1,L_1,T_1,S_1)\).  Thus \(T_1,T\) are exactly the
radical widths of the upper principal cases, and \(S_1,S\)
those of the lower principal cases.  Since an upper principal
case has \(r\equiv5\pmod6\), \(r\ge5\), the remainders
\(e_1=L_1-f_1-4T_1\), \(e=L_{\rm pow}-v-4T\) are
nonnegative.  This proves the inequalities implicit in
\eqref{vtwo:mom:marked-parts} for every valuation.

The nonprincipal Gauss magnitude \(P^{r/2}\) cancels the
ordinary extraction factor \(P^{-r/2}\).  The remaining central
prime coefficient has square \(P^{-1}\), and the principal
relative factors in \eqref{vtwo:mom:marked-local-table} are kept
as \(Z^{T-S}\), or \(Z^{T_1-S_1}\).  For free nonunit
positions, every actual prime divides the original nonzero
frequency.  Apply Cauchy's inequality at that frequency before
dividing by any prime-dependent divisor.  There are divisor-many
tuples and valuation allocations; their coefficient-square sum is
\(Z^{\eps}\), not the unrestricted count of all prime tuples.
For fixed primes dividing \(s\), the same sum retains the
additional square factor \(P^{-1}\). Thus Cauchy's inequality
is applied at the original fixed frequency, before frequency
division. The local identities used here are those of
\cite[Lemma~12.9]{NF3}; the table and the preceding coefficient
calculation give their normalization in the present product.

At a unit prime with \((\mathfrak p,n)=1\), the exact identity
is \(\mathcal G(\mathfrak p n,h)=
\mathcal G(\mathfrak p,h)\mathcal G(n,h\mathfrak p^4)\).
When the prime is fixed by \(s\), its coprimality condition is
kept as a common extra coprimality condition and the frequency change is injective.
For a freely varying unit prime, extending that condition adds
only the ordinary valuation five: its normalized coefficient is
\(P^2P^{-5/2}P^{-1/2}=P^{-1}\).
These correction primes are fixed first with their absolute
\(P^{-1}\) masses.  The remaining unit choices then use one
common residual polynomial, with divisor-bounded fibers in the
frequency change.  A principal inducing digit, including an upper
digit divisible by six, still retains its natural zero.  This
explains the complete local classes in
\eqref{vtwo:mom:marked-parts} and introduces no additional independent parameter
count into their exponents.

Before the subsequent first-common minimum is removed, the completed
ordinary and displayed widths are
\begin{align}
 A_*&=d+z-f_1-t_{\rm loc}-L_1-L_{\rm pow}-5c_{\rm cor},
                 \label{vtwo:mom:marked-A}\\
 M_*&=1-6t_{\rm loc}-f_1-L_1-L_{\rm pow}-5c_{\rm cor}
                                      +T_1+5v+T,\label{vtwo:mom:marked-M}\\
 q_*^{\rm disp}&=f_1+v+c_{\rm cor}.\label{vtwo:mom:marked-q}
\end{align}
Equivalently,
\begin{equation}\label{vtwo:mom:marked-M-expanded}
 M_*=1-6w+6w_f+4(f_1+v)-3(T_1+T)-e_1-e-5c_{\rm cor}.
\end{equation}
The exact local exterior in the original normalization is
\[
 -f_0-L_1+T_1-S_1-u_f-L_{\rm pow}
                         +v-4c_{\rm cor}+T-S.
\]
After adjoining the baseline ordinary allowance and the common-support
normalization, the excess over the root allowance is
\begin{equation}\label{vtwo:mom:C0}
 \mathcal E_0=-w+w_f-3(T_1+T)-4c_{\rm cor}-S_1-S-e_1-e\le0.
\end{equation}
These are complete exponent identities: the centrally normalized
coefficients, the single count of each genuine support and the
coefficient-square measure are included.  They are the marked
version of the first transform in \cite[Section~12.7]{NF3},
including the multiplicities of the contracted positions.

Let \(z_{C,\rm old}\) be the original \(Q_0\) width fixed on
first common support, and let \(\mu\ge w_f\) be the full
common minimum drop on the current side.  The original remaining
prime width is \(z-w-z_{C,\rm old}\).  Define
\[
 D_{B_0}=A_*+(L_0-1)(z-w-z_{C,\rm old})-B_0M_*,
 \qquad \eta_0=B-d-Lz\ge0,
\]
and
\begin{equation}\label{vtwo:mom:Dref}
 D_{\rm ref}=(L_0-L)z+(6B_0-L_0)w+B-B_0.
\end{equation}
The actual excess in the length inequality after this common minimum is
\(D_{B_0}-\mu\), with further nonnegative removal losses
retained in subsequent stages.  Substitution of
\eqref{vtwo:mom:marked-parts}--\eqref{vtwo:mom:marked-M-expanded}
gives the identity
\begin{align}
 D_{B_0}-\mu={}&D_{\rm ref}-\eta_0-6B_0w_f
                      -(1+4B_0)(f_1+v)\notag\\
 &-(4-3B_0)(T_1+T)
       -(1-B_0)(e_1+e+5c_{\rm cor})\notag\\
 &-(L_0-1)z_{C,\rm old}-(\mu-w_f).
                         \label{vtwo:mom:marked-defect}
\end{align}
For example the coefficient of \(w_f\) is \(-6B_0\), not
\(-6\): the parent allowance is \(B_0M_*\).  This dependence
is essential in the finite face induction.

\begin{lemma}[Marked low-support inequality]
\label{vtwo:mom:marked-low}
Put \(\chi=k/L_0\), where \(k>1/2\).  If
\begin{equation}\label{vtwo:mom:marked-gate}
                         1<L_0\le6B_0k,
\end{equation}
then the complete low-terminal contribution satisfies
\begin{equation}\label{vtwo:mom:marked-positive-part}
 \mathcal E_0+\chi(D_{B_0}-\mu)_+
       \le\max\{\mathcal E_0,-w+\chi D_{\rm ref}\}.
\end{equation}
\end{lemma}
\begin{proof}
Add \(\chi\) times \eqref{vtwo:mom:marked-defect} to
\eqref{vtwo:mom:C0}.  Relative to \(-w+\chi D_{\rm ref}\),
the coefficients of the initial support variables are
\begin{equation}\label{vtwo:mom:marked-coefficient-table}
\begin{array}{c|c}
 w_f&1-6B_0\chi\\
 f_1,v&-\chi(1+4B_0)\\
 T_1,T&-3-\chi(4-3B_0)\\
 e_1,e&-1-\chi(1-B_0)\\
 c_{\rm cor}&-4-5\chi(1-B_0)\\
 S_1,S&-1\\
 z_{C,\rm old}&-\chi(L_0-1)\\
 \mu-w_f&-\chi\\
 \eta_0&-\chi
\end{array}
\end{equation}
They are all nonpositive by \eqref{vtwo:mom:marked-gate}.
Since \(\mathcal E_0\le0\), taking the positive part of the defect
gives exactly \eqref{vtwo:mom:marked-positive-part}.
It would be incorrect to replace its right side by the signed
reference alone: if \(w_f=w\) and all other losses vanish,
then \(\mathcal E_0=0\) and the signed defect can be negative.
\end{proof}

\paragraph{Later low-support inequalities.}
The positive-part parent contribution is the maximum of the baseline \(M\)
and the affine exponent
\begin{equation}\label{vtwo:mom:parent-plane}
        (1-\chi B_0)(m+q)+\chi A+\chi(L_0-1)z.
\end{equation}
This identity follows by adding
\(\chi[A+(L_0-1)z-B_0M]\) to \(M\).
Its first common-side increment, for \(c_1\ge d_1\), before
the favorable \(-B_C\), is
\begin{equation}\label{vtwo:mom:parent-first}
 -\chi c_1+\chi B_0(c_1-d_1)
       =-\chi\{(1-B_0)c_1+B_0d_1\}\le0.
\end{equation}
If the opposite ordering occurs, the same expression with a positive
part is at most \(-\chi c_1\); the other side is treated
independently.  These later edges contain no still-free marked
\(E\) position: such positions have already been bounded in
\eqref{vtwo:mom:marked-coefficient-table}.

At equal second valuation \(i\), substitution of
\(s=t=1-\chi B_0,\lambda=\chi\) in
\eqref{vtwo:mom:second-increment} gives
\begin{equation}\label{vtwo:mom:parent-second}
              1-\chi B_0t_u-[1+\chi(1-B_0)]i\le0.
\end{equation}
For \(i>j\), \(6\mid j\), the side \(i_\star=j\) has increment
\[
             1-(i-j)/2-[1+\chi(1-B_0)]j<0.
\]
The other side has the additional term \(-\chi(i-j)\le0\).
The extra prime slope in \eqref{vtwo:mom:parent-plane} is positive;
fixing any remaining original factor only improves these bounds.
For the three pool errors, subtracting their main rate
\(\chi B_0-1/6\) in \eqref{vtwo:mom:aux-plane} gives, in
units \(\sigma/3\), respectively
\begin{equation}\label{vtwo:mom:parent-pool}
 -\chi-2\chi B_0,\qquad
 -5-6\chi+9\chi B_0,\qquad
 -6-7\chi+10\chi B_0.
\end{equation}
They are negative for \(0<\chi<1\), \(B_0\le1\).
All these comparisons are on individual positive sides.  Thus
one side may stop at the parent face while the other uses either
selected bound or the baseline.

\paragraph{The high bound when only a deleted block is large.}
If a particular original block is large, the whole retained prime
product need not have that amplitude.  The separate-block version
of Theorem~\ref{vtwo:op:restoration} supplies
\begin{equation}\label{vtwo:mom:block-high}
 \max\left\{(1-K)m+KA,
            M/6+5A/6+\kappa_1z_{\rm live}/6\right\},
       \qquad k\le K\le\kappa_1+o(1).
\end{equation}
The last width counts only remaining original \(Q_0\) positions.
It contains no contracted \(E\) position, including its first-common
part \(w_f\).  All later extractions decrease this positive term.
The other terms satisfy the sidewise inequalities
\eqref{vtwo:mom:first-sign}--\eqref{vtwo:mom:second-sign-table}.

The complete initial high bound can be checked without discarding
any of the nonunit corrections.  From
\eqref{vtwo:mom:marked-A}--\eqref{vtwo:mom:C0}, the first plane
minus the baseline, including its exterior, is
\begin{align}
 \mathcal E_0+K(A_*-M_*)-(1-K)q_*^{\rm disp}
 ={}&K(d+z-1)+(5K-1)t_{\rm loc}\notag\\
 &-(2-K)f_1-(1+4K)v-(3+K)(T_1+T)\notag\\
 &-(5-K)c_{\rm cor}-S_1-S-e_1-e.
                    \label{vtwo:mom:marked-high-K}
\end{align}
For the second plane the corresponding exact expression, before
the remaining-prime term, is
\begin{align}
 \mathcal E_0+\frac56(A_*-M_*)
 ={}&\frac56(d+z-1)+\frac{19}{6}t_{\rm loc}-f_1
                  -\frac{25}{6}v\notag\\
 &-\frac{23}{6}(T_1+T)-4c_{\rm cor}-S_1-S-e_1-e.
                    \label{vtwo:mom:marked-high-R}
\end{align}
Since \(t_{\rm loc}\le w\), \(z_{\rm live}\le z-w\), all
unlisted common losses are favorable, and \(5K-1>0\), these
are bounded by
\begin{equation}\label{vtwo:mom:high-root-benchmarks}
 K(d+z-1)+(5K-1)w,\qquad
 \frac{5(d+z-1)+19w+\kappa_1(z-w)}6.
\end{equation}
In particular this calculation allows different high or low choices
on the opposite Cauchy side.  It does not replace the actual \(K\)
by its lower endpoint when \(A>m\).

\paragraph{An inherited displayed radical.}
The preceding formulas were normalized with no inherited radical
only to simplify their notation.  Their transport to the complete
presentation is literal.  At fixed original total allowance, adding
an inherited displayed radical of exponent \(q_0\) lowers the
free parameter exponent by \(q_0\).  Every nonzero original column is
coprime to it, so the new genuine column common supports and the
marked slots are also coprime to it.  Frequency valuations at those
fixed primes need not vanish; they remain fixed-support local
sectors with their actual coefficient weights.

At fixed frequency deficiency \(K_0-K\),
\eqref{vtwo:mom:first-widths} changes by
\begin{equation}\label{vtwo:mom:q-transport-first}
 \widetilde q\longmapsto\widetilde q+q_0,\quad
 K_0\longmapsto K_0+q_0,\quad K\longmapsto K+q_0.
\end{equation}
Hence \(J_0,g\) are unchanged.  At the second return,
\begin{equation}\label{vtwo:mom:q-transport-second}
                       m'\longmapsto m'-q_0,
             \qquad q'\longmapsto q'+q_0.
\end{equation}
The combined \(M'\) is unchanged.  Both \(\Lambda_C\) and
\(\lambda_0\) increase by \(q_0\), so that
\eqref{vtwo:mom:full-allowance} is unchanged.  The original free-parameter
factor decreases by the same exponent in the first bridge, and the
first origin improves.  This transports the complete normalized
identities, but does not by itself transport a terminal estimate
whose hypothesis bounds the free width: adding \(q_0\) can create
new small-free-width cases.  Those cases are treated by
Proposition~\ref{vtwo:mom:gauss-terminal}, which is independent of
\(q_0\).  On the remaining range both actual formal widths are
positive, so the source complementary transformations apply.
The completed difference and its actual inducing character are
formed before the exceptional group is classified.  No fixed
support is encoded as additional natural moving parameters.

\subsection{A step between ordinary length regions}
\label{vtwo:mom:face-step-section}
In this subsection, we combine the identities of Section~\ref{vtwo:mom:marked} with the estimates of Theorem~\ref{vtwo:op:restoration}.

\begin{proposition}\label{vtwo:mom:face-step}
Suppose \(\mathcal G(B,L_0)\) is known, and fix parameters satisfying
\begin{equation}\label{vtwo:mom:step-parameters}
 \frac12<k\le\frac{1001}{2000},\quad k<\kappa_1,
 \quad0<a\le\frac1{100},\quad\frac56<B<1,
 \quad2\le L<L_0\le3,\quad L_0\le6Bk.
\end{equation}
Assume also
\begin{equation}\label{vtwo:mom:retention}
 \rho=a-\frac{k}{L_0}\{L_0-L+(6B-L_0)a\}>0,
 \qquad 1-\frac{k(6B-L_0)}{L_0}>0.
\end{equation}
Then \(\mathcal G(B,L)\) holds on the same complete ordinary family.
\end{proposition}
\begin{proof}
Fix the requested exponent loss.  Tiny combined parameter allowance is
handled by the old prime bound and the no-prime theorem.  On the
remaining compact range normalize \(M=1\), so that \(d+Lz\le B\).  The unnormalized small
parameters are chosen relative to the previously fixed positive
parameter floor.  If \(z\) is below a fixed small floor, strip the whole
prime product at the old pointwise price and stop.  Otherwise choose
a parameter-independent union of complete original positions with
\begin{equation}\label{vtwo:mom:fixed-marking}
                        az\le w\le az+\eta.
\end{equation}
This is the fixed product \(E\) of the preceding subsection,
chosen before the ordinary parameter.

\paragraph{The reference is supplied by coefficient three.}
Put \(w_{\max}=az+\eta\).  The root second-origin condition is
\begin{equation}\label{vtwo:mom:step-origin}
                         d+z+4w_{\max}<1,
\end{equation}
because \(L-1-4a\ge0.96\) and \(B<1\).
If \(d+z+3w_{\max}<5/6\), with a fixed buffer, use the
uncentered product.  On the overlapping remaining range choose
\begin{equation}\label{vtwo:mom:step-reference}
 \max\{0,\tfrac32(d+z+3w_{\max}-5/6)\}
       <\ell<\min\{1/4,(d-3z)/2\}.
\end{equation}
We verify the full interval, including its upper endpoint.  Ignoring
the arbitrarily small mesh buffer temporarily, the need for centering
and \(d+Lz\le B\) imply
\[
 z<\frac{B-5/6}{L-1-3a}
                \le\frac1{6(L-1-3a)}\le\frac{50}{291}.
\]
Moreover
\[
 d-3z>\frac56-(4+3a)z\ge\frac{41}{291}>0.
\]
The difference of the two nonconstant endpoints in
\eqref{vtwo:mom:step-reference} is at least
\begin{equation}\label{vtwo:mom:reference-gap}
 \frac54-B+(L-3-9a/2)z
             \ge\frac14-\frac{209}{1164}
             =\frac{41}{582}>0.
\end{equation}
The lower endpoint is also at most
\(3(B-5/6)/2<1/4\), with the separate gap \(3(1-B)/2\).
The mesh and branch buffer can therefore be chosen to preserve
all these strict inequalities.

If $n_{\min}<\ell$, reflection of its partner gives
\[
 d_{\rm refl}\le1-d+2n_{\min}+o(1),\qquad
 d_{\rm refl}+3z<1,
\]
so Corollary~\ref{vtwo:mom:three} applies directly. Otherwise subtract
the equal-product comparison with lengths $(\ell,d-\ell)$. Its reflection satisfies
\[
 d_{\rm comp}\le1-d+2\ell+o(1),\qquad
 d_{\rm comp}+3z<1.
\]
The same corollary bounds this positive comparison. Only the centered
difference enters the marked transformations; all four original scales
are at least $Z^\ell$. No use of the new moment is made in this comparison.

\paragraph{Origins, fixed means and short formal parameters.}
The first origin is bounded by \(Z^{m+\eps}\le Z^{1+\eps}\).
With the complete initial exterior the second origin has excess at
most \(d+z-1+4t_{\rm loc}\), and is bounded by
\eqref{vtwo:mom:step-origin}.  For the centered fixed-character
term the exact initial bound is
\begin{align}
 d+z-5/6+3t_{\rm loc}
 &-\frac98(L_1+L_{\rm pow})-\frac{29}{6}c_{\rm cor}\notag\\
 &-\frac23\bigl(\ell-(L_1+L_{\rm pow})-5c_{\rm cor}\bigr)_+.
                    \label{vtwo:mom:marked-exception}
\end{align}
Put $X=L_1+L_{\rm pow}$, $c=c_{\rm cor}$ and
$\Phi=-9X/8-29c/6-2(\ell-X-5c)_+/3$. Then
\[
 \Phi+\frac{2\ell}{3}
 \le\begin{cases}
 -11X/24-3c/2\le0,&X+5c\le\ell,\\
 -2(X+5c-\ell)/3\le0,&X+5c\ge\ell.
 \end{cases}
\]
Thus the expression in \eqref{vtwo:mom:marked-exception} is at most
$d+z-5/6+3t_{\rm loc}-2\ell/3$.

Thus \eqref{vtwo:mom:step-reference} bounds this term.  In the
uncentered range the same inequality without the last saving is
bounded by its defining strict condition.

For the small completed or formal free-parameter ranges use
Proposition~\ref{vtwo:mom:gauss-terminal}, including its full
natural-zero correlation.  By
\eqref{vtwo:mom:gauss-origin-payment}, its excess is at most
\begin{equation}\label{vtwo:mom:direct-terminal-payment}
             d+z-1+4w+\tau+O(\xi).
\end{equation}
Indeed, with $w\le az+\eta$,
\[
 d+z-1+4w+\tau+O(\xi)
 \le-(1-B)-(L-1-4a)z+4\eta+\tau+O(\xi)<0,
\]
by taking $\tau<(1-B)/10$ and then smaller mesh and endpoint buffers.
This estimate includes inherited displayed radicals and negative formal
free widths. Apply the complementary transformation only on
\[
 m_*>\tau,\qquad m_f>\tau.
\]
Principal and finite inducing parameters are therefore bounded before
the ordinary amplitude alternatives.

\paragraph{The low alternative uses an already proved parent.}
Perform the complete marked first transformation, one sufficiently
small auxiliary main/error step, and the second correlation.  Retain
all genuine support and the full artificial divisor expansion before
forming each positive ordinary side.  For such a side choose a
parameter-independent complete block of its remaining original prime
positions with width at least
\begin{equation}\label{vtwo:mom:face-prefix}
                     v_*=[d'+L_0z'-BM']_+/L_0,
\end{equation}
with an excess length of at most one mesh interval, or choose the entire list at exhaustion.
A nonpositive defect uses the parent immediately; a block below the
fixed width floor uses the old pointwise bound and stops. Otherwise form
amplitude sets for this fixed block. On the low-amplitude set,
\[
 |Q_{\rm block}|^2\le Z^{kv+o(1)},\qquad
 d'+L_0(z'-v)\le BM'
\]
unless the list is exhausted. Remove the block and discard the amplitude
restriction before applying $\mathcal G(B,L_0)$; at exhaustion use
\eqref{vtwo:no-prime}. In either case the additional exponent is at most
\begin{equation}\label{vtwo:mom:face-low-cost}
                \frac{k}{L_0}[d'+L_0z'-BM']_++O(\eta).
\end{equation}

Unlike Lemma~\ref{vtwo:mom:low-prefix}, this step does not require
the whole remaining product to be small: the tested block itself
was fixed by the actual defect before its amplitude was tested.

Apply Lemma~\ref{vtwo:mom:marked-low} with \(B_0=B\).
The pure reference part is
\[
 -w+\frac{k}{L_0}\{(L_0-L)z+(6B-L_0)w\}
                         \le-\rho z+O(\eta),
\]
by \eqref{vtwo:mom:retention} and
\eqref{vtwo:mom:fixed-marking}.  Hence the complete initial contribution is
\begin{equation}\label{vtwo:mom:step-positive-part}
              \le\max\{\mathcal E_0,-\rho z+O(\eta)\}\le O(\eta).
\end{equation}
All initial common and nonunit supports have been included in
\eqref{vtwo:mom:marked-coefficient-table}.  Later support extraction
is bounded on each side by
\eqref{vtwo:mom:parent-first}--\eqref{vtwo:mom:parent-pool}.
The single auxiliary step has a bounded linear loss; choose its
width inside the requested final loss.  No strict root saving is
asserted on the possible zero-baseline branch of
\eqref{vtwo:mom:step-positive-part}.  This is a finite application
of the previously proved parent estimate.

\paragraph{The high alternative terminates on the full polynomial.}
On a high-amplitude set for the block of \eqref{vtwo:mom:face-prefix},
apply Theorem~\ref{vtwo:op:restoration} with
\[
 A'=d'+z',\qquad
 \text{source}=S_{n'_1,1}S_{n'_2,2}Q_{\rm remaining},\qquad
 |Q_{\rm block}|^2\ge Z^{Kv}.
\]
The selecting block is not inserted again in the source. Each positive
side retains its own $K$; ordinary sixth powers and their natural zeros
are included in \eqref{vtwo:mom:block-high}.

Equations~\eqref{vtwo:mom:marked-high-K} and
\eqref{vtwo:mom:marked-high-R} reduce the root exponents to
\eqref{vtwo:mom:high-root-benchmarks}.  Since \(d+Lz\le B\le1\),
strictly sufficient inequalities are
\begin{equation}\label{vtwo:mom:high-gates}
 K(L-1)>(5K-1)a\quad(k\le K\le\kappa_1),\qquad
 5(L-1)-\kappa_1>(19-\kappa_1)a.
\end{equation}
They hold throughout \eqref{vtwo:mom:step-parameters}.
For \(1/2\le K\le3/4\), \(L\ge2\), \(a\le1/100\),
the first difference is at least
\(K(1-5/100)+1/100\ge0.485\).
The second difference is at least
\(5-3/4-(19-3/4)/100=4.0675\).
Thus above the fixed width floor they have a uniform strict margin.
All further common supports are sidewise favorable, and the added
\(\kappa_1z'/6\) only decreases under prime extraction.  The
single auxiliary width and the bin buffers are chosen inside these
margins.  This completes every high branch.

Finally, the transport in
\eqref{vtwo:mom:q-transport-first}--\eqref{vtwo:mom:q-transport-second}
proves the argument for every inherited displayed radical.  The low
parent estimate applies to the complete ordinary family, and the high
bound restores every ordinary sixth power.  Reintroducing the
positive reflected comparison therefore returns exactly
\eqref{vtwo:mom:face}.  There is no omitted natural-parameter restoration
and no auxiliary condition \(z'\le cM'\).

Choose the total-parameter and prime-width floors first from the requested
loss; then fix the root, reference, retention and high margins.
Choose the one auxiliary width, the parent loss and the original
mesh below these bounds.  The finite arithmetic factor lists,
amplitude cells and common-derivative orders follow.  The source
weighted Fourier measures and the artificial-divisor normalizations
above introduce only the allotted losses.  Incoming heights are
treated by the same small-height and final polynomial-height argument
as in Proposition~\ref{vtwo:mom:fixed-k}.  This proves the proposition.
\end{proof}

\subsection{Finite iteration and prime coefficient two}
\label{vtwo:mom:two-section}
In this subsection, we iterate Proposition~\ref{vtwo:mom:face-step} to prove the moment theorem used in Section~\ref{vtwo:sc:section}.

\begin{theorem}\label{vtwo:mom:two}
Use the arithmetic data and ordinary coefficient families of
Section~\ref{vtwo:inputs}. Fix bounded aggregate lengths and
\(\eps>0\). There is
\(\eta>0\), chosen before the arithmetic data and finite factor
list, such that every original prime product with
\[
 z=\sum_i z_i,\qquad 0<z_i\le\eta,
\]
satisfies
\begin{equation}\label{vtwo:mom:two-bound}
 \sum_u^{\operatorname{ind}(\psi_u)\notin\Theta}
  \mathcal W(u)|S_{n_1,1}(u)S_{n_2,2}(u)Q(u)|^2
 \ll Z^{M+\eps}\mathfrak S_J(\mathcal W,\mathbf W)
                         (1+H_{\rm in})^{J'},
 \qquad n_1+n_2+2z\le M.
\end{equation}
The quantifiers, common coefficients, natural zeros, extra-coprimality condition
expansion and complete family of ordinary parameters are those of
Definition~\ref{vtwo:mom:face-definition}.  At \(z=0\) the actual
two-factor arbitrary-length no-prime assertion remains available.
\end{theorem}
\begin{proof}
Choose a fixed \(0<\delta\le1/2000\), small enough also that
\(1/2+\delta<\kappa_1\), and put
\begin{equation}\label{vtwo:mom:curve-parameters}
 B=1-\delta,\qquad k=1/2+\delta,\qquad a=1/100,
 \qquad L_*=\frac{6Bk}{1+k},\qquad L_0=3.
\end{equation}
Corollary~\ref{vtwo:mom:three} supplies \(\mathcal G(B,3)\).
Define a finite initial portion of the sequence
\begin{equation}\label{vtwo:mom:curve}
 L_{n+1}=L_n-\frac a2
                   \left(\frac{1+k}{k}L_n-6B\right).
\end{equation}
One has \(2<L_*<3\): indeed
\[
 6Bk-2(1+k)=\delta-6\delta^2>0,
\]
and \(6Bk=3+3\delta-6\delta^2<3(1+k)\).
Also \(3\le6Bk\), and
\[
 L_{n+1}-L_*=
     \left(1-\frac{a(1+k)}{2k}\right)(L_n-L_*).
\]
The multiplier belongs to \((0,1)\).  Thus \(L_n\downarrow L_*\),
with \(2<L_n\le3\le6Bk\).

For a step from \(L_n\) to \(L_{n+1}\), the retention coefficient
in \eqref{vtwo:mom:retention} is exactly
\begin{equation}\label{vtwo:mom:curve-rho}
             \rho_n=\frac a2
                     \left(1+k-\frac{6Bk}{L_n}\right)>0.
\end{equation}
The excess length coefficient is the same expression without \(a/2\),
and is positive.  Every other condition of
Proposition~\ref{vtwo:mom:face-step} is already verified uniformly.
Induction therefore proves \(\mathcal G(B,L_n)\) for every fixed
finite \(n\).  Given a fixed \(L>L_*\), choose \(n\) with
\(L_n<L\); monotonicity in length condition gives \(\mathcal G(B,L)\).

For the fixed finite number $N$ of stages, choose the parent and auxiliary
losses and the mesh so that
\[
 \sum_{j=1}^N(\eps_{{\rm parent},j}+\eps_{{\rm aux},j})<\eps/2,
 \qquad \eta\le\min_{1\le j\le N}\eta_j.
\]
Include the zero-baseline case of \eqref{vtwo:mom:step-positive-part}.
These numerical choices precede the arithmetic data; no uniformity as
$\delta\downarrow0$ is required.

Now suppose \(d+2z\le M\), in the bounded range of lengths in the
statement.  Choose \(\delta\) first, and a finite \(L>L_*\) close
enough to two, so that the old pointwise price of
\begin{equation}\label{vtwo:mom:two-final-prefix}
                  \frac{(1-B)M+(L-2)z}{L}+\eta
\end{equation}
is smaller than its allotted loss. Remove a parameter-independent complete
original subproduct of width \(v\) such that
\[
 v_0\le v<v_0+\eta,\qquad
 v_0=\frac{(1-B)M+(L-2)z}{L},
\]
or exhaust the prime list if its total width is less than \(v_0\).
Thus \eqref{vtwo:mom:two-final-prefix} bounds the removed width,
including an excess length of at most one mesh interval. In the nonexhausted case,
\[
 d+L(z-v)\le d+2z-(1-B)M\le BM,
\]
so \(\mathcal G(B,L)\) applies.  In the exhausted case the removed
width is no greater than the requested bound and the actual
arbitrary-length no-prime theorem applies. The prime bound
\cite[Lemma~12.7]{NF3} bounds the squared modulus of the removed subproduct by
$Z^{\kappa_1v+\eps}$.  Combining the
allocated losses proves \eqref{vtwo:mom:two-bound}.
\end{proof}

\begin{remark}\label{vtwo:mom:scope}
Theorem~\ref{vtwo:mom:two} is applied to the ordinary detector and
numerator moments. Its proof uses the coefficient-three comparison
in Proposition~\ref{vtwo:mom:face-step} and finitely many selected
operator estimates with slope greater than $1/2$. The pointwise
prime estimate retains $\kappa_1$.
\end{remark}

\section{The approximate functional equation and its contours}
\label{vtwo:profiles}
In this section, we extend the compact-strip argument of
\cite[Lemmas~5.1--5.2]{V14} to the full numerator contour interval.
The smooth-weight estimate holds on any fixed positive substrip and is applied in Section~\ref{vtwo:sc:section}.

\subsection{Smooth weights beyond the \texorpdfstring{$1/10$}{1/10} contour shift}
In this subsection, we bound the approximate-functional-equation weights on a compact strip for the comparison in Section~\ref{vtwo:sc:section}.

The earlier restriction to shifts of size at most $1/10$ came from the strip chosen in the lemma on smooth weights for the approximate functional equation; the holomorphic region for the correction factors permits a larger shift of the original numerator contour.

\begin{lemma}[Smooth weights on compact substrips]
\label{vtwo:profiles-lemma}
Fix $0<\sigma_0<1/2$. For a primitive nonprincipal finite-order
Hecke character over the fixed totally complex field $F$, use the
original approximate functional equation with
\[
 V_\omega(v)=\frac1{2\pi i}\int_{(2)}e^{\xi^2}
 \left(\frac{\Gamma(\omega+\xi)}{\Gamma(\omega)}\right)^{r_F}
 v^{-\xi}\frac{d\xi}{\xi},\qquad
 T_\omega=(1+|\Im \omega|)^{r_F},\quad v>0.
\]
Uniformly for $\sigma_0\le\Rea \omega\le1-\sigma_0$ and fixed $j,N\ge0$,
\[
 |(v\partial_v)^jV_\omega(v)|
 \ll_{F,\sigma_0,j,N}(1+v/T_\omega)^{-N}.
\]
For $\omega=1/2+\theta+it$, $0\le\theta\le1/2-\sigma_0$, put
\[
 \widetilde V_\omega(v)=
 \left(\frac{\Gamma(1-\omega)}{\Gamma(\omega)}\right)^{r_F}
 v^{2\theta}V_{1-\omega}(v).
\]
After increasing the tail order by one, the same derivative bound
holds for $\widetilde V_\omega$. Before contour displacement use
\[
 H_\omega(v)=v^{2\omega-1}
 \left(\frac{\Gamma(1-\omega)}{\Gamma(\omega)}\right)^{r_F}V_{1-\omega}(v),
 \qquad H_\omega(v)=v^{2it}\widetilde V_\omega(v)
 \quad(\omega=1/2+\theta+it),
\]
with the real logarithm of $v$. Here $\Rea \omega=1/2+\theta\ge1/2$, so
$\Rea(1-\omega)=1/2-\theta$. The functions $V_\omega,H_\omega$ are
holomorphic on $0<\Rea \omega<1$; the real-line factorization is used
only after displacement. Their dyadic expansions converge normally
on compact substrips for each fixed finite annulus of character parameters.
\end{lemma}
\begin{proof}
Put $T=(1+|\Im \omega|)^{r_F}$. Euler differentiation inserts powers
of $\xi$ in the defining integral. For $v\ge T$, shift to any fixed
line $\Rea\xi=B>0$. Stirling's formula and the Gaussian
$e^{\xi^2}$ give
\[
 |(v\partial_v)^jV_\omega(v)|\ll_{F,\sigma_0,j,B}(T/v)^B.
\]
For $v\le T$, shift to $\Rea\xi=-\sigma_0/2$. Then
\[
 \Rea(\omega+\xi)\ge\sigma_0/2>0,\qquad
 (v\partial_v)^jV_\omega(v)
 =\mathbf1_{j=0}+O_{F,\sigma_0,j}((v/T)^{\sigma_0/2}).
\]
Only $\xi=0$ is crossed. These two estimates prove the required
bound for every fixed $j,N$.

The completed nonprincipal function is entire, so its functional
equation gives the same two exact AFE halves on the enlarged strip.
For $\omega=1/2+\theta+it$, Stirling gives
\[
 \left|\frac{\Gamma(1-\omega)}{\Gamma(\omega)}\right|^{r_F}
 \ll T^{-2\theta},\qquad 0\le2\theta\le1-2\sigma_0<1.
\]
Hence the normalized dual factor is bounded using
\[
 (v/T)^{2\theta}(1+v/T)^{-N-1}\le(1+v/T)^{-N}.
\]
Fixed Euler derivatives obey the same bounds. Before the contour
move use the holomorphic factor $v^{2\omega-1}$; afterwards its unitary
part is included in the Mellin twist. The exact conductor and gamma
factors are retained, and the large-$v$ bounds give normal
convergence of the dyadic tails on compact substrips.
\end{proof}

\begin{lemma}[Extended contours for the dyadic sums]
\label{vtwo:contours}
Use the nonprincipal character family and amplitude classes of
Section~\ref{vtwo:earlier-comparison}, the correction region
\cite[Lemma~13.10]{NF3}, and Theorem~\ref{vtwo:mom:two}. First fix $z$ on its final contour $\Rea z=17/50$,
then assign the amplitude classes at that fixed $z$.
No $z$-contour displacement is made after this assignment.
For $11/50\le\delta\le13/20$, every dyadic sum in
the approximate functional equation admits each fixed classwise shift
\[
 0\le\theta\le\delta/2,\qquad\Rea w=1/2-\theta,
 \qquad\theta_-=0,\quad\theta_+=\delta/2.
\]
Keep $s$ on its initial right-hand line and move the whole dyadic
integrand before the local $s$-contour displacement, absolute
values, conductor separation and conjugation of dual weights.
Retain the prescribed positive separation margins. The central-moment comparison exponent changes by
\[
 (\theta-\theta_0)\{d(1-m)-l_y\},\qquad\theta_0=\delta x/p_1,
\]
with the same central-line moment, initial prime product and prime-sum
coefficients.
\end{lemma}
\begin{proof}
Here $a=(1+\delta)/2=a_{\rm det}$ is the detector parameter, and
$s,w,z$ are the contour variables of~\cite[Lemma 13.10]{NF3}; this $z$
is not the length exponent of $Q_0$, and this $s$ is not an inner
divisor in the Gauss transformation.
The entire swept range satisfies
\[
 0\le\theta\le\delta/2,\qquad
 7/40\le\Rea w=1/2-\theta\le1/2,\qquad
 1/2\le\Rea(1-w)\le33/40.
\]
Lemma~\ref{vtwo:profiles-lemma} applies with $\sigma_0=1/7$.
Indeed, both reflected arguments satisfy
\[
 \sigma_0=1/7<7/40\le\Rea w,\Rea(1-w)\le33/40<1-\sigma_0.
\]
Use $V_\omega$ at $\omega=w$ and $\omega=1-w$.

The connecting region of~\cite[Lemma 13.10]{NF3} contains
\[
 \Rea s\ge a+16e,\quad \Rea w\ge1-a-6e,\quad \Rea z\ge17/50.
\]
On the final local contours,
\[
 \Rea w\ge1-a\quad\Longrightarrow\quad\Rea(s+w)\ge1+16e.
\]
Thus the correction holomorphy and the original unit- and nonunit-prime
bounds hold throughout. For each strict tuple,
\[
 q_p^\theta q_p^{-(j_p-1)\theta}
 =q_p^{-(j_p-2)\theta}\le1
 \qquad(j_p\ge2,\ \theta\ge0);
\]
nonstrict errors retain their positive $e$ margins. If $S_{\rm fin}$
denotes the finite places of $S$, the fixed-place majorant is summable:
\[
 \sum_{\substack{\mathfrak a\ \mathrm{integral}\\
                   \operatorname{supp}(\mathfrak a)\subset S_{\rm fin}}}
       q_{\mathfrak a}^{-1/6}
 =\prod_{p\in S_{\rm fin}}(1-q_p^{-1/6})^{-1}<\infty.
\]
The independent AFE weights and derivatives therefore remain in
the original M2 families with fixed polynomial height dependence.

Keep finite character and dyadic cutoffs. With $s$ first on its
original right-hand line, perform the contour moves in this order:
\[
 \begin{array}{c|c}
 \text{unsplit numerator}&\Rea w:\ c_w\longrightarrow1/2\\
 \text{exact two-part AFE}&\text{insert on }\Rea w=1/2\\
 \text{each holomorphic dyadic sum}&\Rea w:\ 1/2\longrightarrow1/2-\theta\\
 \text{local }s\text{-contour}&\Rea s\ge a+16e.
 \end{array}
\]
Here $c_w$ is the initial right-hand line. The first move is valid
because the numerator is entire, the reciprocal factor is independent
of $w$, and the cited region contains the path. Mellin decay removes
horizontal joins; locally uniform bounds permit removal of the cutoffs in the original
weighted height order. Only then conjugate the dual half as a whole.
Keep each actual conductor, root number and gamma ratio.

The amplitude partition depends only on the character parameter and the
fixed $z$, so the prime coefficients remain fixed during both moves.
For $q_u\asymp U=Z^d$, $D=U^m$, $Y=Z^{l_y}$,
\[
 q_u^{\theta-\theta_0}D^{-(\theta-\theta_0)}Y^{-(\theta-\theta_0)}
 \asymp Z^{(\theta-\theta_0)\{d(1-m)-l_y\}}.
\]
The bounded annular ratios remain in the common smooth test functions.
\end{proof}

Here $a\in[61/100,33/40]$, within the parameter range of
the cited connecting region. The permitted ordinary prime width changes
the estimate on the final line; it does not change these
holomorphic identities. Section~\ref{vtwo:sc:section} uses
the resulting range with the ordinary coefficient-two theorem.

\section{The scalar comparison and its exact endpoint}
\label{vtwo:sc:section}

In this section, we apply Theorem~\ref{vtwo:mom:two} to the
ordinary detector and numerator moments. The pointwise prime bound
and inverse moment retain the earlier parameter $\kappa_1$.

We shall prove strict comparison estimates at
\begin{equation}\label{vtwo:sc:rounded-boundary}
 B_{\rm rat}=\frac{8733821}{10^7}=0.8733821
\end{equation}
and at every fixed $B$ sufficiently close above
\begin{equation}\label{vtwo:sc:exact-boundary}
 B_2=\frac{777-\sqrt{1081}}{852}
 =0.873381966613207519929026778642\ldots.
\end{equation}
Section~\ref{vtwo:continuation} then gives the open half-plane
with boundary $B_2$. The limiting Dirichlet comparison value $B_2$
is identified in \cite{PR101,PR103}; here we adapt the comparison to number
fields using the ideal-character moments proved above.

\subsection{Normalization and the comparison inputs}
\label{vtwo:sc:normalization}
In this subsection, we normalize the moments of Section~\ref{vtwo:mom:section} for the comparison argument.

Fix the field, excluded places, finite character packets, and test
families of Section~\ref{vtwo:inputs}.  Write $q_a$ for the ideal norm.  A central
ordinary polynomial of length $U^m$ is denoted by $S_m$, and its
inverse counterpart by $M_r$ when its length is $U^r$.  Their
coefficients are respectively the actual ordinary coefficients and
the same coefficients multiplied by $\mu_F$; they are not arbitrary
coefficient sequences.  Original prime products are denoted by $Q$.
Every displayed character remains zero at its nonunits.

By \cite[Theorem~17.1]{NF3}, we may choose
\begin{equation}\label{vtwo:sc:seed}
 \beta_*(F)\le 0.87488664704
 <\frac{1+\kappa_1}{2},\qquad
 \kappa_1=\frac{374887}{500000}=0.749774,\qquad
 p_1=6\kappa_1=\frac{1124661}{250000}.
\end{equation}
The strict margin is $0.00000035296$. Hence
\cite[Lemma~12.7 and Theorems~10.7 and~11.2]{NF3} give the
pointwise prime estimate and the inverse moments at $\kappa_1$.

For Theorem~\ref{vtwo:mom:two}, let $m_{\rm par}$ be the free
parameter length. If the full displayed
fixed radical has width $q$, and $M=m_{\rm par}+q$, then
\begin{equation}\label{vtwo:sc:ordinary-input}
 n_1+n_2+2z\le M
 \quad\Longrightarrow\quad
 \sum_{q_k\ll Z^{m_{\rm par}}}^{\operatorname{ind}(\psi_k)\notin\Theta}
 |S_{n_1}(k)S_{n_2}(k)Q(k)|^2
 \ll Z^{M+\eps}(1+H_{\rm ext})^C.
\end{equation}
Here $z$ is the total width of the original prime factors.  Common
test functions, inherited radicals, and ordinary parameter sixth powers have
already been restored in that theorem.  The arbitrary-length
no-prime estimate \eqref{vtwo:no-prime} applies when $z=0$.

For a candidate boundary $B$ and a comparison imbalance $b$, put
\begin{equation}\label{vtwo:sc:geometry}
 \begin{gathered}
 \ell=\frac{11}{3}-4B,\qquad
 l_x=\frac{1-b-\ell}{2},\qquad l_y=\frac{1+b-\ell}{2},\\
 h=\frac{1+b+3\ell}{2}=l_y+2\ell,\qquad
 T=2l_y-h,\qquad C_0=-\frac14+\frac b6+\frac{5\ell}{4}.
 \end{gathered}
\end{equation}
Thus $l_x+l_y=1-\ell$.  The comparison parameter scale is $U=Z^\rho$;
the largest relevant moderate scale is $\rho=h$, up to a later
small upper buffer.  The letter $T$ in \eqref{vtwo:sc:geometry}
is a length expression, not an external height.

In a buffered amplitude class write
\begin{equation}\label{vtwo:sc:amplitude}
 \delta=2a-1,\qquad g=\delta x,\qquad
 0<\delta\le\frac56,\quad 0\le x\le\frac12.
\end{equation}
If an actual original prime subproduct of width $z$ is selected in
decreasing amplitude order, its squared magnitude is at least
$U^{2gz-o(1)}$.  Widths here are relative to $U$, not $Z$.
If all positive-amplitude factors are exhausted, retaining all of
them supplies the same lower bound.  A single fractional last
factor is discarded; its contribution is controlled by the fixed original
mesh.  No new prime coefficients depending on the parameter are introduced.
Keep the stock and the reference contour
\begin{equation}\label{vtwo:sc:stock}
 \mathscr L=\frac{21}{100},\qquad \theta_0=\frac{\delta x}{p_1}.
\end{equation}

The following proposition records the detector and comparison
formulas of \cite[Lemmas~13.7 and~13.9, Proposition~14.3 and
Lemma~14.7]{NF3} in this normalization.

\begin{proposition}[Detector and comparison formulas]\label{vtwo:sc:inputs}
Fix all strict contour buffers and a compact family of smooth
test functions.  After polynomial external-height factors and an arbitrary
$U^\eps$ loss, the following assertions hold.
\begin{enumerate}
\item For each fixed $1\le t\le3/2$, every nonfloor buffered bad parameter
has, in one simultaneous presentation and with one common norm
twist, a detected pair satisfying
\begin{equation}\label{vtwo:sc:detector-domain}
 r\le t+o(1),\quad r+m\ge t-o(1),\quad
 r\ge t-\frac12-o(1),\quad m\le\frac12+o(1),
\end{equation}
and
\begin{equation}\label{vtwo:sc:detector-lower}
 |M_r|^2\ge U^{\delta r-o(1)},\qquad
 |S_m|^2\ge U^{\delta m-o(1)}.
\end{equation}
The common pointwise bounds used to obtain these individual lower
bounds are
$|M_r|^2\ll U^{\delta r+\eps}$ and
$|S_m|^2\ll U^{\delta\min(m,1-m)+\eps}$ on the bounded length
ranges in question.
\item The short marked inverse moment is available under
$r+2z<1$ and $2r+8z<3$.  The unmarked long inverse moment has
exponent
\begin{equation}\label{vtwo:sc:long-inverse}
 e(r)=\max\left(1,\frac{1+5r}{6}\right).
\end{equation}
The original ordinary product moment has prime coefficient $p_1$;
\eqref{vtwo:sc:ordinary-input} improves that coefficient to two.
\item Suppose a class has count $\ll U^{R+\eps}$.  Define
\begin{equation}\label{vtwo:sc:reference-functions}
 \begin{aligned}
 E(R)&=C_0+\frac\delta2+\delta x
       \left\{\ell+\frac{h/2-l_y}{p_1}\right\}
       -\frac{3h(1-R)}4,\\
 S(R)&=\frac{3R+1}{4}+\frac{\theta_0}{2}-\frac{17}{50},\qquad
 N(R)=\frac{3R+1}{4}-\frac{\theta_0}{2},\\
 D_{\rm sh}(R)&=R+\left(\frac12-\theta_0\right)\frac3{40}-N(R).
 \end{aligned}
\end{equation}
The reference correction exponent, relative to the comparison main
term, is $E(R)+(\rho-h)S(R)$.  For a numerator block of length
$U^m$, a first-moment saving $\gamma$ relative to that reference and
a contour $0\le\theta\le\delta/2$ give the exponent
\begin{equation}\label{vtwo:sc:full-exponent}
 E(R)+(\rho-h)S(R)
 +(\theta-\theta_0)\{\rho(1-m)-l_y\}-\rho\gamma.
\end{equation}
Both halves of the approximate functional equation are included.
\item The direct comparison estimate, for general nonnegative comparison
lengths with $M=l_x+l_y$ and $b=l_y-l_x$, is
\begin{equation}\label{vtwo:sc:direct-majorant}
 \begin{aligned}
 B_{\rm low}&=\frac56+\frac{l_x}{6}-\frac\ell6
                  +G+\frac12 k,\\
 G&=\max(0,b/12,b-l_y/2),\\
 k&=\max\left(0,\frac{1+3\ell-2M}{4},
                    M+\ell-1,\frac{3\ell-1}{2}\right).
 \end{aligned}
\end{equation}
A nonempty selected full-index subset of width $d$ only decreases
this majorant, by at least $3d/8$.  The small-amplitude, floor,
small-parameter, and principal estimates have the scalar requirements
listed in Lemma~\ref{vtwo:sc:outside} below.
\end{enumerate}
All statements retain the literal natural zeros and the common
finite packets fixed in Section~\ref{vtwo:inputs}.
\end{proposition}

\begin{proof}
Use the truncated inverse identity at the zero, with inverse cutoff $U^t$
and exponential cutoff $U^{20}$. Its coefficients satisfy
\[
 a_t(1)=1,\qquad
 a_t(\mathfrak n)=\sum_{\substack{\mathfrak d\mid\mathfrak n\\N\mathfrak d\le U^t}}
 \mu_F(\mathfrak d)=0\quad(1<N\mathfrak n\le U^t).
\]
The character multiplier may vanish; the coefficient identity remains valid.
After the Mellin shift and dyadic separation,
\[
 r\le t+o(1),\qquad r+m\ge t-o(1),\qquad
 |M_rS_m|^2\ge U^{\delta(r+m)-o(1)}.
\]
Comparing with the simultaneous pointwise bounds gives
\[
 \begin{gathered}
 m\le1/2+o(1),\qquad r\ge t-1/2-o(1),\\
 |M_r|^2\ge |M_rS_m|^2U^{-\delta m-o(1)}
       \ge U^{\delta r-o(1)},\\
 |S_m|^2\ge |M_rS_m|^2U^{-\delta r-o(1)}
       \ge U^{\delta m-o(1)}.
 \end{gathered}
\]
The inverse estimates are \cite[Theorems~10.7 and~11.2]{NF3},
with their strict length conditions.

To control the detecting twists simultaneously, fix the discrete presentation and the
dyadic lengths first, and enclose all remaining test function parameters
in a common box $\mathcal B$.  Repeated Sobolev gives
\begin{equation}\label{vtwo:sc:sobolev}
 \sum_u\sup_{\mathbf t\in\mathcal B}|P_u(\mathbf t)|^2
 \ll\sum_{\alpha\in\{0,1\}^{\dim\mathcal B}}
 \int_{\mathcal B^+}\sum_u|\partial^\alpha P_u(\mathbf t)|^2
             \,d\mathbf t.
\end{equation}
Logarithmic derivatives of normalized annular test functions have bounded
seminorms.  Norm-twist differences are put into the original prime
test functions; the arithmetic coefficients and prime intervals remain
unchanged.  Apply the appropriate moment inside the integral.
Only then evaluate the parameter-dependent detector.  The fixed box volume and
derivative bounds give a polynomial height factor.

The comparison assertions follow from
\cite[Proposition~14.3 and Lemma~14.7]{NF3},
with the compact-strip contour justification of
Lemma~\ref{vtwo:contours}.
The three changes in \eqref{vtwo:sc:full-exponent} are
\[
 \begin{aligned}
 \Delta E&=(\theta-\theta_0)(\rho-l_y)
       -(\theta-\theta_0)\rho m-\rho\gamma\\
 &=(\theta-\theta_0)\{\rho(1-m)-l_y\}-\rho\gamma.
 \end{aligned}
\]
Thus $p_1$ remains the reference parameter.

The functional equation is applied to the whole numerator factor;
its conductor test function is separated before the positive moment,
and its root number has modulus one.  Formula
\eqref{vtwo:sc:direct-majorant} is the four-branch comparison theta
and additive-Gram estimate of \cite[Proposition~13.4]{NF3}.
\end{proof}

\subsection{The improved count and the complementary classes}
\label{vtwo:sc:count-section}
In this subsection, we apply the moment of Theorem~\ref{vtwo:mom:two} to the detector of Section~\ref{vtwo:sc:normalization}.

Set
\begin{equation}\label{vtwo:sc:main-rectangle}
 \mathcal D=[11/50,13/20]\times[6/25,1/2].
\end{equation}
For the inverse detector use the limiting admissible width
$z_I(r)=(1-r)/2$.  Its saving, divided by $\delta$, is
\begin{equation}\label{vtwo:sc:inverse-saving}
 F_I(r)=r+2xz_I(r)=x+(1-x)r.
\end{equation}
For the ordinary detector, apply \eqref{vtwo:sc:ordinary-input}
to $S_m^2Q$.  This is a fourth moment of the detected ordinary
sum.  The permitted width and saving are
\begin{equation}\label{vtwo:sc:ordinary-saving}
 z_2(m)=\frac{1-2m}{2},\qquad
 F_2(m)=2m+2xz_2(m)=x+2(1-x)m.
\end{equation}
Widths in these formulas are decreased slightly when applying a
strict source inequality.

\begin{lemma}[One common detector cutoff]\label{vtwo:sc:main-count}
For $(\delta,x)\in\mathcal D$, put
\begin{equation}\label{vtwo:sc:detector-choice}
 \begin{gathered}
 A=\frac56-\delta,\qquad
 m_d=\frac{5/6-\delta x}{5/2-\delta-2\delta x},\qquad
 r_d=2m_d,\qquad t_d=3m_d,\\
 F_d=x+2(1-x)m_d,\qquad
 R_d=1-\delta F_d=\frac16+A t_d.
 \end{gathered}
\end{equation}
Then the buffered class has count $\ll U^{R_d+\eps}$, with the
common height and test function factors specified above.  Uniformly on
this rectangle,
\begin{equation}\label{vtwo:sc:detector-margins}
 0.35<m_d<0.49,\qquad 0.6<r_d<1,\qquad 1<t_d<1.5.
\end{equation}
\end{lemma}

\begin{proof}
The denominator in \eqref{vtwo:sc:detector-choice} is positive.
The identities follow by balancing
$F_I(r_d)=F_2(m_d)$ and the resulting short count with the long
count $1/6+A t_d$.  Their strict ranges are among the exact
polynomial inequalities proved in
Proposition~\ref{vtwo:sc:rational-certificate}.

Use the single cutoff $t_d$ in Proposition~\ref{vtwo:sc:inputs}.
For $r\ge1$,
\[
 e(r)-\delta r=\frac16+Ar
 \le\frac16+At_d+o(1)=R_d+o(1).
\]
Near $r=1$ or $m=1/2$, the unmarked inverse or ordinary fourth moment gives
\[
 1-\delta<R_d=1-\delta F_d\qquad(F_d<1).
\]
Choose these endpoint strips inside this strict difference.

Outside these strips, if $r\ge r_d$ use
\eqref{vtwo:sc:inverse-saving}.  Otherwise
\eqref{vtwo:sc:detector-domain} implies $m\ge m_d-o(1)$,
and \eqref{vtwo:sc:ordinary-saving} applies.  Both savings are
increasing in their indicated length.  At $m=0.49$ the ordinary
saving is $0.98+0.02x>F_d$; it increases up to $m=0.5$, where the
no-prime treatment takes over.  Thus no detected factor is chosen from a
different detector cutoff to improve either branch.

For the inverse branch, $z_I(r_d)<0.20<\mathscr L$ and
$2r+8z_I(r)=4-2r<3$, with a fixed margin by $r>0.6$.
For the ordinary branch, $z_2(m_d)<0.15<\mathscr L$.
Decrease these widths and the detector tolerances within the
strict margins.  Decreasing-amplitude whole factors then realize
the required prime products, with a fixed mesh loss.  The common
Sobolev estimate \eqref{vtwo:sc:sobolev} completes the use of
Markov's inequality on the actual buffered class.
\end{proof}

For the complementary classes we need no new detector.  To give
the count explicitly, put
\begin{equation}\label{vtwo:sc:old-count}
 \begin{gathered}
 c=\frac2{p_1},\qquad D=3-(1+2c)x,\qquad
 P=(2-2cx)(1-x),\qquad J=(5/6-\delta)D+\delta P,\\
 R_s=1-\delta+\frac{(5/6-\delta)\delta P}{2J}.
 \end{gathered}
\end{equation}
Here $J>0$ on $[1/8,5/6]\times[0,1/2]$.  Indeed the old
ordinary saving is
$2x/p_1+(2-4x/p_1)m$, whereas the inverse saving is
\eqref{vtwo:sc:inverse-saving}.  Their crossing on $r+m=t$
gives the denominator $D$ in \eqref{vtwo:sc:old-count}.
Balancing that short count with $1/6+(5/6-\delta)t$ gives
$t=1+\delta P/(2J)$ and the displayed $R_s$.
The same endpoint-strip, stock, and Sobolev argument as above is
the count of \cite[Section~13.4]{NF3}.

The closed rectangles
\begin{equation}\label{vtwo:sc:complement-cover}
 \begin{split}
 \mathcal D_1&=[1/8,5/6]\times[0,6/25],\\
 \mathcal D_2&=[1/8,11/50]\times[6/25,1/2],\\
 \mathcal D_3&=[13/20,5/6]\times[6/25,1/2]
 \end{split}
\end{equation}
satisfy
\[
 \mathcal D\cup\mathcal D_1\cup\mathcal D_2\cup\mathcal D_3
 =[1/8,5/6]\times[0,1/2].
\]
On each $\mathcal D_i$, the reference exponent alone is negative.

\subsection{The reference numerator and the coefficient-two saving}
\label{vtwo:sc:numerator-section}
In this subsection, we estimate the numerator using the class counts of Section~\ref{vtwo:sc:count-section}.

The following elementary first-moment calculation uses the
approximate functional equation \cite[Lemma~14.2]{NF3} with common test functions.

\begin{lemma}[A reference valid at all lengths]\label{vtwo:sc:reference}
Suppose $\#\mathscr B\ll U^{R+\eps}$ and
\begin{equation}\label{vtwo:sc:reference-supply}
 (p_1-2\delta x)\mathscr L>R.
\end{equation}
Then the old ordinary moment, the no-prime theorem, and the trivial
short-sum bound give the reference exponent $N(R)$ in
\eqref{vtwo:sc:reference-functions}, for every numerator length
required by the approximate functional equation.
\end{lemma}

\begin{proof}
For $0\le m\le1/2$ and
$z=(1-2m)/p_1\le\mathscr L$, the old moment gives
\[
 \sum_{u\in\mathscr B}|S_m(u)|
 \le(\#\mathscr B)^{3/4}
       \left(\sum_{u\in\mathscr B}|S_m(u)|^4\right)^{1/4}
 \ll U^{(3R+1)/4-gz/2+\eps}.
\]
Since $\theta_0=g/p_1$,
\[
 \frac{3R+1}{4}-\frac{gz}{2}-\theta_0m
 =\frac{3R+1}{4}-\frac{\theta_0}{2}=N(R).
\]
If $z>\mathscr L$, then $m\le m_*=(1-p_1\mathscr L)/2$, and the trivial bound gives
\[
 R+(1/2-\theta_0)m-N(R)
 \le\frac{R-(p_1-2g)\mathscr L}{4}<0.
\]
For $m\ge1/2$, the arbitrary-length no-prime fourth moment gives
\[
 \frac{3R+1}{4}-\theta_0m\le N(R).
\]

These estimates apply
to each whole reflected factor, with common conductor test functions
separated first.  Finite partitions of the conductor and of the
test function parameters, followed by \eqref{vtwo:sc:sobolev}, preserve
the bound for both halves of the approximate functional equation.
\end{proof}

Define
\begin{equation}\label{vtwo:sc:numerator-gain}
 J_N=\frac52-\frac5{p_1},\qquad
 \gamma_2(m)=\frac{\delta xJ_N}{10}(1-2m).
\end{equation}
For $0.30\le m\le0.47$,
\[
 z_2(m)=\frac{1-2m}{2}\le0.20<\mathscr L.
\]
Apply \eqref{vtwo:sc:ordinary-input} to $S_m^2Q$ and use H\"older:
\[
 \sum_{u\in\mathscr B}|S_m(u)|
 \ll U^{(3R+1)/4-gz_2(m)/2+\eps},\qquad
 \frac g2\left(\frac{1-2m}{2}-\frac{1-2m}{p_1}\right)
 =\gamma_2(m).
\]

Let
\begin{equation}\label{vtwo:sc:critical-numerator}
 m_0=1-l_y/h.
\end{equation}
At top parameter scale $\rho=h$, the contour coefficient in
\eqref{vtwo:sc:full-exponent} vanishes precisely at $m=m_0$.
Choose $\theta=0$ to its left and $\theta=\delta/2$ to its
right.  The savings on the new band are respectively
\[
 h\gamma_2(m)+\theta_0 h(m_0-m),\qquad
 h\gamma_2(m)+(\delta/2-\theta_0)h(m-m_0).
\]
Denote these two affine functions by $A_-(m)$ and $A_+(m)$. Then
\[
 A_-'(m)=-h\delta x/2\le0,\qquad
 A_+'(m)=h\delta(1-x)/2>0.
\]
For $0.30<m_0<0.47$,
\[
 \min_{0.30\le m\le m_0}A_-(m)
 =\min_{m_0\le m\le0.47}A_+(m)=h\gamma_2(m_0).
\]
The three required lower bounds are

\begin{equation}\label{vtwo:sc:three-gains}
 \begin{aligned}
 G_N&=\frac{\delta xJ_N}{10}(2l_y-h),\\
 G_L&=\theta_0(0.70h-l_y),\\
 G_R&=(\delta/2-\theta_0)(l_y-0.53h).
 \end{aligned}
\end{equation}
Here $G_L$ is the minimum baseline saving with $\theta=0$ on
$3/40\le m\le0.30$, and $G_R$ is the baseline saving at
$m=0.47$ with $\theta=\delta/2$.

For clarity, the treatment after $0.47$ retains the amplified old
reference on $[0.47,0.5]$.  Only at and above $0.5$ does the
no-prime arbitrary-length clause of
Lemma~\ref{vtwo:sc:reference} supply that reference.  At any fixed
$\rho$, the full baseline exponent with $\theta=\delta/2$
decreases with $m$.  Consequently the fixed endpoint $0.47$
majorizes the entire longer range, including the reflected blocks;
no selected-prime estimate for an unbounded length is being assumed.

For $m<3/40$, use the trivial short-sum estimate.  Relative to
$N(R)$ it contributes at most $D_{\rm sh}(R)$.  We have therefore
reduced all numerator lengths to the following four tests:
\begin{equation}\label{vtwo:sc:numerator-tests}
 \begin{array}{c|c}
 \text{numerator range}&\text{required top-scale inequality}\\ \hline
 0\le m<3/40&E(R)+hD_{\rm sh}(R)<0\\
 3/40\le m\le0.30&E(R)<G_L\\
 0.30\le m\le0.47&E(R)<G_N\\
 m\ge0.47&E(R)<G_R.
 \end{array}
\end{equation}

\subsection{Exact inequalities on the full parameter range}
\label{vtwo:sc:certificate-section}
In this subsection, we prove the inequalities needed for the numerator estimates of Section~\ref{vtwo:sc:numerator-section}.

For \eqref{vtwo:sc:rounded-boundary} choose
\begin{equation}\label{vtwo:sc:rational-parameters}
 b=\frac{499781491}{5\cdot10^9},\qquad
 \ell=\frac{1298537}{7500000},\qquad
 h=\frac{8096855491}{10^{10}},\qquad
 l_y=\frac{13902270473}{3\cdot10^{10}}.
\end{equation}
Then
\begin{equation}\label{vtwo:sc:rational-lengths}
 T=\frac{3513974473}{3\cdot10^{10}},\qquad
 m_0=\frac{10388296000}{24290566473}
       =0.4276679183891\ldots.
\end{equation}

\begin{proposition}[The rational comparison inequalities]
\label{vtwo:sc:rational-certificate}
Use \eqref{vtwo:sc:seed} and
\eqref{vtwo:sc:rational-parameters}.  On $\mathcal D$, the
following inequalities hold on the entire closed rectangle:
\begin{equation}\label{vtwo:sc:main-certificate}
 \begin{gathered}
 G_L-E(R_d)>10^{-8},\quad G_N-E(R_d)>10^{-8},\quad
 G_R-E(R_d)>10^{-8},\\
 \frac15<S(R_d)<1,\qquad E(R_d)<\frac1{250},\qquad
 (p_1-2\delta x)\mathscr L>R_d,\\
 E(R_d)+hD_{\rm sh}(R_d)<-10^{-5},\qquad
 0<S(R_d)+D_{\rm sh}(R_d)<2,\\
 0.35<m_d<0.49,\quad 0.6<r_d<1,\quad1<t_d<1.5,\\
 0.98+0.02x>F_d,\qquad \gamma_2(0.30)<0.02.
 \end{gathered}
\end{equation}
On $[1/8,5/6]\times[0,1/2]$, one has
\begin{equation}\label{vtwo:sc:complement-certificate}
 J>0,\qquad 0<S(R_s)<1,\qquad
 (p_1-2\delta x)\mathscr L>R_s.
\end{equation}
On each $\mathcal D_i$ in
\eqref{vtwo:sc:complement-cover},
\begin{equation}\label{vtwo:sc:complement-negative}
 E(R_s)<-10^{-5}.
\end{equation}
All denominator signs in these assertions are positive.
\end{proposition}

\begin{proof}
Substitute the displayed definitions into
\eqref{vtwo:sc:main-certificate}--\eqref{vtwo:sc:complement-negative},
subtract the stated positive margins, and clear the positive
denominators. Appendix~\ref{vtwo:scalar-verification} gives
the complete list of resulting functions and their exact bounds.

For a polynomial on a rational rectangle $[a,b]\times[c,d]$,
make the substitution $X=a+(b-a)v$, $Y=c+(d-c)w$.  If its power
coefficients on $[0,1]^2$ are $c_{ij}$ and its separate degrees
are $M,N$, its Bernstein coefficients are
\begin{equation}\label{vtwo:sc:bernstein}
 b_{kl}=\sum_{i\le k,\ j\le l}c_{ij}
        \frac{\binom{k}{i}}{\binom{M}{i}}
        \frac{\binom{l}{j}}{\binom{N}{j}}.
\end{equation}
For the tensor Bernstein basis $B_{kl}$,
\[
 P=\sum_{k,l}b_{kl}B_{kl},\qquad B_{kl}\ge0,\qquad
 \sum_{k,l}B_{kl}=1
 \quad\Longrightarrow\quad
 \min_{k,l}b_{kl}\le P\le\max_{k,l}b_{kl}.
\]
Bisect at rational midpoints until every coefficient is positive.
For a positive numerator $P$ and denominator $D$,
\[
 P\ge P_{\min}>0,\quad0<D\le D_{\max}
 \quad\Longrightarrow\quad P/D\ge P_{\min}/D_{\max}>0.
\]
All coefficients and subdivisions are rational.

The alternating midpoint subdivisions in
Appendix~\ref{vtwo:scalar-verification} terminate at depth at
most thirteen. Every accepted rectangle has positive Bernstein
coefficients. The least listed quotient bound after subtracting
the stated margins is
\[
                   194222\cdot10^{-12}>1.9422\cdot10^{-7}.
\]
The same appendix gives the constant inequalities used below.
\end{proof}

\begin{lemma}[All remaining scalar and comparison ranges]
\label{vtwo:sc:outside}
The parameters above satisfy the direct, stock, small-amplitude,
floor, small-parameter, and principal inequalities of
\cite[Sections~13.2, 13.5 and Proposition~14.6]{NF3}.  Together
with Proposition~\ref{vtwo:sc:rational-certificate}, they give a
strict correction saving on every retained class and numerator
length.
\end{lemma}

\begin{proof}
First, the following strictly positive geometric differences are
obtained by rational substitution:
\begin{equation}\label{vtwo:sc:geometry-checks}
 \begin{gathered}
 b>0,\quad \ell-\frac16>0,\quad\frac15-\ell>0,\quad
 l_x-\ell>0,\quad l_y-\ell-\frac{11b}{6}>0,\\
 p_1\ell-\frac34>0,\quad T>0,\quad\frac12-l_y>0,\quad B-0.87>0,\\
 \frac{\ell}{h+10^{-9}}>\mathscr L,\qquad
 \frac{\ell}{h-1/40}<\frac29,\qquad
 0.30<m_0<0.47,\qquad 0.57<l_y/h<0.59.
 \end{gathered}
\end{equation}
Since $M=1-\ell$ and $\ell<1/5$, the four branches in
\eqref{vtwo:sc:direct-majorant} give $k=0$.
Also $G=b/12$, since $l_y>11b/6$.
Thus the empty-subset direct exponent is exactly
\[
 \frac56+\frac{M}{12}-\frac\ell6
 =\frac{11}{12}-\frac\ell4=B.
\]
Every nonempty subset is smaller.  As usual the final direct bound
allows an arbitrarily small positive exponent loss.

For main-rectangle parameters with $\rho\le h-1/40$, use the reference
instead of the improved numerator.  Its exponent is at most
\begin{equation}\label{vtwo:sc:lower-rows}
 \frac1{250}-\frac1{40}\frac15=-\frac1{1000}.
\end{equation}
For the complementary rectangles the negative reference exponent
improves as $\rho$ decreases, by
\eqref{vtwo:sc:complement-certificate}.  In the remaining interval
near $h$, use \eqref{vtwo:sc:numerator-tests}.
On bounded numerator bands with $m\ge3/40$, the full slope in
$\rho$ is greater than
\begin{equation}\label{vtwo:sc:row-slope}
 \frac15-0.073\frac{37}{40}-0.02=0.112475>\frac1{10},
\end{equation}
because $\theta_0<0.073$ and the largest new saving is less than
$0.02$.  Its upper bound is two.  The short-source slope is
$S+D_{\rm sh}$, already tested in
\eqref{vtwo:sc:main-certificate}.  On the long range first
majorize by the fixed endpoint $m=0.47$; its slope is
$S+0.53(\delta/2-\theta_0)$, positive and less than two.
It follows that an upper parameter buffer $h+\zeta$ contributes at most
$2\zeta$.  These arguments do not apply an unbounded-length
slope bound to the approximate functional equation.

We give the small-amplitude calculation explicitly.  For
$0\le\delta\le1/8$ one may retain the weaker old parameter
$\kappa=3/4$.  Put
\[
 A=5/6-\delta,\quad D=3-17x/9,\quad
 P=(2-8x/9)(1-x),\quad J=AD+\delta P,
\]
and $R=1-\delta+A\delta P/(2J)$.  With $v=1/2-x$, the
polynomial identity
\begin{equation}\label{vtwo:sc:small-amplitude-identity}
 2J-3AP-\frac{44}{27}xJ
 =\frac{250x^2}{729}
  +\frac\delta{243}(352v^3+948v^2+984v+199)\ge0
\end{equation}
implies
$R\le1-2\delta/3-22\delta x/81$.
The source's small-amplitude contour, with
$\theta=g\min(\ell/\rho,2/9)$, is bounded at top scale by
\[
 C_0+\frac\delta2+\ell\delta x
       \left(\frac12+\frac{2\ell}{h}\right)
       -\frac{3h(1-R)}4
 \le C_0+\delta\left\{\frac{1-h}{2}+Q_{\rm sm}x\right\},
\]
where
\begin{equation}\label{vtwo:sc:small-amplitude-constants}
 Q_{\rm sm}=\ell\left(\frac12+\frac{2\ell}{h}\right)
                     -\frac{11h}{54}<0,\qquad
 C_0+\frac{1-h}{16}<-\frac1{250}.
\end{equation}
The positive margin in the latter inequality is exactly
$0.001023130452$.  This covers small amplitudes without extending
the main rectangle down to zero.  The lowest buffered bins use
the trivial count, and the remaining small comparison parameters use the
unamplified estimates of \cite[Section~13.5 and Proposition~14.6]{NF3}.  Their requirements are respectively
\begin{equation}\label{vtwo:sc:floor-small-rows}
 C_0+\frac{1/2+3\ell/2}{50}<-\frac1{1000},\qquad
 \frac{13h}{75}-\frac{l_y}{2}+\frac1{50}<-\frac1{20}.
\end{equation}
The positive differences in these inequalities are
$21709069/(3\cdot10^{10})$ and greater than $0.021359$.
Bounded nonprincipal unit parameters are included in the second bound.
Far parameters use the original right contours and a sufficiently large
fixed far-parameter exponent, after all polynomial height orders are
fixed.

Finally the actual principal paths lie in
\begin{equation}\label{vtwo:sc:principal-box}
 \Rea s\ge0.87,\qquad\Rea w\ge0.95,\qquad\Rea z\ge0.165.
\end{equation}
Lemma~\ref{vtwo:principal-box} proves the required normal
convergence and nonvanishing there from the exact local
polynomial, rather than from the older numerical cutoff in a
previous comparison.  Its five selected-prime error exponents
have minimum $0.87$, so one can fix
$\omega_P=0.435\min_i\ell_i>0$ for the original positive-width
prime intervals.  The principal savings $l_y/20$ and $h/600$ are
unchanged.  Choose the later contour buffer $e$ so that, for
example,
\[
 l_y/20-(20+h)e>0,\qquad h/600-20e>0,\qquad
 \omega_P-20e>0.
\]
Finite inducing and principal parameters therefore retain their own
strict estimates; \eqref{vtwo:sc:ordinary-input} is never applied
to an inducing character excluded by that theorem.
\end{proof}

\begin{proposition}[Strict comparison at the rational boundary]
\label{vtwo:sc:rounded-comparison}
For $B=B_{\rm rat}$, the parameters
\eqref{vtwo:sc:rational-parameters} supply a positive numerical
saving in the comparison, uniform over all the amplitude, parameter,
numerator-length, and principal decompositions.  Constants may
depend on the fixed field and tests.  The estimates needed for
the Mellin argument are
\begin{equation}\label{vtwo:sc:comparison-output}
 \begin{aligned}
 |J_\eta(Z)|&\ll_\eta Z^{C(B)+\eps_{\rm low}},\\
 |J_\eta(Z)-f_\eta(Z)|&\ll_\eta
                       Z^{C(\beta)-m_{\rm save}/2},
 \qquad C(s)=s-\frac{4+b}{6},
 \end{aligned}
\end{equation}
for some $m_{\rm save}>0$, whenever $\beta=\beta_*(F)>B$ and
$0<\eps_{\rm low}<(\beta-B)/4$ is fixed sufficiently small.
\end{proposition}

\begin{proof}
The closed cover \eqref{vtwo:sc:main-rectangle},
\eqref{vtwo:sc:complement-cover}, and the small-amplitude range
is exhaustive.  Lemma~\ref{vtwo:sc:main-count} and
Proposition~\ref{vtwo:sc:rational-certificate}, together with
Lemma~\ref{vtwo:sc:outside}, give a positive margin for each
part.  Take a common margin smaller than their finite minimum.
Use a still smaller portion for strict detector length conditions,
prime-width decrements, the original mesh, and the upper parameter
buffer.  For each requested moment loss, fix the finite face
chain in Theorem~\ref{vtwo:mom:two}, with its selector strictly
larger than one half, before the arithmetic data.  No endpoint
operator estimate at one half is used.

The Sobolev and derivative orders are finite.  Choose the small
external-height powers only after these orders, so their
polynomial contributions fit inside the common margin.  Choose the
rapid tail orders afterward.  At fixed complex variables and
fixed parameter dyad the complete holomorphic numerator is moved
before absolute values; both functional-equation halves and all
natural deletions remain in that expression.  This is precisely
the contour order of Lemma~\ref{vtwo:contours} and
\cite[Lemma~14.7]{NF3}, with strict inequalities
on every class.  Summing the logarithmically many dyadic pieces
and the rapidly convergent test function tails consumes another fixed
fraction of the saving.  The direct estimate and the corrected
comparison then give \eqref{vtwo:sc:comparison-output}.
The continuation of its Mellin transform and the passage from
the family supremum to fixed targets are proved in
Section~\ref{vtwo:continuation}.
\end{proof}

\subsection{Attaining the algebraic boundary as an infimum}
\label{vtwo:sc:attainability-section}
In this subsection, we extend the comparison of Section~\ref{vtwo:sc:certificate-section} to every fixed boundary sufficiently close above $B_2$.

Set $z_0=\sqrt{1081}$ and define
\begin{equation}\label{vtwo:sc:contact-parameters}
 \delta_2=\frac{61-z_0}{66},\qquad
 b_2=-\frac{11}{71}+\frac{595z_0}{76751}.
\end{equation}
Thus $\delta_2=0.4260823568856485\ldots$ and
$b_2=0.0999562982254378\ldots$.  Keep $b=b_2$, the same
rectangles, and the same numerator bands.  Let
\begin{equation}\label{vtwo:sc:active-function}
 \begin{aligned}
 g(B,\delta,x)&=G_N-E(R_d)\\
 &=\frac14-\frac b6-\frac{5\ell}{4}-\frac\delta2
 -\delta x\ell+\frac{3h(1-R_d)}4+\frac{\delta xT}{4}.
 \end{aligned}
\end{equation}
The second equality follows directly from
\eqref{vtwo:sc:numerator-gain}; every occurrence of $p_1$
cancels.  This is the only scalar margin that vanishes at the
exact endpoint.

\begin{lemma}[The unique double contact]\label{vtwo:sc:double-contact}
At $B=B_2$, $g\ge0$ on $\mathcal D$, with equality only at
$(\delta,x)=(\delta_2,1/2)$.  Moreover $\partial_Bg>0$
uniformly on $\mathcal D$, with $b=b_2$ held fixed.
\end{lemma}

\begin{proof}
Algebraic substitution gives the exact factorization
\begin{equation}\label{vtwo:sc:contact-factorization}
 g(B_2,\delta,1/2)
 =\frac{178/213-(5179/460506)z_0}{5-4\delta}
                    (\delta-\delta_2)^2.
\end{equation}
The coefficient in front of the square is greater than
$0.11308683$ throughout $[0.22,0.65]$.
On $[0.4,0.46]\times[0.24,0.5]$, polynomial division at $x=1/2$
and exact coefficient bounds give
\begin{equation}\label{vtwo:sc:transverse-contact}
 \frac{g(B_2,\delta,x)-g(B_2,\delta,1/2)}{1/2-x}
 >0.00908267,
\end{equation}
where the quotient has its continuous value after cancelling
$1/2-x$ at $x=1/2$.  On the two remaining rectangles
$[0.22,0.4]\times[0.24,0.5]$ and
$[0.46,0.65]\times[0.24,0.5]$, the saving is greater than
$7.2884\cdot10^{-5}$.  These facts prove the uniqueness of the
zero, including the closed boundaries of the rectangles.

For the derivative there is a particularly simple formula:
\begin{equation}\label{vtwo:sc:boundary-derivative}
 \partial_Bg
 =\frac{-26\delta^2x^2+14\delta^2x+5\delta x-25\delta+25}
          {5-2\delta-4\delta x}
 >2.3723473.
\end{equation}
The derivative is independent of $B$ and of $b_2$.

Use the Bernstein procedure \eqref{vtwo:sc:bernstein} over
$\mathbb Q(z_0)$. For rational $0<l<u$ with $l^2<1081<u^2$,
\[
 a+bz_0\ge\begin{cases}a+bl,&b\ge0,\\a+bu,&b<0.\end{cases}
\]
Rational midpoint subdivision gives the stated bounds on the three
rectangles and on $\partial_Bg$, including their boundaries.
\end{proof}

\begin{proposition}[Strict comparisons arbitrarily near $B_2$]
\label{vtwo:sc:infimum-comparison}
For every fixed $B>B_2$ sufficiently close to $B_2$, the geometry
\eqref{vtwo:sc:geometry} with $b=b_2$ satisfies the conclusions
of Proposition~\ref{vtwo:sc:rounded-comparison}, with constants
and saving allowed to depend on $B-B_2$.
\end{proposition}

\begin{proof}
Let $f_j$ denote the nonactive margins in
Proposition~\ref{vtwo:sc:rational-certificate} and
Lemma~\ref{vtwo:sc:outside}, on their closed domains $\mathcal D_j$.
Appendix~\ref{vtwo:scalar-verification} gives
\[
 \min_j\inf_{\mathcal D_j}f_j(B_2,b_2)>0.
\]
For the nonactive function entries, the least listed lower bound is
$14627855\cdot10^{-12}>1.46278\cdot10^{-5}$; the constant entries
are also strict. Thus, for some $\eta_B,\mu>0$,
\[
 B_2\le B\le B_2+\eta_B\quad\Longrightarrow\quad
 \min_j\inf_{\mathcal D_j}f_j(B,b_2)\ge\mu.
\]
For $B>B_2$, the active margin satisfies, by Lemma~\ref{vtwo:sc:double-contact},
\[
 g(B,\delta,x)>g(B_2,\delta,x)
       +2.3723473(B-B_2)\ge2.3723473(B-B_2).
\]
For each fixed $B>B_2$, take the final losses below
$\min\{\mu,2.3723473(B-B_2)\}$. No fixed active margin is
required as $B\downarrow B_2$.

Now make the finite choices in the proof of
Proposition~\ref{vtwo:sc:rounded-comparison}.  Their constants
need not be uniform as $B$ decreases to $B_2$.  In particular
the ordinary coefficient two is obtained by a finite choice for
each prescribed loss; no infinite induction is applied to the
arithmetic data.  This proves the required strict comparisons.
After Section~\ref{vtwo:continuation}, any point with real part
greater than $B_2$ is covered by choosing such a fixed $B$
below it.  No assertion on the boundary line is made.
\end{proof}

\subsection{Optimality within the specified positive comparison}
\label{vtwo:sc:optimality-section}
In this subsection, we prove the converse inequality for the comparison system of Section~\ref{vtwo:sc:normalization}.

We finish by specifying exactly what is optimized.  Retain
\eqref{vtwo:sc:direct-majorant}, the short inverse saving
\eqref{vtwo:sc:inverse-saving}, the long inverse exponent
\eqref{vtwo:sc:long-inverse}, the fourth-moment H\"older return,
and the original amplitude information
\eqref{vtwo:sc:amplitude}.  Allow arbitrary detector cutoffs in
the supplied domain, arbitrary comparison rectangles, and
arbitrary positive comparison lengths with $b=l_y-l_x\ge0$.
For each application to the ordinary detector or numerator, allow the full
permitted prime width
\begin{equation}\label{vtwo:sc:optimistic-capacity}
 z(m)\le\frac{1-2m}{2}.
\end{equation}
The two uses may choose different smaller widths.  Grant away
all reflection, stock, exceptional-parameter, and width-floor
restrictions that could decrease this width. This is an
optimistic positive comparison system, not the class of all
possible estimates for the underlying arithmetic sums.

\begin{theorem}[The exact scalar infimum]\label{vtwo:sc:optimality}
The infimum of boundaries supplied by this specified system is
$B_2$.  In particular, arbitrary unequal positive comparison lengths
with $b\ge0$, changes of detector cutoff, and a change only in
the old reference parameter $p_1$ do not produce a boundary
below $B_2$.
\end{theorem}

\begin{proof}
We first derive the necessary count at $x=1/2$.  The short
inverse and ordinary savings are $(1+r)/2$ and $1/2+m$.
For a cutoff $1\le t\le3/2$, the admissible split
\[
 r=2t/3,\qquad m=t/3
\]
equalizes them and forces the supplied short-count exponent
$1-\delta(1/2+t/3)$.  The separate split $(r,m)=(t,0)$
forces the increasing long-count exponent
$1/6+(5/6-\delta)t$.  At $\delta=\delta_2$ the ordinary
alternative at this second split is no better: its count
$1-\delta_2/2$ exceeds the long count by at least
$\delta_2-5/12>0$.  A zero-length annulus here means a limit
of allowed shrinking length exponents.

The decreasing and increasing bounds cross at
\begin{equation}\label{vtwo:sc:critical-count}
 t_* =\frac{5-3\delta}{5-4\delta},\qquad
 F(\delta)=\frac{25-18\delta}{30-24\delta},\qquad
 R(\delta)=1-\delta F(\delta).
\end{equation}
Lemma~\ref{vtwo:sc:main-count} attains this crossing. In the supplied
comparison system, the two adverse splits therefore give
\[
 \inf_{1\le t\le3/2}\max\left\{
 1-\delta_2(1/2+t/3),\ \frac16+(5/6-\delta_2)t\right\}
 =R(\delta_2).
\]
Even granting both short formulas for $0<t<1$ gives
\[
 1-\delta_2(1/2+t/3)\ge1-5\delta_2/6>R(\delta_2).
\]
This concerns the stated inequalities; no arithmetic class is asserted
to realize an adverse split.

For the balanced geometry the critical numerator length is
$m_0=1-l_y/h$.  At this length the contour coefficient vanishes,
so no numerator contour can improve the top-scale value.
The necessary reference excess and maximal numerator saving are
\begin{equation}\label{vtwo:sc:balanced-obstruction}
 \begin{aligned}
 E_*={}&-\frac14+\frac b6+\frac{5\ell}{4}+\frac\delta2
 +\frac\delta2\left\{\ell+\frac{h/2-l_y}{p_1}\right\}
 -\frac{3h\delta F(\delta)}4,\\
 G_*={}&\frac{\delta T}{20}\left(\frac52-\frac5{p_1}\right).
 \end{aligned}
\end{equation}
The parameter $p_1$ cancels in $E_*-G_*$, and
\begin{equation}\label{vtwo:sc:b-derivative}
 \partial_b(E_*-G_*)
 =\frac{33\delta^2-61\delta+20}{24(5-4\delta)}.
\end{equation}
Its smaller zero is $\delta_2$.  At that amplitude
\begin{equation}\label{vtwo:sc:balanced-dual}
 E_*-G_*=\frac{221-2\sqrt{1081}}{33}(B_2-B).
\end{equation}
This already excludes $B<B_2$ for all balanced imbalances.

We now remove the balanced total-length assumption.  Write
\[
 M=l_x+l_y,\quad b=l_y-l_x\ge0,\quad
 h=1-l_x+\ell,\quad l_y=(M+b)/2,\quad T=2l_y-h.
\]
The direct estimate implies the three necessary planes
\begin{equation}\label{vtwo:sc:free-direct-planes}
 \begin{gathered}
 B\ge\mathcal L_0=\frac56+\frac M{12}-\frac\ell6,
 \qquad
 B\ge\mathcal L_K=\frac13+\frac{7M}{12}+\frac\ell3,\\
 B\ge\mathcal L_0+\mathcal G_0,\qquad
 \mathcal G_0=\frac{2b}{3}-\frac M4.
 \end{gathered}
\end{equation}
For $\mu=37/100$ the identity
\begin{equation}\label{vtwo:sc:free-short-exclusion}
 \begin{aligned}
 h-l_y-\mu h={}&\frac{11(4-3\mu)}6
 -\left(\frac{22}{3}-\frac{25\mu}{4}\right)\mathcal L_0
 -\left(\frac23+\frac\mu4\right)\mathcal L_K\\
 &-\frac{3\mu}{4}(\mathcal L_0+\mathcal G_0)
 \end{aligned}
\end{equation}
has three positive coefficients on the subtracted planes.
The direct plane $\mathcal L_K\le B\le0.8741$, together with
$\ell\ge0$ and $0\le l_x\le M$, gives
\[
 M\le\frac{12}{7}\left(B-\frac13\right)<1,
 \qquad h=1-l_x+\ell\ge1-M+\ell>0.
\]
If $B\le0.8741$, the right side of
\eqref{vtwo:sc:free-short-exclusion} is at least
$41671/12000000>0$.  Consequently $m_0> 0.37$.
The trivial short-sum majorant cannot improve the norm at this
length, since
$(R(\delta_2)-1)/4+0.37/2>0$, even before the nonnegative
prime terms.  If $M\ge1+\ell$, then
$\mathcal L_K\ge11/12$, already too large.  It remains to
consider the ordinary numerator range with $M<1+\ell$.

Put $C=1/8$ and $R_2=R(\delta_2)$.  When $T>0$, the
identity $T=2l_y-h$ gives $m_0=1-l_y/h<1/2$; hence
$0.37<m_0<1/2$ lies in the ordinary fourth-moment range.
The
zero-contour-coefficient numerator length forces $B\ge H$,
where direct substitution of the count and the maximal
saving from this width gives
\begin{equation}\label{vtwo:sc:free-high-plane}
 \begin{aligned}
 H={}&\frac{1+\delta_2}{2}-\frac{l_y}{2}
 +h\left(\frac{3R_2+1}{4}-\frac16\right)
 +\frac{\delta_2-1}{2}\ell-C\delta_2T\\
 ={}&1+(2C+1/2)\delta_2
 -(1/2+2C\delta_2)M+(2C+1/2)\delta_2\ell.
 \end{aligned}
\end{equation}
Let $D_+=16C\delta_2+2\delta_2+3=4\delta_2+3$ and
\[
 u=\frac{44C\delta_2+7\delta_2+4}{3D_+},\qquad
 v=\frac{4C\delta_2-\delta_2+2}{3D_+},\qquad
 w=\frac1{D_+}.
\]
All three are positive, their sum is one, and coefficient
comparison gives
\begin{equation}\label{vtwo:sc:free-positive-dual}
 u\mathcal L_0+v\mathcal L_K+wH=B_2.
\end{equation}
Thus every such positive choice of comparison lengths has $B\ge B_2$.

If $T\le0$, use the no-prime endpoint $m=1/2$, for which
the optimal allowed contour is zero.  Its plane is
$H_0=H+C\delta_2T$.  Put
\[
 \begin{gathered}
 D_-=19-(12C+9)\delta_2,\qquad
 u_- =\frac{3\{2-(4C+3)\delta_2\}}{D_-},\qquad
 v_- =\frac{13}{D_-},\\
 k_- =\frac{18C\delta_2+7\delta_2+4}{2D_-}.
 \end{gathered}
\]
These numbers are positive and $u_-+v_-=1$.  The identity
\begin{equation}\label{vtwo:sc:free-negative-dual}
 u_-\mathcal L_K+v_-H_0+k_-T
 =\frac{52+b(44C\delta_2+7\delta_2+4)}{4D_-}
\end{equation}
and $T\le0$, $b\ge0$ imply
$B\ge13/D_-=0.8949386587587\ldots>B_2$.
The necessary direction is proved without restricting the total
comparison length. The sufficient direction, as an infimum, is
Proposition~\ref{vtwo:sc:infimum-comparison}.
\end{proof}

\subsection{Unequal ordinary factors and the limit of positive interpolation}
\label{vtwo:sc:unequal-section}
In this subsection, we examine unequal ordinary factors at the equality case of Theorem~\ref{vtwo:sc:optimality}.

The equal factors in the detector do not conceal a saving from
pairing its ordinary detected factor with an unequal numerator factor.
At the contact write
\begin{equation}\label{vtwo:sc:contact-data}
 m_D=\frac{1+\sqrt{1081}}{90},\qquad r_D=2m_D,\qquad
 t_D=3m_D,\qquad R_2=\frac{281-\sqrt{1081}}{396},\qquad
 \mathcal C(v)=\frac{1-v}{2}.
\end{equation}
The ordinary detector lower bound is
$|S_{m_D}|^2\ge U^{\delta_2m_D-o(1)}$.
Use the unequal moment for $S_{m_D}S_nQ$ at width
$\mathcal C(m_D+n)$, divide by this lower bound, and apply
Cauchy--Schwarz on the counted parameters.  The resulting numerator
first-moment exponent is
\begin{equation}\label{vtwo:sc:unequal-neutrality}
 A_{\rm mix}=\frac{R_2+1-\delta_2m_D
                  -\delta_2\mathcal C(m_D+n)}2
 =\frac{3R_2+1-\delta_2\mathcal C(2n)}4
 =A_{\rm sep}.
\end{equation}
The equality follows from the affine nature of $\mathcal C$ and
$1-R_2=\delta_2\{2m_D+\mathcal C(2m_D)\}$.
It holds throughout the admitted reflected length range.

A simultaneous scalar model makes the scope of this neutrality
precise.  On an abstract set of $U^{R_2}$ parameters assign, for
$0\le y\le1/2$,
\begin{equation}\label{vtwo:sc:saturation-model}
 |S_y|=U^{s(y)},\qquad
 s(y)=\min\{\delta_2y/2,\delta_2(y+m_D)/4\},\qquad
 |Q_z|^2=U^{\delta_2z}.
\end{equation}
For every $y_1,y_2\in[m_D,1/2]$,
\begin{equation}\label{vtwo:sc:ordinary-saturation}
 R_2+2s(y_1)+2s(y_2)+\delta_2\mathcal C(y_1+y_2)=1.
\end{equation}
For either factor below $m_D$ the left side decreases.  Also
$s(y)\le\delta_2y/2\le\kappa_1y/2$, so the pointwise ordinary
price is respected.  For original lengths $0\le y\le1$ use
the amplitude at the reflected length $\min(y,1-y)$, and give
negligible amplitude beyond that range.  Reflection only
decreases the original total length, so the original admissible
permitted prime width is no larger than that of the reflected pair.
The arbitrary-length no-prime moments are therefore respected
as well.  Equality in \eqref{vtwo:sc:ordinary-saturation} is
claimed only on the indicated reflected rectangle.

For the inverse factors, assign
\[
 |M_r|^2=
 \begin{cases}
 U^{\delta_2r},&r=r_D\text{ or }t_D\le r\le3/2,\\
 1,&\text{otherwise}.
 \end{cases}
\]
The critical inverse estimates are simultaneously saturated:
\begin{equation}\label{vtwo:sc:inverse-saturation}
 R_2+\delta_2r_D+\frac{\delta_2(1-r_D)}2=1,\qquad
 R_2+\delta_2t_D=\frac{1+5t_D}{6}.
\end{equation}
For \(t_D\le r\le3/2\), the long inverse margin is
\[
 e(r)-\delta_2r-R_2=(5/6-\delta_2)(r-t_D)\ge0.
\]
At the other short lengths the prime width is at most \(3/8\),
and \(R_2+3\delta_2/8<1\). Every detector cutoff in the supplied
domain has a simultaneous detected factor:
\[
 (r,m)=
 \begin{cases}
 (r_D,m_D),&1\le t\le t_D,\\
 (t,0),&t_D\le t\le3/2.
 \end{cases}
\]
These pairs satisfy \(r\le t\), \(r+m\ge t\),
\(r\ge t-1/2\), and \(m\le1/2\), with the required lower bounds.
The critical numerator length lies between $m_D$ and $1/2$,
and its first moment in this model is exactly
$U^{R_2+s(n)}=U^{A_{\rm sep}}$.  Every original prime
subproduct has squared-amplitude slope $\delta_2<1/2$;
the selected operator at a fixed threshold greater than one
half imposes no additional condition on these abstract parameters.

This is a model of the simultaneous inequalities, not a
construction of Hecke characters.  It excludes a strict
improvement obtained solely by positive interpolation of these
unequal ordinary moments, the stated inverse bounds, and the
same amplitude data.  It neither supplies nor rules out a
phase-sensitive mixed inverse--ordinary estimate.  Nor does
Theorem~\ref{vtwo:sc:optimality} assert optimality among all
zero-free methods, all possible arithmetic relations between
detectors, or comparison geometries outside its stated $b\ge0$
scope.  Changing one of those inputs remains a separate
analytic problem.

\section{Principal factors, continuation, and arbitrary number fields}
\label{vtwo:continuation}

In this section, we prove Theorem~\ref{vtwo:main}. We verify
the principal Euler product on the new contours, apply the Mellin
identity with the scalar saving, and descend from $K(\zeta_{12})$
to $K$.

\subsection{The principal contour region}
\label{vtwo:principal}
In this subsection, we verify the Euler product needed in the Mellin argument of Proposition~\ref{vtwo:fixed-field-result}.

At a good prime put $q=N\mathfrak p$, $T=q^{-s}$,
$Y=q^{-w}$, $V=q^{-6z}$, $D=\eta(\mathfrak p)T$, and
\[
 R=\overline{\Lambda_F(\mathfrak p)}^{6}
                  \eta(\mathfrak p)^6q^4T^6V.
\]
The angular factor $\Lambda_F$ is unitary, with exactly the
coefficient orientation of \cite[Section~13.2]{NF3}. For the principal numerator
class, the source local identity is
\begin{equation}\label{vtwo:principal-polynomial}
\begin{split}
 (1-R)(1-D)(H_p-1)={}&-VY+DY+DV(1-Y)\\
 &-D(q-1)YV(1-Y)+R-DR\\
 &-RY^2(1-V)-R(1-Y)/q.
\end{split}
\end{equation}
This is the cleared local formula of \cite[(13.9)]{NF3}, in its
principal region. It is used with all phases retained.

\begin{lemma}\label{vtwo:principal-box}
After enlarging the fixed excluded set $S$, the principal Euler
product is holomorphic and nonzero throughout
\begin{equation}\label{vtwo:principal-region}
 \Rea s\ge87/100,
 \qquad \Rea w\ge19/20,
 \qquad \Rea z\ge33/200,
\end{equation}
uniformly in the heights and unitary target phases. The selected
prime factor has the principal asymptotic of
\cite[Section~13.2]{NF3}, with
error $O(q^{-87/100})$.
\end{lemma}
\begin{proof}
On this box, $|D|\le q^{-0.87}$ and $|R|\le q^{-2.21}$.
In the expansion of \eqref{vtwo:principal-polynomial}, the
following table lists lower bounds for the decay exponents.
For the terms containing $q-1$, we use $q-1\le q$.
\begin{center}
\begin{tabular}{c|rrrrrr}
Term&$VY$&$DY$&$DV$&$DVY$&$(q-1)DYV$&$(q-1)DY^2V$\\
\hline
Exponent&1.94&1.82&1.86&2.81&1.81&2.76\\[2pt]
Term&$R$&$DR$&$RY^2$&$RY^2V$&$R/q$&$RY/q$\\
\hline
Exponent&2.21&3.08&4.11&5.10&3.21&4.16
\end{tabular}
\end{center}
All exponents are nondecreasing in the three real coordinates. Hence
\[
 |H_p-1|\ll q^{-1.81},\qquad
 \sum_{p\notin S}\sup|H_p-1|<\log(3/2),\qquad
 \sup|H_p-1|<1/2
\]
after enlarging $S$. Normal convergence of the logarithms gives
\[
 \prod_{p\notin S}H_p\ne0,\qquad
 \left|\prod_{p\notin S}H_p-1\right|
 \le\exp\!\left(\sum_{p\notin S}|H_p-1|\right)-1<1/2.
\]

The exact source selected-factor calculation has the five error
exponents
\[
 \Rea s,\quad\Rea w,\quad6\Rea z,\quad
 \Rea w+6\Rea z-1,\quad5\Rea s+6\Rea z-4.
\]
At the lower corner these are respectively
$0.87,0.95,0.99,0.94,1.34$, and they increase in every
coordinate. Hence $G_p/H_p=-1+O(q^{-0.87})$ in this
principal region. The quotient is taken only where the
nonvanishing just proved applies. No division by a nonprincipal
$H_p$ is inserted elsewhere in the proof.
\end{proof}

At $w=1,z=1/6$, \eqref{vtwo:principal-polynomial} also gives
the useful exact identity
\begin{equation}\label{vtwo:principal-factorization}
 H_p(s,1,1/6)
 =\frac{(1-q^{-2})(1-D+D/q-R/q)}{(1-R)(1-D)}.
\end{equation}
The product used in the Mellin quotient is
$H_\eta(s)=\prod_{p\notin S}H_p(s,1,1/6)$, so the lemma
proves its nonvanishing for $\Rea s>0.87$. The source residue
normalizer is unchanged and nonzero for the original chosen
test functions. The principal savings $l_y/20$ and $h/600$
therefore remain available. In particular, one may choose
$\omega_P=0.435\min_i\ell_i$ for the tuple error, before
the later contour and height losses. The principal paths retain the source coordinates
$w_-=19/20$, $w_+=1+e$, $z_-=33/200$ and $z_+=1/6+e$,
with $s$ first on $\beta+20e$. Thus all three coordinates
lie in \eqref{vtwo:principal-region} when $B>0.87$. The
buffered savings are $l_y/20-(20+h)e$, $h/600-20e$ and
$\omega_P-20e$, and are positive after decreasing $e$.

\subsection{The order of the strict losses}
In this subsection, we choose the errors in Section~\ref{vtwo:sc:section} before applying the Mellin identity.

Fix either the rational comparison $B=0.8733821$, or a fixed
$B>B_2$ sufficiently close to $B_2$ as in the exact-contact
argument. Choose a positive margin smaller than every strict
scalar, stock, slope, principal and geometric margin for this $B$.
The margin is allowed to tend to zero as $B\downarrow B_2$.

Decrease the chosen prime permitted lengths and detector cutoffs within
that margin and take a finite closed cover of the retained
parameter ranges. For each required ordinary moment loss, fix
the interior moment parameters, selected threshold greater than
$1/2$, and finite list of moment-induction steps. Allocate the
parent and auxiliary losses separately, including the low
branches whose baseline excess is zero. Choose the original
slot mesh below the finite minimum of those bounds and the
final complete-subproduct removal bound. A finite iteration with
such choices is used for each fixed $B$.

At each comparison parameter dyad, fix the presentation, complex
variables and common test functions before forming amplitude bins
and selecting original prime factors. Move the entire
holomorphic dyadic numerator expression before absolute values.
Keep both approximate-functional-equation halves and every
natural deletion, root number and strict local error tuple.
The original conductor deficit absorbs the prime-selection errors.
The finite derivative and Fourier orders are then fixed, followed
by the small external height exponents and the final tail orders.
This makes every polynomial height contribution a prescribed fraction
of the positive saving. For large heights use the same
polynomial bound with a larger final height power; that power
is not fed back into the earlier small-height choice.

For this fixed \(B\), choose one finite numerical list of positive
prime widths \((\ell_i)\), with the required total width and mesh,
for every target character. The fixed ray selectors may depend on
the target; their prime-ideal thresholds and implied constants may
also depend on it. The numerical widths do not. In particular,
\[
 \omega_P=\frac{87}{200}\min_i\ell_i>0
\]
is common to the family. Test orders may vary with the target;
choose each small-height cutoff so that its contribution is below the
same fixed fraction of the numerical margin. Thus the remaining
exponent saving is independent of the target.

By Section~\ref{vtwo:sc:section}, the upper parameter extension has exponent
at most $2\zeta$. Choose
\[
 0<2\zeta<\tfrac1{10}\min\{\text{the fixed positive margins}\}.
\]
The resulting $m_{\rm save}>0$ is numerical and common to all targets;
constants and thresholds may depend on the target.

\subsection{The Mellin contradiction}
In this subsection, we deduce the fixed-field result from the strict comparisons in Section~\ref{vtwo:sc:section}.

\begin{proposition}\label{vtwo:fixed-field-result}
Let $F\supset\mu_{12}$ be a number field. For each fixed
$B=B_{\rm rat}$ or $B>B_2$ sufficiently close to $B_2$,
the scalar construction gives $\beta_*(F)\le B$.
Consequently $\beta_*(F)\le B_2$.
\end{proposition}
\begin{proof}
Suppose $\beta=\beta_*(F)>B$. We use the fixed pointwise
parameter $\kappa_1$ from \eqref{vtwo:old-kappa}.
Choose $0<\epsilon_{\rm low}<(\beta-B)/4$ and write
$C(s)=s-(4+b)/6$. Propositions~\ref{vtwo:sc:rounded-comparison}
and~\ref{vtwo:sc:infimum-comparison}, together with
\cite[(13.13) and Lemma~14.7]{NF3}, give,
for every fixed target $\eta$, the original functions
$J_\eta,f_\eta,H_\eta$ with
\begin{equation}\label{vtwo:mellin-bounds}
 |J_\eta(Z)|\ll_\eta Z^{C(B)+\epsilon_{\rm low}},
 \qquad |J_\eta(Z)-f_\eta(Z)|
       \ll_\eta Z^{C(\beta)-m_{\rm save}/2}.
\end{equation}
Set
\[
 \sigma=\max\{B+\epsilon_{\rm low},
                         \beta-m_{\rm save}/2\}<\beta.
\]
Then $f_\eta(Z)\ll_\eta Z^{\sigma-(4+b)/6}$.
Writing $a=(4+b)/6$, for $\Rea s>\sigma$ we have
\[
 \int_1^\infty|f_\eta(Z)Z^{a-s}|\frac{dZ}{Z}
 \ll_\eta\int_1^\infty Z^{\sigma-\Rea s}\frac{dZ}{Z}
 =\frac1{\Rea s-\sigma}.
\]
Thus the large-scale Mellin integral is holomorphic on that half-plane.
The integral over $(0,1]$ is entire by the original right shifts.
On the initial common domain, \cite[(13.13)]{NF3} gives
\begin{equation}\label{vtwo:mellin-quotient}
                  e^{(s-5/6)^2}\frac{H_\eta(s)}{L_F^S(s,\eta)}.
\end{equation}

By uniqueness it is the continuation of this quotient. Since
$\sigma>B>0.87$, Lemma~\ref{vtwo:principal-box} makes
its numerator holomorphic and nonzero throughout that half-plane.
Thus the denominator has no zero there. Finite omitted Euler
factors have no zero with positive real part.

The exponent $\sigma$ is common to all targets. Therefore
\[
 L_F(s,\eta)\ne0\quad(\Rea s>\sigma,\ \eta\text{ of finite order})
 \quad\Longrightarrow\quad \beta_*(F)\le\sigma<\beta_*(F),
\]
a contradiction. Constants and thresholds may depend on $\eta$.

Finally take a sequence of fixed
boundaries $B\downarrow B_2$ for which the exact-contact
construction is valid. Each has its own positive margins;
their conclusions give $\beta_*(F)\le B_2$.
\end{proof}

\subsection{Field dependence and descent}
In this subsection, we descend the fixed-field result of Proposition~\ref{vtwo:fixed-field-result} to prove Theorem~\ref{vtwo:main}.

The operator proof uses ideal-character functional equations,
finite reciprocal packets, and divisor bounds over the fixed
field $F$. The moment proof uses the exact general-field identities
of \cite[Theorem~18.2]{NF3} over $F$. In the
approximate functional equation, $r_F=[F:\mathbb Q]/2$ enters
the gamma ratios and the polynomial height powers. Long dyadic
lengths are handled by the original arbitrary-length zero-prime
moment, and the bounded selected bands keep the scalar cutoffs
already verified. Consequently the constants depend on $F$,
whereas the exponents and the final number $B_2$ do not.

\begin{proof}[Proof of Theorem~\ref{vtwo:main}]
Let $\eta$ be primitive of finite order $d$ over $K$, and let $M/K$
be the cyclic class-field extension cut out by its kernel.
Put $F=K(\zeta_{12})$ and $E=MF$. Restriction gives
\[
 \operatorname{Gal}(E/F)\hookrightarrow\operatorname{Gal}(M/K)
 \simeq\mathbb Z/d\mathbb Z,\qquad
 \operatorname{Gal}(E/M)\hookrightarrow
 (\mathbb Z/12\mathbb Z)^\times.
\]
Both groups are abelian.

Their full class-field factorizations give
\begin{align}
 \zeta_E(s)
 &=\prod_{\psi\in\widehat{\operatorname{Gal}(E/F)}}L_F(s,\psi),
                                                        \label{vtwo:descent1}\\
 \zeta_E(s)
 &=\zeta_M(s)\prod_{\substack{\omega\in
           \widehat{\operatorname{Gal}(E/M)}\\\omega\ne1}}
                                      L_M(s,\omega),    \label{vtwo:descent2}\\
 \zeta_M(s)&=\prod_{j=0}^{d-1}L_K(s,\eta^j).             \label{vtwo:descent3}
\end{align}
For $\Rea s>B_2$, $s\ne1$, the first product is nonzero
by Proposition~\ref{vtwo:fixed-field-result}. The nonprincipal
factors in the second are entire, so a zero of $\zeta_M$
could not be canceled by a pole. The third identity then proves
nonvanishing of $L_K(s,\eta)$ away from one.

For $d>1$, the simple residues at one give
\[
 \prod_{j=1}^{d-1}L_K(1,\eta^j)
       =\frac{\operatorname*{Res}_{s=1}\zeta_M(s)}
              {\operatorname*{Res}_{s=1}\zeta_K(s)}>0.
\]
Each finite factor is therefore nonzero. For $d=1$ the principal
pole is permitted. An imprimitive function differs by finitely
many Euler factors $1-\alpha q^{-s}$ with $|\alpha|=1$
or $\alpha=0$; their zeros, if any, have real part zero.
The full factorizations include ramified places and finite-order
sign characters at real places of $K$. This proves the theorem.
\end{proof}

\begin{corollary}
Every Dedekind zeta function is nonzero for $\Rea s>B_2$,
apart from its pole at one. The conclusion includes the Riemann
zeta function, all Dirichlet $L$-functions, and all finite-order
Hecke $L$-functions over $\mathbb Q(\sqrt{-3})$.
\end{corollary}
\begin{proof}
Take the trivial character in the theorem, or specialize $K$
to the indicated fields.
\end{proof}

\appendix
\section{Exact scalar inequalities}
\label{vtwo:scalar-verification}
In this appendix, we verify the inequalities used in
Section~\ref{vtwo:sc:section} by rational Bernstein bounds.
The formulas, rectangles, and subdivision rule below specify the
finite calculation completely.

Write
\[
 \Delta=5-2\delta-4\delta x,\qquad
 \Omega=[1/8,5/6]\times[0,1/2].
\]
The rectangles $\mathcal D,\mathcal D_1,\mathcal D_2,\mathcal D_3$
are those of \eqref{vtwo:sc:main-rectangle} and
\eqref{vtwo:sc:complement-cover}. The two parameter choices are
\[
 (B,b)=\left(\frac{8733821}{10^7},\frac{499781491}{5\cdot10^9}\right),
 \qquad (B,b)=(B_2,b_2),\qquad p_1=\frac{1124661}{250000}.
\]
All functions in the tables have their displayed definitions in
Section~\ref{vtwo:sc:section}; thus each entry specifies a rational
function over $\mathbb Q$ or $\mathbb Q(\sqrt{1081})$.

For a function $f$ on $\mathcal D$, expand the polynomial
$\Delta f$. On $\Omega$ or $\mathcal D_i$, expand $Jf$, except
that the function $f=J$ is already polynomial. The denominator
bounds are
\[
 \Delta\ge\frac{12}{5}\quad\text{on }\mathcal D,\qquad
 J\ge\frac{4373305}{6747966}\quad\text{on }\Omega.
\]
The second bound follows directly from the Bernstein coefficients
of $J$ on $\Omega$.

Starting with the stated rectangle at depth zero, compute the
Bernstein coefficients by \eqref{vtwo:sc:bernstein}. Accept a
rectangle when every coefficient is positive. Otherwise bisect
its $\delta$ interval at even depth and its $x$ interval at odd
depth, and apply the same rule to both subrectangles. The accepted
rectangles form a partition of the original closed rectangle.
In the tables, $(d,L)$ gives the maximum depth and number of
accepted rectangles. If $m$ is the least numerator coefficient
over those rectangles and $M$ is an upper Bernstein bound for
the positive multiplier on the original rectangle, then
\[
 f\ge m/M\ge k\,10^{-12}>0.
\]
The integer $k$ is listed below; the multiplier is one for $f=J$.
The first pair of columns uses the rational parameters and the
second pair uses $(B_2,b_2)$.

For the quadratic-field coefficients use the rational enclosure
\[
 3287856444554719302046/10^{20}<\sqrt{1081}<3287856444554719302047/10^{20}.
\]
Both inequalities follow by squaring positive integers. For each
coefficient $a+b\sqrt{1081}$, choose the lower or upper endpoint
according to the sign of $b$, before taking its lower bound.

\begingroup\small\setlength{\tabcolsep}{3pt}
\begin{longtable}{lccrcr}
$f$&Rectangle&$(d,L)$&$k$&$(d,L)$&$k$\\\hline\endhead
$G_L-E(R_d)-10^{-8}$&$\mathcal D$&$1,2$&$587138129$&$1,2$&$586639331$\\
$G_N-E(R_d)-10^{-8}$&$\mathcal D$&$13,14$&$194222$&--&--\\
$G_R-E(R_d)-10^{-8}$&$\mathcal D$&$1,2$&$1302783884$&$1,2$&$1302190830$\\
$S(R_d)-1/5$&$\mathcal D$&$0,1$&$24051095581$&$0,1$&$24051095581$\\
$1-S(R_d)$&$\mathcal D$&$0,1$&$416191181453$&$0,1$&$416191181453$\\
$1/250-E(R_d)$&$\mathcal D$&$3,4$&$107812329$&$3,4$&$107411143$\\
$(p_1-2\delta x)\mathscr L-R_d$&$\mathcal D$&$0,1$&$81252174270$&$0,1$&$81252174270$\\
$-E(R_d)-hD_{\rm sh}(R_d)-10^{-5}$&$\mathcal D$&$0,1$&$2018042319$&$0,1$&$2017445082$\\
$S(R_d)+D_{\rm sh}(R_d)$&$\mathcal D$&$0,1$&$90495844449$&$0,1$&$90495844449$\\
$2-S(R_d)-D_{\rm sh}(R_d)$&$\mathcal D$&$0,1$&$1013256914932$&$0,1$&$1013256914932$\\
$m_d-7/20$&$\mathcal D$&$0,1$&$1073092960$&$0,1$&$1073092960$\\
$49/100-m_d$&$\mathcal D$&$0,1$&$35084007848$&$0,1$&$35084007848$\\
$r_d-3/5$&$\mathcal D$&$0,1$&$96884964434$&$0,1$&$96884964434$\\
$1-r_d$&$\mathcal D$&$0,1$&$84314446897$&$0,1$&$84314446897$\\
$t_d-1$&$\mathcal D$&$0,1$&$50588668138$&$0,1$&$50588668138$\\
$3/2-t_d$&$\mathcal D$&$0,1$&$126471670345$&$0,1$&$126471670345$\\
$49/50+x/50-F_d$&$\mathcal D$&$0,1$&$36638459651$&$0,1$&$36638459651$\\
$1/50-\gamma_2(3/10)$&$\mathcal D$&$0,1$&$1075495777$&$0,1$&$1075495777$\\
$J$&$\Omega$&$0,1$&$648092328858$&$0,1$&$648092328858$\\
$S(R_s)$&$\Omega$&$0,1$&$22188021055$&$0,1$&$22188021055$\\
$1-S(R_s)$&$\Omega$&$0,1$&$250692959516$&$0,1$&$250692959516$\\
$(p_1-2\delta x)\mathscr L-R_s$&$\Omega$&$0,1$&$13927405530$&$0,1$&$13927405530$\\
$-E(R_s)-10^{-5}$&$\mathcal D_1$&$9,11$&$15034272$&$9,11$&$14627855$\\
$-E(R_s)-10^{-5}$&$\mathcal D_2$&$0,1$&$463076646$&$0,1$&$462618241$\\
$-E(R_s)-10^{-5}$&$\mathcal D_3$&$0,1$&$1764325203$&$0,1$&$1763978740$\\
\end{longtable}\endgroup

The omitted contact entry is replaced by the exact factorization
\eqref{vtwo:sc:contact-factorization}. For completeness, the
following bounds verify all the accompanying contact inequalities.
The multipliers for the five functions are respectively
$5-4\delta$, $(5-4\delta)\Delta$, $\Delta$, $\Delta$, and $\Delta$.
The removable quotients are taken after cancellation.
\begin{align*}
 \mathcal D_0&=[2/5,23/50]\times[6/25,1/2],\\
 \mathcal D_-&=[11/50,2/5]\times[6/25,1/2],\\
 \mathcal D_+&=[23/50,13/20]\times[6/25,1/2].
\end{align*}
\begingroup\small\setlength{\tabcolsep}{4pt}
\begin{longtable}{lccr}
$f$&Rectangle&$(d,L)$&$k$\\\hline\endhead
$g(B_2,\delta,1/2)/(\delta-\delta_2)^2$&$\mathcal D$&$0,1$&$113086830076$\\
$(g(B_2,\delta,x)-g(B_2,\delta,1/2))/(1/2-x)$&$\mathcal D_0$&$0,1$&$9082672972$\\
$g(B_2,\delta,x)$&$\mathcal D_-$&$0,1$&$72884214$\\
$g(B_2,\delta,x)$&$\mathcal D_+$&$0,1$&$147316073$\\
$\partial_Bg$&$\mathcal D$&$0,1$&$2372347314201$\\
\end{longtable}\endgroup

Finally, direct substitution gives the following constant
inequalities. Each displayed expression is at least $k\,10^{-12}$;
the two columns again refer to the rational and algebraic
parameters, respectively. They include the geometric conditions,
the small-amplitude and small-parameter estimates, and the
positive slopes used when the parameter interval is enlarged.
\begingroup\small
\begin{longtable}{lrr}
Expression&$k$&$k$\\\hline\endhead
$b$&$99956298200$&$99956298225$\\
$\ell-1/6$&$6471600000$&$6472133547$\\
$1/5-\ell$&$26861733333$&$26861199786$\\
$l_x-\ell$&$190314450900$&$190313650566$\\
$l_y-\ell-11b/6$&$107017535733$&$107016735378$\\
$p_1\ell-3/4$&$28887424510$&$28889824749$\\
$T$&$117132482433$&$117131148578$\\
$1/2-l_y$&$36590984233$&$36591250994$\\
$B-87/100$&$3382100000$&$3381966613$\\
$\ell/(h+10^{-9})-\mathscr L$&$3833958930$&$3834406521$\\
$2/9-\ell/(h-1/40)$&$1575535322$&$1575080419$\\
$m_0-3/10$&$127667918389$&$127668813572$\\
$47/100-m_0$&$42332081610$&$42331186427$\\
$l_y/h-57/100$&$2332081610$&$2331186427$\\
$59/100-l_y/h$&$17667918389$&$17668813572$\\
$-Q_{\rm sm}$&$4321129754$&$4320642840$\\
$-1/250-C_0-(1-h)/16$&$1023130452$&$1022513534$\\
$-1/1000-C_0-(1/2+3\ell/2)/50$&$723635633$&$722952688$\\
$-1/20-13h/75+l_y/2-1/50$&$21359012706$&$21358740601$\\
$h/600$&$1349475915$&$1349477249$\\
$l_y/20$&$23170450788$&$23170437450$\\
$73/1000-13/(40p_1)$&$756008254$&$756008254$\\
$1/5-(73/1000)(37/40)-1/50-1/10$&$12475000000$&$12475000000$\\
\end{longtable}\endgroup

These bounds prove the strict inequalities on their full closed
rectangles. At the algebraic parameters only the stated double
contact remains; \eqref{vtwo:sc:boundary-derivative} makes its
inequality strict for every fixed $B>B_2$ sufficiently close to
$B_2$, with $b=b_2$ held fixed.

\section{The starting moment parameter}
\label{vtwo:provenance}
In this appendix, we verify the rational upper bound used in
\eqref{vtwo:old-kappa} and \eqref{vtwo:sc:seed}.
Theorem~17.1 of \cite{NF3} gives $\beta_*(F)\le B_\flat$.

The number $B_\flat$ is the root near $0.8749$ of
\[
 P(B)=133488B^4-376596B^3+384534B^2-167541B+26231.
\]
For the Sturm sequence $P_0=P$, $P_1=P'$,
$P_{j+1}=-\operatorname{rem}(P_{j-1},P_j)$, let $V(t)$ be
the number of sign variations at $t$. Rational substitution gives
\[
\begin{array}{c|c|c}
 t&\text{signs of }(P_0,\ldots,P_4)&V(t)\\\hline
 0.8748&(+,-,-,+,+)&2\\
 0.87488664703996&(+,-,-,+,+)&2\\
 0.87488664704&(-,-,-,+,+)&1\\
 0.8749&(-,-,-,+,+)&1
\end{array}
\]
Hence
\[
 0.87488664703996<B_\flat<0.87488664704
       <\frac{1+\kappa_1}{2},\qquad \kappa_1=0.749774.
\]

\printauthorcontact

\begin{thebibliography}{Arv26}
\raggedright



\bibitem[Arv26]{PR97}
ArviFoxy, selected character-sum estimate and induction on the source length,
public contribution to QuasiRiemannTracker, pull request 97,
October 2026.
\href{https://github.com/GTimG/QuasiRiemannTracker/pull/97}{Source and discussion}.

\bibitem[Axi26]{CTLean}
Axiom Math, \emph{Dedekind Zeta Zero-Free Region}, Lean formalization
accompanying~\cite{CT26}, revision
\texttt{09afbb4ce6570c1615d58509dc197fc9f0956b7d}, accessed 15 October 2026.
\href{https://github.com/AxiomMath/DedekindZetaZeroFree/tree/09afbb4ce6570c1615d58509dc197fc9f0956b7d}{Pinned source repository}.

\bibitem[Beb26a]{PR101}
J.~Bebel, \emph{All-moduli Dirichlet nonvanishing at
0.87338196661320752}, public contribution to QuasiRiemannTracker,
pull request 101, November 2026.
\href{https://github.com/GTimG/QuasiRiemannTracker/pull/101}{Source and discussion}.


\bibitem[Beb26b]{PR99}
J.~Bebel, refinement of the selected estimate with a positive margin, public
contribution to QuasiRiemannTracker, pull request 99, October 2026.
\href{https://github.com/GTimG/QuasiRiemannTracker/pull/99}{Source and discussion}.

\bibitem[Beb26c]{PR93}
J.~Bebel, \emph{Selected ordinary-source sextic norm}, public
contribution to QuasiRiemannTracker, pull request 93, October 2026.
\href{https://github.com/GTimG/QuasiRiemannTracker/pull/93}{Source and discussion}.

\bibitem[Beb26d]{PR103}
J.~Bebel, \emph{Improve to 0.873381966613207519929026778642},
public contribution to QuasiRiemannTracker, pull request 103,
1 November 2026.
\href{https://github.com/GTimG/QuasiRiemannTracker/pull/103}{Source and discussion}.

\bibitem[CT26]{CT26}
D.~Cureton and J.~Thorner (investigators),
\emph{Report: A quasi-Riemann hypothesis for Dedekind zeta functions},
Axiom Math, preprint, hexagon:2610.00200v2 (2026).
\href{https://hexagonmath.org/2610.00200v2}{Version 2}.


\bibitem[Liu26a]{LiuArXiv}
B.~Liu, \emph{Improved zero-free half-planes for the quasi-Riemann hypothesis},
preprint, \href{https://arxiv.org/abs/2610.12234}{arXiv:2610.12234v2}. 12 October 2026.


\bibitem[Liu26b]{NF3}
B.~Liu, \emph{Zero-free half-planes for Hecke $L$-functions over
number fields and Quasi-Riemann Hypothesis}, preprint, 
\href{https://arxiv.org/abs/2610.26835v2}{arXiv:2610.26835v2}. 29 October 2026.

\bibitem[Liu26c]{V14}
B.~Liu, \emph{An improved zero-free half-plane for Hecke $L$-functions
over number fields and Quasi-Riemann Hypothesis},
preprint, 
\href{https://hexagonmath.org/2610.00655?version=1}{hexagon:2610.00655v3}.
3 November 2026.

\bibitem[Liu26d]{LeanExtension}
B.~Liu, \emph{Lean formalizations}, accompanying source-code repository
for Parts~I--IV of \cite{LiuArXiv} (Lean~4.34.1),
2026.
\href{https://github.com/liubaiying101/Improved-zero-free-half-planes-for-the-quasi-Riemann-hypothesis}{GitHub repository for the Lean formalizations}.

\bibitem[Mil20]{MilneCFT}
J.~S.~Milne, \emph{Class Field Theory}, course notes,
version 4.03, 6 August 2020.
\href{https://www.jmilne.org/math/CourseNotes/CFT.pdf}{Author's notes}.
\end{thebibliography}
\end{document}